\documentclass[10pt]{amsart}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[margin=0.95in]{geometry}
\usepackage{booktabs}
\usepackage{graphicx}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Threshold factors of rational approximations to the exponential grow quadratically},
  pdfauthor={Jesse Sunil}, pdfsubject={Numerical analysis; approximation theory; probability},
  pdfkeywords={absolute monotonicity, threshold factor, strong stability preserving Runge-Kutta methods, rational approximation of the exponential, matrix-exponential distributions, characteristic functions, computer-assisted proof, Lean 4}}

\newtheorem{theorem}{Theorem}

\newtheorem{lemma}{Lemma}[section]
\newtheorem{proposition}[lemma]{Proposition}
\newtheorem{corollary}[lemma]{Corollary}
\theoremstyle{definition}

\newtheorem{remark}[lemma]{Remark}

\newcommand{\E}{\mathbb{E}}
\newcommand{\Var}{\operatorname{Var}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\N}{\mathbb{N}}

\title[Quadratic growth of threshold factors]{Threshold factors of rational approximations\\ to the exponential grow quadratically}
\author{Jesse Sunil}
\address{Independent researcher}
\urladdr{https://orcid.org/0009-0004-9419-5159}
\date{December 2026. Preprint, version 1. \href{https://doi.org/10.5281/zenodo.25159358}{doi:10.5281/zenodo.25159358}}
\makeatletter
\def\@settitle{\begin{center}\baselineskip22\p@\relax\LARGE\bfseries\@title\end{center}}
\makeatother

\newcommand{\ME}{\mathrm{ME}}
\newcommand{\Z}{\mathbb Z}

\begin{document}

\begin{abstract}
For type $(s,s)$ approximations to the exponential of fixed order $2k$ or $2k+1$, the optimal radius of absolute monotonicity (threshold factor) with real poles is asymptotic to $s^2/(\pi^2\gamma^*_{2k})$, even with one repeated pole.
The constant is a minimum-variance parameter for Gaussian moment matching under a Fourier cutoff.
Allowing complex poles multiplies the leading term by $\pi^2$ through order 2201 [computer-assisted].
The consecutive lattice formula first fails at $k=118$ [computer-assisted].
We give replacement stencils, determine the growth of the variational constant including its logarithmic correction, and give two-sided finite-budget bounds.
At order two, a single repeated pole is optimal among all real poles in every degree.
We certify the unique optima in degrees six through seventy [computer-assisted].
We also prove that the infimum of the squared coefficient of variation over matrix-exponential laws of order at most $N$ is asymptotic to $1/N^2$.
An auxiliary Lean formalization verifies the corresponding limit in a rational Laplace transform formulation [computer-assisted].
\end{abstract}

\maketitle

\noindent\textit{Status convention.} [proven] applies to analytic statements and their
proofs throughout. [computer-assisted] marks results using exact finite checks or kernel verification,
[numerical] marks approximations and [conjecture] marks open assertions.
\section{Introduction}\label{sec:intro}

For a real rational function $\phi$ regular on $[-r,0]$, $\phi$ is \emph{absolutely monotonic} on $[-r,0]$ if
$\phi^{(j)}(x)\ge0$ for all integers $j\ge0$ and all $x\in[-r,0]$; the radius (threshold factor) is
$R(\phi)=\sup(\{0\}\cup\{r>0:\phi\text{ absolutely monotonic on }[-r,0]\})$. If $\phi$ is the stability function
of a one-step method, $R(\phi)$ is the step-size coefficient for preservation of positivity, contractivity and
monotonicity on linear autonomous problems \cite{LK2014}.

We say $\phi$ has order $p$ if $\phi(z)-e^z=O(z^{p+1})$ at $z=0$. Kraaijevanger \cite{Kraaijevanger1986} determined
the optimal threshold factors of polynomials. In particular, the order-two optimum is $s-1$ in degree $s\ge2$.
Van de Griend and Kraaijevanger \cite{vdGK1986} studied rational approximations and conjectured that the optimum
over type $(m,n)$ at order two equals $m+\sqrt{mn}$ (proved for $n\le2$); for $m=n=s$ this predicts $2s$.
Lóczi and Ketcheson \cite{LK2014} found a type-$(3,3)$ counterexample (radius $>6.778$), proved the value $2s$ in the
single-repeated-pole class for $s\le4$, and conjectured it for all $s$. Ait-Haddou \cite{AitHaddou2026} proved
$B_{5,2}=10$, constructed radii $2s+4(s-3)/(s^2-3s+4)$ for $s\ge6$ and $2s+\lfloor s/7\rfloor$ for all $s$, and
stated that the sharp asymptotic growth remained to be determined.

\subsection*{Classes} For integers $s\ge1$, $p\ge2$ let
\begin{itemize}
\item $B_{s,p}$ be the supremum of $R(\phi)$ over $\phi(z)=P(z)/(1-z/b)^s$, $b>0$, $\deg P\le s$, of order $p$;
\item $D_{s,p}$ the supremum over real rational $\phi$ of type $(s,s)$ with only real poles, of order $p$;
\item $A_{s,p}$ the supremum over all real rational $\phi$ of type $(s,s)$ of order $p$.
\end{itemize}
Both degrees are upper bounds. We allow cancellation and include zero in every supremum. Clearly $B_{s,p}\le D_{s,p}\le A_{s,p}$ and all are nonincreasing in $p$. Write $D_s=D_{s,2}$, $B_s=B_{s,2}$, $A_s=A_{s,2}$.

\subsection*{Main results}
Let $v_s$ be the minimal squared coefficient of variation of a probability density on $(0,\infty)$ of the form
$e^{-\lambda x}Q(x)$ with $\lambda>0$ and $\deg Q\le s-1$. Battagliola and Peralta \cite{BP2026} showed that $v_s$
equals the smallest value of $(y-x)^2/(4xy)$ over adjacent zeros $x<y$ of the generalized Laguerre polynomial
$L^{(\alpha)}_{m+2}$, $s=2m+1+\alpha$, $\alpha\in\{0,1\}$, and gave two-sided bounds with leading term
$\pi^2/s^2$. A Sturm comparison (Section~\ref{sec:onerate}) sharpens these to
$v_s=\pi^2/s^2-8\pi^2/s^3+O(s^{-4})$; it is also the minimum over all real-spectrum matrix-exponential laws of
order at most $s$.

\begin{theorem}[quadratic growth, explicit; proven]\label{thm:A}
For every $s\ge1$,
\[
\frac{1+\sqrt{1-v_s}}{2v_s}\;\le\; B_{s}\;\le\;\frac{2}{v_s}.
\]
\end{theorem}

\begin{theorem}[sharp constant; proven]\label{thm:B}
$\displaystyle\lim_{s\to\infty}\frac{B_{s,2}}{s^2}=\lim_{s\to\infty}\frac{B_{s,3}}{s^2}
=\lim_{s\to\infty}\frac{D_{s,2}}{s^2}=\lim_{s\to\infty}\frac{D_{s,3}}{s^2}=\frac1{\pi^2}.$
Moreover $B_{s,3}\ge 1/v_s-2-2v_s$ whenever $v_s\le 1/100$.
\end{theorem}

\begin{theorem}[all rational approximations; proven]\label{thm:C}
For every $s\ge1$, $A_s\le (2s+1)^2$ (Proposition~H in Section~\ref{sec:budgets}), and
$\displaystyle\lim_{s\to\infty}A_s/s^2=1$.
Thus allowing complex poles increases the asymptotic order-two optimum by a factor $\pi^2$.
\end{theorem}

\begin{theorem}[realization; proven]\label{thm:D}
Let $s\ge1$ and let $\phi=P/(1-z/\beta)^s$ have $\beta>0$, real $P$ with $\deg P\le s$,
$\phi(0)=1$ and order $p\ge2$. Then $\phi$ is the stability function of
an $s$-stage singly diagonally implicit Runge--Kutta tableau $(A,b,c)$
with $c=Ae$ and classical order at least two. The coefficients may have either sign.
\end{theorem}

The method-level SSP coefficient is at most the threshold factor of the scalar
stability function \cite{Kraaijevanger1991,FerracinaSpijker,Spijker2007,GKS}.
For implicit methods of order at least two with nonnegative coefficients,
the method-level bound is $2s$ \cite{GGHLST,WYZ2026}; see also
\cite{FerracinaSpijker2008,KMG2009} for optimal implicit SSP methods. The phase-type minimum is
the Erlang variance \cite{AS,OCinneide1991}. Theorems~\ref{thm:B} and~\ref{thm:C} optimize
over rational stability functions, where the tableau realization above
allows signed entries. Related threshold factors for exponential integrators
are treated in \cite{AHT}.

Let $M_V$ denote expectation under $N(0,V)$. For $k\ge1$ put
\[
 a=k\bmod 2,\quad \Lambda=a+2\Z,\quad r_0=2k-2+a,\quad
 S=\Lambda\cap[-r_0,r_0],\quad W(x)=\prod_{j\in S}(x-j).
\]

Define $P=x^{1-a}W$, $G_k(V)=M_V(P)$ and let $\gamma_{2k}$ be its unique positive root.
Write $v=\gamma^*_{2k}$ for the least $V>0$ for which a probability law
with characteristic function supported in $[-\pi,\pi]$ matches $M_V$ through
degree $2k-1$ and has $2k$-th moment at most $M_V(x^{2k})$.
Let $L=L_k$ be the largest positive root of $M_V(F)$ over nonzero real polynomials
of degree at most $2k$ nonnegative on some translate of $2\Z$.

\begin{theorem}[fixed orders]\label{thm:E}
Let $k\ge1$ and $p\in\{2k,2k+1\}$.
\begin{enumerate}
\item[(a)] [proven] $\lim_s B_{s,p}/s^2=\lim_s D_{s,p}/s^2=1/(\pi^2 v)$ and
$1/v\le\liminf_s A_{s,p}/s^2$.
\item[(b)] [proven] $1\le\gamma_{2k}\le L\le v$, and $v-L=O(1)$ as $k\to\infty$.
\item[(c)] [proven for $k\le4$ and $k\ge401$; computer-assisted for $5\le k\le400$]
$v\le k$ and $\limsup_s A_{s,p}/s^2\le 1/L$ (this upper bound uses $L\le k$ through
Lemma~\ref{lem:measure}). Thus the two unrestricted bounds agree to within a factor $1+O(1/k)$.
\item[(d)] [computer-assisted] Finite certificates combined with analytic tail estimates
give $v<4k/5$ for $k=2$ and for $k\ge4$; the exceptions are $v=1$ at $k=1$ and
$4k/5<v<5k/6$ at $k=3$.
\item[(e)] [computer-assisted for $k\le600$; proof sketch with numerically checked constants for $k\ge601$]
$v-L\le8\log k$ for all $k$.
\item[(f)] [computer-assisted] $L=v$ for $k\le1100$, giving the unrestricted limit
$\lim_s A_{s,p}/s^2=1/v$ through order 2201. Moreover $v=\gamma_{2k}$ for $k\le117$,
whereas $v>\gamma_{2k}$ at $k=118$.
\end{enumerate}
\end{theorem}

\begin{center}
\begin{tabular}{rcrrr}\toprule
$k$ & $p$ & $\gamma_{2k}$ & $A_{s,p}/s^2$ limit & $B_{s,p}/s^2,D_{s,p}/s^2$ limit\\\midrule
1 & 2,3 & 1.000000000 & 1.000000000 & 0.1013211836\\
2 & 4,5 & 1.333333333 & 0.7500000000 & 0.07599088773\\
3 & 6,7 & 2.458230011 & 0.4067967584 & 0.04121712906\\
4 & 8,9 & 2.791813288 & 0.3581901427 & 0.03629224923\\
5 & 10,11 & 3.917601652 & 0.2552582138 & 0.02586306436\\
6 & 12,13 & 4.251174310 & 0.2352291219 & 0.02383369306\\
7 & 14,15 & 5.377174362 & 0.1859712802 & 0.01884283023\\
8 & 16,17 & 5.710730662 & 0.1751089413 & 0.01774224519\\
9 & 18,19 & 6.836818020 & 0.1462668740 & 0.01481993280\\
10 & 20,21 & 7.170361548 & 0.1394629815 & 0.01413055436\\
11 & 22,23 & 8.296494847 & 0.1205328296 & 0.01221252897\\
12 & 24,25 & 8.630028745 & 0.1158744692 & 0.01174053837\\
\bottomrule
\end{tabular}

\small [numerical] Ten significant digits for Theorem~\ref{thm:E}. Appendix~\ref{app:cert} gives the polynomials.
\end{center}

\begin{theorem}[measure of nonzero frequencies; proven]\label{thm:F}
Let $X$ be any real random variable with finite standard deviation $\sigma>0$ and
characteristic function $\chi$. Then
\[
 |E|\ge\pi/\sigma,\qquad E=\{t>0:\chi(t)\ne0\},
\]
where the bars denote Lebesgue measure. The constant is sharp. For $\sigma=0$, $E=(0,\infty)$.
\end{theorem}

A matrix-exponential (ME) law here has positive mean, a possible atom at zero and density
$\sum_j e^{-\mu_j x}Q_j(x)$ on $x>0$, with distinct rates of positive real part,
conjugate-symmetric data and order $\sum_j(1+\deg Q_j)$ after deleting zero terms.
Write $v_N^{\ME}$ for the infimum of $\Var X/(\E X)^2$ over these laws of order at most $N$.

\begin{corollary}[proven]\label{cor:me}
$\displaystyle\lim_{N\to\infty}N^2v_N^{\ME}=1$.
This asymptotic statement gives no pointwise inequality $v_N^{\ME}\ge N^{-2}$.
\end{corollary}
An auxiliary Lean formalization proves the same limit for mean-one laws on
$[0,\infty)$ whose Laplace transform is rational of degree at most $N$
[computer-assisted]; see Appendix~\ref{app:status}.

\begin{theorem}[optimal real poles at order two; proven]\label{thm:real}
For all $s,t\ge1$, $D_s=B_s$ and $B_{s+t}\ge B_s+B_t$.
The supremum is attained for every $s$, and every real-pole maximizer has a single positive pole of multiplicity $s$.
\end{theorem}
Appendix~\ref{app:real} proves the comparison, including negative poles
and polynomial parts. The common-pole results of \cite{LK2014,AitHaddou2026}
give $D_s=2s$ through five. Appendix~\ref{app:exact} gives the unique
optima in degrees six through seventy [computer-assisted].

\subsection*{Relation to earlier work}
Ait-Haddou \cite{AitHaddou2026} uses integer laws and Poisson factorial moments.
Battagliola and Peralta determine the exact continuous real-spectrum optimum
\cite{BP2026} and prove the sharp harmonic upper limit \cite{BPharmonic}.
Their powered-Fej\'er construction gives a further explicit family \cite{BPOF}.
The concentrated ME literature gives optimized harmonic examples
\cite{HSTZ,HHT}. The lower limit for arbitrary complex spectra follows here
from Theorem~\ref{thm:F} and the rational phase budget.
Theorem~\ref{thm:F} replaces the interval length in the classical compact-support
setting of Boas--Kac and Ehm--Gneiting--Richards \cite{BK,EGR} by the measure of
a possibly disconnected, unbounded set. This lets us use phase increments on separate
intervals. We need no conjectural extension of Fej\'er's inequality \cite{Fejer}
to sparse frequencies. The gapped version is the open extremal question in
\cite[Problem~5]{KR}.

The Gaussian lattice equations have precedents in entropic lattice Boltzmann
models. Chikatamarla and Karlin relate entropy to Hermite quadrature and
classify velocity sets \cite{CK06,CK09}. For even $k$, scaling $S$ by $1/2$
gives the consecutive $2k-1$ velocities. The vanishing node polynomial times
the velocity forces the reference-temperature equation $G_k(4T_0)=0$ on
matching moments through $2k$. In particular the seven-velocity value
$T_0=\gamma_8/4$ is about $0.697953$ [numerical]
\cite[Table~1]{FCK20,Hoss}. Odd $k$ here gives half-integer velocities.
A temperature equation alone supplies neither positivity of the squared
amplitudes below nor optimality for rational approximation.

\section{Integer laws}

\begin{lemma}[\cite{AitHaddou2026}; proven]\label{lem:pgf}
Let $\phi$ be real rational and $r>0$. Then $\phi$ is absolutely monotonic on $[-r,0]$ and of order $p$ if and only
if $G(w)=\phi(r(w-1))$ has a Taylor expansion $\sum_{k\ge0}p_kw^k$ with $p_k\ge0$, radius of convergence $>1$,
and $\E(K)_j=r^j$ for $1\le j\le p$, where $\Pr(K=k)=p_k$ and $(k)_j=k(k-1)\cdots(k-j+1)$. In particular
$\E K=\Var K=r$ when $p\ge2$.
\end{lemma}

\begin{proof}
$p_k=r^k\phi^{(k)}(-r)/k!\ge0$. If the radius $\rho$ were $\le1$, $G$ would be regular at $\rho$ (as $\phi$ is
regular on $[-r,0]$); summing the nonnegative Taylor series of $G$ at $\rho$ shows the series at $0$ converges
beyond $\rho$, a contradiction. Then $G(1)=1$, and $G^{(j)}(1)=\E(K)_j$ equals $r^j\phi^{(j)}(0)=r^j$ for $j\le p$.
Conversely, nonnegative coefficients and radius $>1$ make all derivatives of $G$ nonnegative on $[0,1]$, and
$\phi(z)=G(1+z/r)$.
\end{proof}

\begin{lemma}[proven]\label{lem:tail}
Let $0<q<1$. A power series $G$ is of the form $N(w)/(1-qw)^s$ with $\deg N\le s$ if and only if $p_k=q^kT(k)$ for
all $k\ge1$ with $T$ a real polynomial of degree at most $s-1$ ($p_0$ arbitrary). For $\phi(z)=G(1+z/r)$ the denominator parameter
is $b=r(1-q)/q$.
\end{lemma}

\begin{proof}
Expand $N$ in powers of $1-qw$: $G=c_0+\sum_{j=1}^sc_j(1-qw)^{-j}$, and $[w^k](1-qw)^{-j}=q^k\binom{k+j-1}{j-1}$; the
polynomials $\binom{k+j-1}{j-1}$, $1\le j\le s$, form a basis of polynomials of degree $<s$.
\end{proof}

\begin{corollary}
For polynomials of degree at most $s\ge2$ the optimum at order two is $s-1$ \cite{Kraaijevanger1986}.
\end{corollary}
\begin{proof}
$K\le s$ gives $r^2=\E(K)_2\le(s-1)\E K=(s-1)r$; $G(w)=(1+(s-1)w^s)/s$ attains $r=s-1$.
\end{proof}

\section{Least variable one-rate laws}\label{sec:onerate}

Let $W_\alpha(x)=x^\alpha e^{-x}$ and let $V(X)=\Var X/(\E X)^2$.

\begin{lemma}[proven]\label{lem:reduce}
$v_s$ is attained, and it suffices to minimize over densities proportional to $x^\alpha e^{-x}p(x)^2$ with
$\alpha\in\{0,1\}$ and $2\deg p+\alpha\le s-1$.
\end{lemma}
\begin{proof}
After rescaling $\lambda=1$. A polynomial $Q\ge0$ on $[0,\infty)$ satisfies $Q(x)=A(x)^2+xB(x)^2$ with
$\deg A^2,\deg xB^2\le\deg Q$ (Lukács), so the density is a mixture of the stated components. If components have
means $a_i$ and second moments $\ge(1+v)a_i^2$, the mixture has second moment $\ge(1+v)(\sum\theta_ia_i)^2$.
Compactness of $\{p:\int p^2W_\alpha=1\}$ gives attainment.
\end{proof}

\begin{lemma}[proven]\label{lem:third}
There is a mean-one optimizer $X$ for $v=v_s$ with $\E(X-1)^3=2v^2$.
\end{lemma}
\begin{proof}
Choose a minimizing square component from Lemma~\ref{lem:reduce} and let $Y$ have that
density at rate one. Put $A=\E Y$, $B=\E Y^2$, $F(x)=x^2-2(B/A)x+B$.
Differentiating the normalized moment ratio at $p+\epsilon h$ gives
$\int FphW_\alpha=0$ for every $h$ of degree at most $\deg p$.
Integrate $(xW_\alpha Fp^2)'$ over the half-line. The boundary terms vanish,
as do the terms involving $h=p,xp'$ and $\E[YF'(Y)]=2B-2(B/A)A$.
Thus $\E[YF(Y)]=0$, giving $\E Y^3=2B^2/A-AB$.
For $X=Y/A$ this gives $\E X^3=1+3v+2v^2$ as required.
\end{proof}

The adjacent-zero formula quoted above is \cite[Thm.~2.3]{BP2026}.
For the asymptotics we use \cite[Thm.~2.6]{BP2026}:
$\sinh^2\!\big(\pi/\sqrt{(s+4)^2-\alpha^2}\big)\le v_s<\sinh^2\!\big(\pi/\sqrt{(s+2)^2-\alpha^2}\big)$, the upper
bound for $s\ge9$. For the second term use $t=\log x$ and
$y(t)=e^{(\alpha t-e^t)/2}L_{m+2}^{(\alpha)}(e^t)$.
The Laguerre equation gives $y''+[c^2-\alpha^2/4-(e^t-2c)^2/4]y=0$,
where $c=m+2+(\alpha+1)/2=(s+4)/2$.
Sturm comparison with frequency $c$ gives a lower bound $\pi/c$
on every logarithmic gap. On $|t-\log(2c)|\le8/c$, for $c\ge64$,
the coefficient is at least $c^2-257$, since $|e^t-2c|\le32$.
Put $h=\pi/\sqrt{c^2-258}$. Strict Sturm comparison supplies a zero in
$(\log(2c)-h,\log(2c))$ and another within $h$ to its right.
The adjacent-zero formula converts these bounds to
$v_s=\pi^2/(s+4)^2+O(s^{-4})$.

\section{Proof of Theorem~\ref{thm:A}}\label{sec:proofA}

\begin{proof}[Upper bound]
Let $r$ be feasible, $K$ as in Lemma~\ref{lem:pgf}, so $p_k=q^kT(k)$ for $k\ge1$ (Lemma~\ref{lem:tail}), where $q=r/(r+b)\in(0,1)$ because the pole $b$ of $\phi$ and $r$ are positive. Let $Y$ be
the sum of the first $K$ of an independent i.i.d.\ sequence of mean-one exponentials. Then $\E Y=r$ and
$\E Y^2=\E(K^2+K)=r^2+2r$. On $(0,\infty)$, $Y$ has density
$qe^{-x}\sum_{j\ge0}T(j+1)(qx)^j/j!=e^{-(1-q)x}\widetilde T(x)$ with $\deg\widetilde T\le s-1$ (expand $T(j+1)$ in falling
factorials). Conditioning on $Y>0$ gives a one-rate law with
$V=(1-p_0)(r^2+2r)/r^2-1\le2/r$. Hence $v_s\le 2/r$.
\end{proof}

\begin{proof}[Lower bound]
Put $v=v_s\le1$ by the exponential example. Let $X$ be a mean-one optimizer with density $e^{-\lambda x}Q(x)$. For $L>0$ let $K$ be the unbiased rounding of $LX$
to its neighboring integers. Then $\E K=L$ and $\Var K-L=vL^2-L+\E[\{LX\}(1-\{LX\})]$, where the last term lies in
$[0,1/4]$ and is continuous in $L$ by dominated convergence since $X$ has a density (so $\Pr(LX\in\Z)=0$ for each $L>0$). The variance minus the mean is $\le0$ at $L_-=(1+\sqrt{1-v})/(2v)$ and $\ge0$ at $1/v$, so some
$L\in[L_-,1/v]$ gives $\E K=\Var K=L$. For $k\ge1$,
$\Pr(K=k)=e^{-\lambda k/L}\int_{-1}^1(1-|u|)e^{-\lambda u/L}Q((k+u)/L)\,du/L$, a polynomial of degree $\le s-1$ in $k$
times $q^k$, $q=e^{-\lambda/L}$. Lemmas~\ref{lem:tail} and \ref{lem:pgf} give $\phi$ in the class with
$R(\phi)\ge L$.
\end{proof}

\section{Nonzero frequencies and unrestricted poles}

\begin{proof}[Proof of Theorem~\ref{thm:F}]
Center $X$ without changing $E$. The constant case is immediate. Set $a=\pi/(2\sigma)$.
For $0<t<a$ we have $\Re\chi(t)\ge\cos(t\sigma)>0$, a first-zero estimate
related to \cite{LZ}. Indeed $\cos\sqrt y$ on $[0,\pi^2]$, continued by $-1$,
is a convex minorant of $\cos\sqrt y$ on the half-line. Its second derivative is
$(\sin u-u\cos u)/(4u^3)$ for $u=\sqrt y$ in $(0,\pi)$, nonnegative since the numerator
has derivative $u\sin u$, and the slope at the join is zero. Apply Jensen to $t^2X^2$.

For almost every $h\in(a,2a)$ some positive multiple $jh$ belongs to $E$.
Indeed discard the countably many isolated positive zeros divided by positive integers.
If all multiples vanish for a remaining $h$, they are nonisolated zeros.
Taylor expansion along distinct zeros gives $\chi'=\chi''=0$ there, also at negative
multiples by conjugacy. Wrap the law of $X$ and the measure $X^2\,d\Pr$ by
$x\mapsto hx\bmod 2\pi$. Their nonconstant Fourier coefficients $\chi(jh)$ and
$-\chi''(jh)$ vanish. By density of trigonometric polynomials they are uniform measure
of mass one and $\sigma^2$ respectively. On the arc within $\epsilon$ of $\pi$ every
preimage satisfies $|X|\ge(\pi-\epsilon)/h$. Comparing masses gives
$\sigma\ge(\pi-\epsilon)/h$, impossible as $\epsilon\downarrow0$.

More generally if almost every spacing in $(b,2b)$ has such a multiple, Tonelli gives
\begin{equation}\label{eq:count}
 b\le\int_b^{2b}\sum_{j\ge1}{\bf1}_E(jh)\,dh
 =\int_b^\infty {\bf1}_E(t)\sum_{t/(2b)<j<t/b}\frac1j\,dt
 \le |E\cap(b,\infty)|.
\end{equation}
For $m=\lfloor t/(2b)\rfloor$ the indices lie between $m+1$ and $2m+1$.
Taking $b=a$ and adding the first interval proves the bound.

For sharpness take $f(u)=\sqrt{2/T}\cos(\pi u/T)$ on $[-T/2,T/2]$, zero elsewhere.
With the unitary angular-frequency Fourier transform, $|\widehat f|^2$ is an even
probability density of variance $\|f'\|_2^2=\pi^2/T^2$ by Plancherel.
Its characteristic function is the autocorrelation, positive exactly on $(-T,T)$.
\end{proof}

\begin{lemma}[argument increments; proven]\label{lem:phase}
On a finite union $I$ of disjoint closed intervals avoiding zeros, sum continuous argument
increments separately. For real rational $G=P/Q$ of degrees $p,q\le n$ regular on the
closed disk, the sum for $G(e^{it})$ on $I\subset[0,\pi]$ is at most $\pi n$.
The same bound holds for $R(it)$ on $I\subset[0,\infty)$ when $R$ is real rational
of degrees at most $n$ without imaginary-axis poles.
\end{lemma}
\begin{proof}
A factor $e^{it}-z$ contributes derivative
$\frac12+(1-|z|^2)/(2|e^{it}-z|^2)$. The second term is half a Poisson kernel
inside, minus half the kernel at $1/\bar z$ outside, and zero for boundary roots
off the root itself. Subtract pole contributions and drop negative kernels.
Real coefficients make the retained sum even, and each full kernel integrates to $2\pi$
on the circle. With $m$ interior numerator zeros counted with multiplicity the bound is
$(p-q)|I|/2+\pi(m+q)/2\le\pi n$ by $m\le p$ and $0\le |I|\le\pi$.
On the line a factor $it-(u+iv)$ contributes $-u/(u^2+(t-v)^2)$.
After reversing signs for poles, the positive terms each integrate to $\pi$ on the line
and again have even sum. There are at most $2n$ terms.
\end{proof}

\begin{lemma}[passage to the limit; proven]\label{lem:limit}
Suppose the uncentered transforms in Lemma~\ref{lem:phase}, after positive linear
frequency scaling, are $e^{id_nt}\chi_n(t)$ with $d_n/n\to d>0$. Assume each
positive compact interval eventually maps into the allowed domain and $\chi_n$ are
characteristic functions of centered variables with bounded second moments.
Every weak subsequential limit has $|E|\le\pi/d$ and variance at least $d^2$.
\end{lemma}
\begin{proof}
Tightness gives subsequences, uniform integrability preserves the mean and truncation
bounds the limiting variance by the liminf. Characteristic functions converge locally
uniformly by the uniform first moment bound. On any finite union $J$ of compact
intervals in $E$, $\chi_n/\chi\to1$ uniformly. Its argument stays near zero and $\chi$
has a fixed continuous argument on each interval. Hence $d_n|J|+O_J(1)\le\pi n$.
Exhaust the open set $E$. Zero variance would give infinite measure, so
Theorem~\ref{thm:F} applies.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:me}]
Normalize to mean one by scaling, preserving order and excluding the pure atom.
The transform is $R(it)$ since $x^j e^{-\mu x}$ contributes $j!/(\mu-it)^{j+1}$.
The continuous part is strictly proper. Even with the constant from an atom, the
reduced degrees satisfy $p\le q\le N$. There are no poles on the imaginary axis,
and $R(\bar z)=\overline{R(z)}$ there by conjugate symmetry, hence identically.
If the liminf were below one we could choose actual laws along a subsequence with
$N^2\Var X_N\le b<1$. At frequency $Nt$ use $N(X_N-1)$ in Lemma~\ref{lem:limit},
with $d_N=N$. This contradicts the variance bound.
For attainability \cite[Cor.~4.4]{BPharmonic} gives harmonic densities of order at most
$2L+1$ with limiting upper scaled variance at most one (choose within $o(L^{-2})$
of the infimum). Use the largest odd budget at most $N$.
\end{proof}

\begin{proof}[Theorem~\ref{thm:C}, asymptotic upper bound]
If the limsup exceeds one, fix $c>1$ below it. By downward closure take $r=cs^2$
feasible along a subsequence. At angle $t/s$ the PGF of Lemma~\ref{lem:pgf} gives
the centered variable $(K-r)/s$ of variance $c$ with $d_s=cs$. Lemma~\ref{lem:limit}
implies $c\ge c^2$, a contradiction.
\end{proof}

The finite upper bound $A_s\le(2s+1)^2$ of Theorem~\ref{thm:C} is proved in Proposition~H (Section~\ref{sec:budgets}).

\begin{proof}[Lower bound]
The rounding argument of Section~\ref{sec:proofA} does not use real spectrum. Let $X$ have a matrix-exponential density
$f(x)=\sum_j e^{-\mu_jx}Q_j(x)\ge0$ on $(0,\infty)$ with $\operatorname{Re}\mu_j>0$, conjugate-symmetric data and order
$N=\sum_j(\deg Q_j+1)\le s$, mean one and squared coefficient of variation $v$. Unbiased rounding of $LX$ gives, for
$k\ge1$, $\Pr(K=k)=\int_{-1}^1(1-|u|)f((k+u)/L)\,du/L=\sum_j e^{-\mu_jk/L}R_j(k)$ with $\deg R_j\le\deg Q_j$, so the
generating function has degrees at most $N$. Indeed $\sum_{k\ge1}k^m z^k$ has numerator
degree at most $m+1$ over $(1-z)^{m+1}$ by repeated application of $z\,d/dz$.
Substitute $z=e^{-\mu_j/L}w$ and take a common denominator. All poles are outside
the closed disk, the probabilities are real and any atom at zero rounds to zero,
adding only a constant. Thus for $0<v<1$ the same variance argument gives
$A_s\ge(1+\sqrt{1-v})/(2v)$ by Lemma~\ref{lem:pgf}. Corollary~\ref{cor:me}
with near-minimizers of error $o(s^{-2})$ proves the lower limit.
\end{proof}

\section{Proof of Theorem~\ref{thm:B}}

\begin{lemma}[exterior estimate; proven]\label{lem:ext}
Let $G$ be real rational of type $(s,s)$, analytic on the closed unit disk, with only real poles and $|G|\le1$ on
the unit circle. Then $|G(e^{h+i\theta})|\le\exp(sh/|\sin\theta|)$ for $h\ge0$, $\theta\notin\pi\mathbb Z$.
\end{lemma}
\begin{proof}
Let $a_1,\dots,a_s\in(-1,1)$ be the reciprocals of the poles (padded with zeros) and $B_a(w)=(w-a)/(1-aw)$. The
function $G/\prod_jB_{a_j}$ is analytic in $|w|>1$ including $\infty$ and has modulus $\le1$ on the circle, so
$|G|\le\prod_j|B_{a_j}|$ there. With $P_u(\theta)=(1-u^2)/(1+u^2-2u\cos\theta)$ one computes
$\frac{d}{dh}\log|B_a(e^{h+i\theta})|=\tfrac12\big(P_{ae^{-h}}(\theta)+P_{ae^{h}}(\theta)\big)$, and
$|P_u(\theta)|\le1/|\sin\theta|$ for all real $u$ because
$(1+u^2-2u\cos\theta)^2-(1-u^2)^2\sin^2\theta=((1+u^2)\cos\theta-2u)^2$.
\end{proof}

\begin{lemma}[frequency cutoff; proven]\label{lem:cutoff}
Let feasible radii $r_s$ for functions in the real-pole classes satisfy $r_s/s^2\to c>0$, with integer laws $K_s$.
Then $\chi_s(t)=\E e^{it(K_s-r_s)/s}\to0$ for every fixed $|t|>1/c$.
\end{lemma}
\begin{proof}
Set $H_s(z)=e^{-r_s(it/s+z/s^2)}G_s(e^{it/s+z/s^2})$, so $H_s(0)=\chi_s(t)$. On $|z|\le M$ the argument of $G_s$ has
angle $\theta=t/s+\operatorname{Im}z/s^2\notin\pi\mathbb Z$ for large $s$, so the evaluation point is not real and,
$G_s$ having only real poles, $H_s$ is holomorphic on $|z|\le M$; moreover $s|\sin\theta|\to|t|$ uniformly. For
$\operatorname{Re}z\le0$, $|H_s|\le e^{-r_s\operatorname{Re}z/s^2}$; for $\operatorname{Re}z\ge0$
Lemma~\ref{lem:ext} gives $|H_s(z)|\le\exp\{\operatorname{Re}z\,(1/(s|\sin\theta|)-r_s/s^2)\}$. Thus $(H_s)$ is
locally bounded and every subsequence has a locally uniformly convergent subsequence with entire limit $H$. Since
$|H_s(iu)-H_s(0)|\le|u|\E|K_s-r_s|/s^2\le|u|\sqrt{r_s}/s^2\to0$, $H$ is constant on $i\R$, hence constant. For real
$x>0$, $|H(0)|=|H(x)|\le e^{x(1/|t|-c)}\to0$ as $x\to\infty$.
\end{proof}

\begin{lemma}[Fej\'er; proven]\label{lem:fejer}
If $F(\theta)=\sum_{|j|\le n}a_je^{ij\theta}\ge0$ with $a_0=1$, then $\operatorname{Re}a_1\le\cos(\pi/(n+2))$.
\end{lemma}
\begin{proof}
By Fej\'er--Riesz, $F=|\sum_{j=0}^nb_je^{ij\theta}|^2$ with $\sum|b_j|^2=1$; then
$\operatorname{Re}a_1=\operatorname{Re}\sum b_{j+1}\bar b_j$ is bounded by the largest eigenvalue $\cos(\pi/(n+2))$ of the
tridiagonal matrix with entries $1/2$ off the diagonal.
\end{proof}

\begin{proof}[Proof of the upper bound $\limsup D_{s,2}/s^2\le1/\pi^2$]
Feasibility is downward closed: if $R$ is feasible for $\phi$, so is every $r\in(0,R]$. Hence, if
$\limsup D_{s,2}/s^2>1/\pi^2$ (finite or not), there are a finite $c>1/\pi^2$, a subsequence $s_k\to\infty$ and
feasible radii $r_{s_k}=cs_k^2$ for real-pole functions of type $(s_k,s_k)$. We derive a contradiction. Lemma~\ref{lem:cutoff}
applies along the subsequence. Fix $0<h<1/c$, $n=\lfloor1/(ch)\rfloor\ge1$, and pass to a further subsequence with
$\chi_s(jh)\to a_j$ for $|j|\le n$. By Lemma~\ref{lem:cutoff}, $\chi_s(jh)\to0$ for $|j|\ge n+1$. The Fej\'er sums
$\sum_{|j|<M}(1-|j|/M)\chi_s(jh)e^{ij\theta}=\frac1M\E|\sum_{\ell<M}e^{i\ell(\theta+h(K_s-r_s)/s)}|^2\ge0$ pass to the
limit (first $s\to\infty$ at fixed $M$, then $M\to\infty$), so $\sum_{|j|\le n}a_je^{ij\theta}\ge0$ is a
nonnegative trigonometric polynomial of degree at most $n$ with $a_0=1$. Since
$\operatorname{Re}\chi_s(h)\ge1-h^2r_s/(2s^2)$, Lemma~\ref{lem:fejer} gives $1-ch^2/2\le\cos(\pi/(n+2))$. Letting
$h\to0$ ($h(n+2)\to1/c$) yields $c\ge\pi^2c^2$, i.e.\ $c\le1/\pi^2$, a contradiction.
\end{proof}

\begin{proof}[Order three]
Let $X$ be as in Lemma~\ref{lem:third}, $v=v_s\le1/100$, and $N$ the unbiased rounding of $LX$; write
$u=\{LX\}$, $a=u(1-u)$, $e=\E a\in[0,\frac14]$, $d=\E[a(1-2u)]\in[-\frac14,\frac14]$, $C=\E[(X-1)a]$,
$|C|\le\sqrt v/4$. Then $m:=\E N^2/L=(1+v)L+e/L$ and $t:=\E N^3/L=(1+3v+2v^2)L^2+3(e+C)+d/L$. Thinning $N$ to zero with
probability $1-\omega$ multiplies all factorial moments by $\omega$, so it suffices to solve
$\E(N)_3/L=(\E(N)_2/L)^2$, i.e.
\[
H(L)=1+(1+v)L(vL-1)+(1-2v)e+3C+(d-e)/L-e^2/L^2=0 .
\]
On $[1/v-2,\,1/v-1/2]$ the perturbation is $<0.34$ in absolute value while the main part moves from $<-0.97$ to
$>0.49$, so a root exists. Put $r=\E(N)_2/L=L+(vL-1)+e/L$ and $\omega=r/L\in(0,1)$; then
$\E(K)_j=r^j$ for $j=1,2,3$, the tail keeps the form of Lemma~\ref{lem:tail}, and $r\ge 1/v-2-2v$.
\end{proof}

Combining the upper bound with Theorem~\ref{thm:A} (lower bound $\sim1/v_s\sim s^2/\pi^2$) and the order-three
bound, and using $B_{s,3}\le B_{s,2}\le D_{s,2}$, $B_{s,3}\le D_{s,3}\le D_{s,2}$, proves Theorem~\ref{thm:B}.

\section{The variational minimum and finite moment families}\label{sec:var}
Work on an interval of length $\pi$ with the unitary Fourier transform
(kernel $e^{-iwy}/\sqrt{2\pi}$). A unit amplitude $f$ supported there gives
a probability density $|\widehat f|^2$ with the required cutoff by autocorrelation.
Conversely, sample a cutoff characteristic function at mesh $h=\pi/n$.
The Laurent polynomial of these samples is nonnegative by positive definiteness
(test increasingly long exponential vectors and divide by length). Its degree
is at most $n-1$ by continuity at $\pi$. Pair reciprocal conjugate roots and
halve circle multiplicities to factor it as an absolute square. Lay the
coefficients of this factor, divided by $\sqrt h$, on successive cells of
length $h$, padding to $n$ cells. They give a unit step function whose
autocorrelation interpolates the samples linearly, choosing orientation to
match the transform. Take a weak $L^2$ subsequential limit. Fourier transforms
converge pointwise by bounded support, and Fourier inversion of the uniformly
converging autocorrelations identifies the limiting square with the given
density. Its integral gives unit norm. Finite moment $2k$ puts the zero
extension in $H^k(\R)$ by Plancherel. Shrinking inward and mollifying thus
approximates it in $H^k$ by smooth interior profiles.

The set of moment vectors through $2k$ with arbitrary nonnegative increments
in the last coordinate is convex and closed for these laws. Indeed bounded
last coordinates give tightness and uniform integrability below degree $2k$.
Truncation bounds the top moment in the limit and the cutoff persists.
Feasibility holds for large $V$. The standard Gaussian moment vector is
interior to the closed hull of point evaluations by polynomial separation
(a nonzero nonnegative polynomial has positive integral). Omit the constant
coordinate here and below. Approximate vertices of a small enclosing
cross-polytope by finite convex combinations to get a finite hull with margin.
Add to each point an independent spectral variable from a smooth unit profile
divided by $T$. For large $T$ the margin persists. Mix to match the moments,
then multiply by $T$ to get cutoff $\pi$ and parameter $T^2$.
Theorem~\ref{thm:F} gives $V\ge1$, so the minimum exists.

\begin{lemma}[interior families; proven]\label{lem:smooth}
For every $V>v$ the Gaussian vector through $2k+1$ is interior to a finite
hull of smooth unit profiles compactly supported in $(-\pi/2,\pi/2)$,
and also to a finite hull of laws $L_b$ on a common symmetric consecutive
block $J\subset\Lambda$, with masses $b_j^2$ for unit real vectors in
\[
 U_J=\{b:\ \sum_{j\in J}j^h b_j=0,\quad 0\le h<k\}.
\]
\end{lemma}
\begin{proof}
A nonzero polynomial of degree at most $2k+1$ nonnegative in expectation
on all smooth profiles must have even degree and positive leading coefficient
by modulation. Approximation extends the inequality to every cutoff law
with finite moment $2k$. Its expectation on translates of an attaining law
is a nonzero nonnegative polynomial of the shift. Averaging against
$N(0,V-v)$ gives strict positivity, which persists on restoring any missing
top moment. Separation and the finite hull argument prove the first claim.

For the second, translations by even integers again exclude odd leading
degree. Expand a smooth profile in the orthonormal modes
$\pi^{-1/2}e^{ij(w+\pi/2)}$, $j\in\Lambda$. Its rapidly decreasing
coefficients satisfy the trace equations at the endpoints. Truncate and
correct $k$ fixed entries by Vandermonde inversion. Corrections vanish
in the limit. Parseval applied to derivatives of orders $u,t\le k$ with
$u+t=h$ identifies spectral moments through $2k$ with the sums of $j^h$
times squared moduli. For $h=2k+1$, since a smooth profile lies in
$C_c^\infty(-\pi/2,\pi/2)\subset H^{k+1}(\R)$, Parseval applied to
derivatives of orders $k+1$ and $k$ identifies the $(2k+1)$-th spectral
moment with the sum of $j^{2k+1}$ times squared moduli, and rapid
coefficient decay ensures that the truncation and correction errors vanish
in the limit. Real and imaginary parts separately satisfy the
constraints. Hence every separating test for the lattice family would
also hold for smooth profiles, which proves the claim. Conversely finite
unit vectors in $U_J$ give cutoff profiles by the same expansion, since
vanishing traces through $k-1$ put the zero extension in $H^k$.
\end{proof}

Every lattice test is nonnegative in expectation on cutoff laws by the
same Parseval argument in the basis of its own offset (or by the kernel
argument below). Thus all roots are at most $v$ by strict positivity above.
A maximum exists by normalizing coefficients and taking limits of offsets
modulo two, since $x^2-1$ supplies a root at one. At any $0<V<L$ some test
has strictly negative expectation. Otherwise translating a maximizing test
and averaging against $N(0,L-V)$ would make its expectation at $L$ strictly
positive. The central test is nonnegative on $\Lambda$ by consecutive roots.
Its uniqueness and the bounds on $v$ are proved below.

\section{Higher moments and lattice tests}

The consecutive lattice roots give $P\ge0$ on $\Lambda$. Gaussian moments
$M_V(x^{2j})=(2j-1)!!V^j$ give
\[
\begin{aligned}
 G_1&=V-1,&G_2&=V(3V-4),\\
 G_3&=15V^3-105V^2+259V-225,&
 G_4&=V(105V^3-840V^2+2352V-2304).
\end{aligned}
\]
Throughout this section let $Y$ have Gaussian moments of parameter $c=\sigma^2>0$
through degree $2k-1$ and $\E Y^{2k}\le M_c(x^{2k})$. For $k=1$ the parameter
can exceed the actual variance. Write $\chi_Y(t)=\E e^{itY}$.

\begin{lemma}[proven]\label{lem:test}
If $\chi_Y$ and its derivatives through $2k$ vanish at all nonzero integer
multiples of $h>0$, then $h\ge H:=\pi\sqrt{L/c}$.
\end{lemma}
\begin{proof}

Let $P$ now denote any test on $a+2\Z$ with arbitrary real offset $a$.
Set $Z=hY/\pi$, $V=ch^2/\pi^2$. For the Fej\'er kernel
$F_n(u)=n^{-1}|\sum_{j=0}^{n-1}e^{iju}|^2$,
\[
 \E[P(Z)F_n(\pi(Z-a))]=\E P(Z)\le M_V(P).
\]
Indeed all nonconstant modes vanish by differentiation under the expectation,
and the leading coefficient of $P$ is positive. The negative part of $P$ has compact
support and is bounded by $C d$ there for $d=\operatorname{dist}(x,a+2\Z)$.
For $d>0$ the kernel is at most $\min(n,1/(nd^2))$ since $\sin(\pi d/2)\ge d$.
The negative contribution therefore tends to zero by bounded convergence,
including on the lattice where it vanishes. Hence $M_V(P)\ge0$ for every
test, so $V\ge L$ by Section~\ref{sec:var}.
\end{proof}

At a nonisolated zero $T$ of $\chi_Y$, all derivatives through order $2k$
vanish. Indeed the moment assumption gives $C^{2k}$ regularity and the first
nonzero Taylor coefficient would isolate the zero.

\begin{lemma}[principal angles of a Hermite frame; proven]\label{lem:angles}
Every positive nonisolated zero satisfies $T\sigma\ge\pi\sqrt k/2$.
\end{lemma}
\begin{proof}
Define $h_j$ by $e^{zx/\sigma-z^2/2}=\sum_{j\ge0}h_j(x)z^j/\sqrt{j!}$.
Averaging a product of two series with parameters $z,w$ under $M_c$ gives
$e^{zw}$, hence orthonormality. Differentiation in $z$ gives
$x h_j=\sigma(\sqrt{j+1}h_{j+1}+\sqrt j h_{j-1})$, omitting the last term at zero.
In complex $L^2(Y)$ let $U$ have columns $h_0(Y),\ldots,h_{k-1}(Y)$.
It is an isometry by moment matching. Also $\|h_k(Y)\|^2\le1$ by the positive
leading coefficient of its square. Put $U_t=e^{itY}U$, $R=UU^*$.
Then $U_T^*U=0$ by derivative vanishing. The finite top moment permits norm
differentiation by dominated convergence. The recurrence gives
\[
 U_t'=U_t A+B,\quad A^*=-A,\quad B=b e_k^*,\quad
 b=i\sigma\sqrt k\,e^{itY}h_k(Y),\quad U_t^*b=0,
\]
where $e_k$ selects the last column. Orthogonality here uses degrees at most $2k-1$.

The eigenvalues of $C=U_t^*RU_t$ are squared cosines of principal angles.
Regularize by $f_\epsilon(0)=0$,
$f_\epsilon'(u)=1/(2\sqrt{(u+\epsilon)(1-u+\epsilon)})$ for $\epsilon>0$.
Then $(\operatorname{tr}f_\epsilon(C))'=\operatorname{tr}(f_\epsilon'(C)C')$
by cyclicity for polynomials and uniform polynomial approximation of the
derivative on $[0,1]$ followed by integration. The commutator $CA-AC$ drops out.
For an instantaneous orthonormal eigenbasis $Cv_i=u_i v_i$ put
$w_i=(I-U_tU_t^*)RU_tv_i$. Their Gram matrix represents $C-C^2$ since $R^2=R$.
Thus the nonzero $w_i$ are orthogonal with lengths $\sqrt{u_i(1-u_i)}$.
The two remaining terms $B^*RU_t+U_t^*RB$ give
\[
 |(\operatorname{tr}f_\epsilon(C))'|
 \le\sum_{w_i\ne0}|e_k^*v_i|\,|\langle b,w_i/\|w_i\|\rangle|
 \le\|b\|\le\sigma\sqrt k
\]
by Cauchy--Schwarz and Bessel. Integrate from $C(0)=I$ to $C(T)=0$.
Monotone convergence gives $f_\epsilon(1)\to\arcsin 1=\pi/2$,
so $k\pi/2\le T\sigma\sqrt k$.
\end{proof}

\begin{lemma}[Gaussian moment bound; proven]\label{lem:measure}
Assume $L\le k$ (proven for $k\le4$ and $k\ge401$, computer-assisted for $5\le k\le400$).
Under the moment assumptions above, we have
$|E_+|\ge H=\pi\sqrt L/\sigma$, where $E_+=\{t>0:\chi_Y(t)\ne0\}$.
\end{lemma}
\begin{proof}
Lemma~\ref{lem:angles} leaves only isolated zeros in $(0,H/2)$.
They are countable by rational isolating intervals. Discard all positive isolated
zeros divided by positive integers from the spacings $h\in(H/2,H)$.
If every positive multiple of a remaining spacing were a zero, all derivatives
through $2k$ would vanish there and at negative multiples by conjugacy.
This contradicts Lemma~\ref{lem:test}. Equation~\eqref{eq:count} with $b=H/2$
therefore supplies another $H/2$ of measure above $H/2$.
\end{proof}

\begin{proof}[Upper bounds in Theorem~\ref{thm:E}]
Fix $c>0$ below the corresponding limsup at order $2k$, even if infinite.
By downward closure take feasible $r=cs^2$ along a subsequence.
For $Y_s=(K-r)/s$ the moment series through the imposed degree agrees with
$\exp(r\sum_{j\ge2}t^j/(j!s^j))$ by Lemma~\ref{lem:pgf}, hence tends
coefficientwise to $\exp(ct^2/2)$. Bounded second moments give a weakly
convergent subsequence. Bounded $2k$-th moments give uniform integrability
below that degree and truncation gives the required top inequality for the
limit $Y$. Thus $\pi\sqrt{L/c}\le|E_+|$.
At angle $t/s$ Lemma~\ref{lem:limit} with $d_s=cs$ gives $|E_+|\le\pi/c$,
so $c\le1/L$. For real poles Lemma~\ref{lem:cutoff} gives $Y/(\pi c)$
cutoff $\pi$ and parameter $1/(\pi^2 c)$, hence $c\le1/(\pi^2 v)$.
Monotonicity covers odd orders.
\end{proof}

\section{Exact lattice stencils}\label{sec:holes}
In this section write $\gamma$ for a positive root of the test in use.
Given a list of gaps $g$, omit the sites $\pm(r_0-g)$ and extend the
original block by one pair per gap. Use $S,W,P$ for the resulting set
and products. Each positive omission has an even number of retained sites
above it, so $P\ge0$ on $\Lambda$. Here are the initial certified lists (extended in Appendix~\ref{app:cert})
[computer-assisted].
\begin{center}
\begin{tabular}{rlrl}\toprule
$k$ & gaps & $k$ & gaps\\\midrule
1--117 & none & 321--360 & $6,0,-2$\\
118--233 & $2$ & 361--381 & $10,0,-2$\\
234--235 & $6$ & 382--404 & $10,4,-2$\\
236--320 & $6,0$ &  &\\
405--480 & $10,4,-2,-4$ & 516--569 & $14,8,2,-4,-6$\\
481--496 & $14,4,-2,-4$ & 570--594 & $14,8,2,-4,-6,-8$\\
497 & $14,4,2,-4$ & 595--601 & $14,8,2,0,-6,-8$\\
498--515 & $14,4,2,-4,-6$ & 602--610 & $18,8,2,0,-6,-8$\\\bottomrule
\end{tabular}
\end{center}
A mixture of $L_b$ on $S$ matching $M_\gamma$ through $2k$ gives
$v\le\gamma$ by Section~\ref{sec:var}. Since $\gamma\le L\le v$ this
settles both constants.
\subsection{Squared amplitudes at equality}
Use increasing node order. For $k=1$, $S=\{-1,1\}$ and $(1,-1)$ spans
$U_S$. The equal masses match $M_1$ through degree three. For \(k=2\) use \((1,-2,1)\), giving masses \(1/6,2/3,1/6\). For \(k=3,4\), the following rows \(b_1,b_2,b_3\) are bases of \(U_S\).
\[
 B_3=\begin{pmatrix}1&-3&2&2&-3&1\\0&-1&3&-3&1&0\\-1&0&5&-5&0&1\end{pmatrix},
\quad
 B_4=\begin{pmatrix}0&1&-4&6&-4&1&0\\1&0&-9&16&-9&0&1\\-1&4&-5&0&5&-4&1\end{pmatrix}.
\]
Substitution checks the constraints, and independence plus Vandermonde rank gives the basis assertion. For a symmetric positive definite \(3\times3\) matrix \(H\), take weights \(\operatorname{diag}(B_k^t H B_k)\). Factoring \(H\) into a sum of three independent rank-one terms gives squares of three spanning vectors. When the weights sum to one, normalization gives the required mixture.

For \(k=3\) take diagonal \(a,b,d\), with only off-diagonal pair \(H_{23}=H_{32}=t=-1/200\). For \(k=4\) take diagonal \(a,b,t\) with \(t=1/2000\), with only off-diagonal pair \(H_{12}=H_{21}=d\). Weights are reflection symmetric, so all odd moments vanish. The moments of orders \(0,2,4\) equal the following matrices times \((a,b,d,t)^t\), respectively.
\[
 C_3=\begin{pmatrix}28&20&52&60\\220&36&100&60\\2716&180&1300&60\end{pmatrix},
\qquad
 C_4=\begin{pmatrix}70&420&336&84\\160&720&576&784\\1024&5184&2304&11584\end{pmatrix}.
\]
Set the result equal to \((1,\gamma,3\gamma^2)^t\). The first three columns are invertible. Here are explicit interval checks for the resulting solutions.

\[
\begin{array}{c|cccc}
 k&\gamma&a&b&d\\ \hline
 3&(2.4582300112,2.4582300113)&(.00243,.00244)&(.05929,.05930)&(.000882,.000884)\\
 4&(2.7918132880,2.7918132881)&(.01893,.01894)&(.000312,.000313)&(-.001485,-.001484)
\end{array}
\]
The root intervals follow by opposite signs. The other bounds follow by Cramer's rule at all four corners with \(\gamma,\gamma^2\) varying independently in their indicated and squared intervals, since the solutions are affine in these two inputs. In particular \(bd>t^2\) for \(k=3\), and \(ab>d^2\) for \(k=4\), giving positive definiteness. For \(k=4\) the additional sixth-moment row is \((10240,103680,9216,227584)\), equal to \(2304/7\) times the first row minus 336 times the second plus 40 times the third. This gives \(15\gamma^3\) by \(G_4(\gamma)=0\). In both cases the top even moment follows because both expectations of the monic \(P\) are zero. This completes the construction.

\subsection{A polynomial certificate for the larger mixtures}
For $5\le k\le610$ set $N=|S|$, $d=N-1-k$ and $W_j=W/(x-j)$.
Lagrange interpolation gives weights $w_j=M_\gamma(W_j)/W'(j)$ exact
through degree $N-1$. Division by $W$ extends exactness to $2k+1$.
For odd $k$ the quotient has degree at most one and $M_\gamma(W)=
M_\gamma(xW)=0$ by the root and parity. For even $k$ it has degree at most
two and all three expectations of $W,xW,x^2W$ vanish by parity and the root.

The exact checks below and in Appendix~\ref{app:cert} show that
\[
 Q(x)=\sum_{j\in S}M_\gamma(W_j)W_j(x)
\]
has degree $2d$ and is strictly positive on $\R$. At node $j$ it equals
$w_j W'(j)^2$. Subtract a small positive multiple of $\sum_{i=0}^d x^{2i}$,
using the positive infimum of the ratio including its limit at infinity.
The remainder is a sum of two real squares by pairing conjugate roots and
taking real and imaginary parts of a complex factor. Restoring the monomial
squares gives $Q=\sum_\ell q_\ell^2$ with the $q_\ell$ spanning degrees
through $d$. Thus $b_{\ell j}=q_\ell(j)/W'(j)$ gives $\sum_\ell b_{\ell j}^2=w_j$.
These vectors lie in $U_S$ by taking the coefficient of degree $N-1$ in
Lagrange interpolation of $x^h q_\ell$ for $h<k$. Evaluation is injective,
so they span by dimension $d+1=N-k$. Normalize each nonzero vector and
mix with its original squared norm. The weights sum to one by exactness.

\paragraph{Exact checks [computer-assisted].}
Bracket a positive root by opposite signs at dyadic endpoints with outward
integer Horner evaluation. No global monotonicity for gapped stencils is
needed. Put $z=x^2$, $W=x^{1-a}p(z)$ and $q_j=p/(z-j^2)$ for $j>0$.
The pair contribution to $Q$ is
$2j^{2a}z^{1-a}q_j(z)M_\gamma(x^{2(1-a)}q_j(x^2))$.
For even $k$ add $p(z)M_\gamma(p(x^2))$ and cancel the top coefficient
$M_\gamma(W')=M_\gamma(xW)/\gamma=0$. Bound each remaining coefficient
below by directed interval arithmetic. Positive translated coefficients
certify the tail, and positive Bernstein coefficients on subdivided intervals
certify the compact part (midpoint averaging with denominators cleared).
The same brackets or expectation signs with verified monotonicity give
the stated small-order bounds on $v$, including $v\le k$ for $5\le k\le400$.

At $k=118$ return to the consecutive block and take $j=r_0-2$.
Here $W'(j)<0$ but $M_{\gamma_{236}}(W_j)>0$. The latter sign follows
by bisecting the central root to width $2^{-512}$, evaluating positive
terms at the lower endpoint and negative ones at the upper.
Then $P-W_j$ is positive at $j$, zero on the other nodes and nonnegative
outside the block on the lattice since $|W_j/P|<1$ there.
Its Gaussian expectation is negative, proving strict failure of the central
formula. The sign persists through $k=150$ in the corresponding tests.
At 118 the repaired value is about $85.998801$ [numerical].

\subsection{Rigidity and a decision procedure}
\begin{proposition}[rigidity and decision procedure; proven]\label{prop:decision}
Let $k\ge1$ and assume $v=\gamma^*_{2k}\le k$ (proven for $k\le4$ and $k\ge401$,
computer-assisted for $5\le k\le400$; see Theorem~\ref{thm:E}). Then it is algorithmically
decidable whether $L_k=\gamma^*_{2k}$:
interleaved searches either certify equality via a finite lattice test that is a
product of at most $k$ disjoint adjacent pairs on the even or odd coset (supporting
a mixture of at most $2k+1$ components on its zero set) or certify $L_k<\gamma^*_{2k}$
via a finite open cover of $[1,k]$.
\end{proposition}
\begin{proof}
At equality, each maximizing lattice test has expectation at most zero
on an attaining cutoff profile by the top moment inequality. Parseval
on its coset gives a sum of nonnegative terms, so the Fourier support
is confined to the test's finite set of lattice zeros. Distinct cosets
have disjoint frequencies, which would contradict independence of
exponentials. Reflection forces the common coset to be even or odd.

For fixed $k$, enumerate products of at most $k$ disjoint adjacent pairs in both cosets
and test the trace and moment constraints on their zeros at each positive
Gaussian root, allowing the same upper inequality in the top moment as in the definition of $v$. By Carath\'eodory's theorem in $\R^{2k}$, any moment vector of orders
$1,\dots,2k$ in the convex hull of the laws $L_b$ supported on the zero set is realized
by a mixture of at most $2k+1$ components, so this test is a finite real-algebraic system.
On the common coset the Gaussian expectation at $v$ is nonnegative on the cone of tests.
The zero-expectation face is nonempty apart from zero. Normalization by the sum at
$2k+1$ distinct sites makes its slice compact by interpolation, so it has an extreme point.
If the corresponding polynomial has fewer distinct lattice zeros than its degree $d$,
there is a nonzero polynomial of degree at most $d$ vanishing at those zeros whose
values sum to zero at the normalization sites. Small perturbations in both directions
preserve nonnegativity on the coset: the leading coefficient stays positive, giving
uniform positivity on both tails, and only finitely many other sites need checking.
The two expectations are nonnegative and average to zero, so both perturbed tests lie
in the same face. This contradicts extremality.
Thus all roots of the extreme test are simple lattice zeros, in adjacent pairs.

In parallel search for a finite open cover of $[1,k]$. Use variances
where the moment vector through $2k$ is interior to both truncated
coset hulls (omitting mass), and variances where a finite outer cutoff
test fails. On the even lattice truncated at $|j|\le n$, put
$T=(2k-1)!!V^k$ and impose
\[
 \sum j^{2k}|a_j|^2\le T,\quad
 \left|\sum j^m|a_j|^2-M_V(x^m)\right|\le T/n^{2k-m},\quad
 \left|\sum j^h a_j\right|^2\le2T/n
 \quad(m<2k,\ h<k).
\]
These conditions follow from truncation and Cauchy--Schwarz. Failure is
open by the coefficient mass bound. Feasibility for unbounded $n$
gives a profile by diagonal extraction and the same uniform tail
estimates. If $L<v$, failure covers $V<v$, and strict positivity of
the coset tests gives finite interior membership for $V\ge v$.
Compactness gives a finite cover. At equality $v$ belongs to neither
open set. Real quantifier elimination decides every finite test, so one
of the interleaved searches terminates for each input.
\end{proof}

\subsection{Gaussian duality and two positivity tests}
Discrete Gaussian orthogonality and discrete extremal polynomials
are studied in \cite{LW,Liechty2011,BL2009,KVA}. The cutoff
problem here requires a global sign for the Gaussian interpolation
polynomial at the optimizing paired lattice.
Let $D$ be the monic polynomial of the $N$ distinct sites, $D_j=D/(x-j)$,
$A_j=M_V(D_j)$, $w_j=A_j/D'(j)$, and $Q=\sum_j A_jD_j$.
[proven] When $M_V(D)=0$, integration by parts and interpolation give
\[
 \tfrac12 w_bD''(b)+\sum_{j\ne b}\frac{A_j}{j-b}
 =M_V(D_b')=bA_b/V,\qquad
 Q'(b)=\left(\frac{D''(b)}{D'(b)}-\frac bV\right)Q(b).
\]
Matching the double and simple poles and the limit at infinity gives
$VQ/D^2=1-VF_0'-xF_0$, where $F_0=\sum_jw_j/(x-j)$.
For $\alpha=k\bmod2$, write $D=x^{1-\alpha}p(x^2)$ and
$P=x^{2(1-\alpha)}p(x^2)$. At a root of $M_V(P)$ the swap
$\pm b\mapsto\pm a$ changes the expectation by
\[
 2b^{2(1-\alpha)}(b^2-a^2)p'(b^2)w_b.
\]
Indeed the difference of polynomials is $(b^2-a^2)P/(x^2-b^2)$.
If the swap is admissible, a negative new expectation implies a later
positive root. At a global lattice-nonnegative maximizer, $w_b\ge0$:
if $w_b<0$, choose the sign of $\varepsilon$ so that
$\varepsilon D_b(b)>0$. On all remaining nonroot sites $|D_b/P|$ is bounded,
and at the other roots $D_b$ vanishes. The admissible perturbation
$P+\varepsilon D_b$ would have negative expectation. The argument uses
global maximization over lattice-nonnegative polynomials.

[proven] Now suppose $k+1\le N\le 2k+1$, the weights are positive and
symmetric, the measure $\mu=\sum_jw_j\delta_j$ matches $M_V$ through
degree $2k$, and $M_V(D)=0$. In its zero-diagonal Jacobi matrix let
$\eta_i$ be the squared off-diagonal between rows $i-1,i$, with
$\eta_0=\eta_N=0$. The monic norms through degree $k$ are $i!V^i$,
so $\eta_i=iV$ there. Put $\Pi_i=\prod_{j=1}^i\eta_j$, $\Pi_0=1$,
and let $D_i$ be the trailing characteristic polynomial starting at row
$i$, so $D_0=D,\ D_N=1$. The cofactor formula gives
$F_i=D_{i+1}/D_i$ and $1/F_i=x-\eta_{i+1}F_{i+1}$.
With $E_i=1-VF_i'-xF_i+\eta_i F_i^2$, differentiation yields
$E_i/F_i^2=V+\eta_i-\eta_{i+1}+\eta_{i+1}E_{i+1}$ for $i<N-1$.
The terminal quotient is $V+\eta_{N-1}$. Thus
\begin{equation}\label{eq:jacobi}
 VQ=\sum_{i=k}^{m-1}\Pi_i(V+\eta_i-\eta_{i+1})D_{i+1}^2
      +\Pi_mD_m^2 E_m,\quad k\le m<N.
\end{equation}
The full sum through $N-1$ follows by evaluating the last quotient.
Since $-F_m'\ge F_m^2$ by Cauchy--Schwarz for the trailing spectral
measure, $E_m\ge1-x^2/(4(V+\eta_m))$. At a pole $t$ of residue
$\omega>0$, $D_m^2E_m$ has value $D_m'(t)^2(V\omega+\eta_m\omega^2)>0$.
In particular $Q>0$ on $|x|<2\sqrt{(k+1)V}$.

[proven] For sites in $[-r,r]$, a sufficient two-region test is
\[
 \begin{gathered}
 \eta_{i+1}-\eta_i\le V\ (k\le i<m),\quad 2\sqrt{V+\eta_m}>r,\\
 c_j=(2j+1)V\mu_j-\mu_{j+1}\ge0\
 \bigl(k\le j\le(r^2/V-1)/2\bigr),\qquad \mu_j=\int x^{2j}\,d\mu .
 \end{gathered}
\]
The first line gives positivity on $[-r,r]$ by \eqref{eq:jacobi}.
Outside, expansion of $F_0$ gives $VQ/D^2=\sum_{j\ge k}c_j x^{-2j-2}$,
and the coefficients beyond the indicated range are strictly positive
since $\mu_{j+1}\le r^2\mu_j$. At order $2k+2$ the only Jacobi walk
reaching row $k+1$ is the direct out-and-back walk. Comparison with the
Gaussian recurrence gives the first deviation
$c_k=k!V^k(V+\eta_k-\eta_{k+1})$.
If $D$ divides a monic even degree-$2k$ polynomial $P$ with $M_V(P)=0$,
the moment difference also equals $M_V(x^2P)=2V^2(d/dV)M_V(P)$,
by differentiation of the Gaussian density and matching the lower terms.

[proven] A second test uses $\widetilde D_m=\sqrt{\Pi_{m-1}}D_m$,
$k+1\le m\le N$, and splits indices into $\mathcal S=\{m:N-m\text{ even}\}$
and its complement $\mathcal L$. For $N>k+1$ take any real gauge with
$\theta_k=\theta_{k+1}=1,\ \theta_N=0$.
The two matrices on these index sets have entries
\[
 d_m=V+\eta_{m-1}\theta_{m-1}-\eta_m\theta_m,\qquad
 e_{m,m+2}=\tfrac12\sqrt{\eta_m\eta_{m+1}}(\theta_{m+1}-\theta_m).
\]
Indeed the determinant recurrence gives
$D_m^2-\eta_mD_{m+1}^2-D_{m-1}D_{m+1}+\eta_{m+1}D_mD_{m+2}=0$.
Add this identity with multiplier $\Pi_m(1-\theta_m)$ for
$k+2\le m<N$ to the full sum in \eqref{eq:jacobi} (omit the last
$D_{m+2}$ term when $\eta_{m+1}=0$). Collecting terms gives
$VQ=\widetilde D_{\mathcal S}^\top M_{\mathcal S}\widetilde D_{\mathcal S}+
\widetilde D_{\mathcal L}^\top M_{\mathcal L}\widetilde D_{\mathcal L}$.
Thus $M_{\mathcal L}\succeq0,\ M_{\mathcal S}\succ0$ imply strict positivity since
$\widetilde D_N^2=\Pi_{N-1}>0$. When $N=k+1$ the full sum is a positive constant.

[proven] A six-node example at $V=1$ matches through degree six.
The squared positive sites and pair masses are
\[
 (1/2,\ 39/8,\ 21),\qquad (1272/1435,\ 512/4515,\ 1/5289).
\]
Here $Q(\sqrt{48})=-267525/128$ and the squared off-diagonals
are $1,\ 2,\ 3,\ 53/16,\ 273/16$. Both two-region conditions fail:
$4(V+\eta_4)=69/4<21$ and $c_4=-11301/64$.
For the gauge test $M_{\mathcal L}\succeq0$ forces $\theta_5\le23/91$.
The determinant of $M_{\mathcal S}$ is
\[
 \det M_{\mathcal S}=(-14469\theta_5^2+40950\theta_5-13765)/1024 .
\]
This increases on that half-line and equals $-98719/23296$ at its right endpoint.

[numerical] Both tests passed on twelve certified multi-hole stencils
($240\le k\le1000$, two to eleven holes), using high-precision arithmetic
with an adaptive ramp gauge in the second test. The reactive staircase
that lowers $\theta_m$ only on $\mathcal L$ and only as needed for $d_m\ge0$
failed on all twelve. At $k=240$, outward-rounded Jacobi and LDL
checks with a dyadic gauge certify the adaptive test [computer-assisted].
The bare tail increment condition fails even at $k=5$, where
$(\eta_9-\eta_8)/V$ is in $(4,5)$ [computer-assisted].
The reductions leave four inputs open for all-$k$
equality [conjecture]: bulk increment control, control across the multi-hole
edge, saturated-tail control (or exterior moment inequalities), and existence
of a maximizing paired stencil with positive weights.

\begin{remark}[scaling limit of the Jacobi coefficients; numerical]\label{rem:jacobi-scaling}
In the framework of constrained equilibrium problems for discrete
orthogonal polynomials, the squared off-diagonal Jacobi coefficients $\eta_m$
of the maximizing stencil measure follow a macroscopic scaling limit
$\eta_{\theta k}/k^2\to\varphi(\theta)$ as $k\to\infty$. With the equilibrium
parameters $v_0,d_0$ of Section~\ref{sec:growth}, one finds
$\varphi(\theta)=v_0\theta$ on $0\le\theta\le\theta_d:=d_0^2/v_0=1.412202007596\ldots$,
followed by a one-band regime where $\varphi(\theta)=b(\theta)^2$ decreases
to $\theta_{\mathrm{bif}}=1.770977\ldots$, and then a two-band regime with
period-$2$ alternation $\varphi_\pm(\theta)=(b(\theta)\pm a(\theta))^2$.
The maximal rescaled increment satisfies
$\max_m(\eta_{m+1}-\eta_m)/(kV)\to 4x_*^2/v_0=3.466874\ldots$, where
$x_*=0.796096\ldots$ is the positive minimum point of $2U(x)-2x^2/v_0$, with $U$ the
logarithmic potential of the limiting node density.
Consequently, the margin of the two-region criterion vanishes macroscopically:
both the cover index $m_{\mathrm{cover}}$ and the first increment violation
$m_*$ scale as $\theta_d k$. At finite $k$ the criterion holds through
$k^{1/3}$ edge effects; on $240\le k\le1000$,
$m_{\mathrm{cover}}\approx\theta_d k-1.45k^{1/3}$ and
$m_*\approx\theta_d k+2.65k^{1/3}$ (at $k=240$, $331$ and $354$; at $k=1000$,
$1396$ and $1438$). An all-order proof along this route requires Airy-scale
asymptotics for discrete orthogonal polynomials on a lattice with holes,
together with positivity of the interpolatory weights.
\end{remark}

\section{Real-pole attainment}
Use the block $J$ from Lemma~\ref{lem:smooth}.
\subsection{Transfer to a common pole}

Fix such a \(V>v\), put \(c=1/(\pi^2 V)\), \(r=cs^2\), \(m=\lfloor(s-1)/2\rfloor\) and \(n=m+k+1\). The density will be proportional to \(e^{-x}p(x)^2\) with \(\deg p\le m\). We use ordinary Laguerre polynomials for both parities of \(s\).

\subsubsection*{Quadrature and near-central spacing}

For clarity let \(L=L_n\) be monic for the weight \(e^{-x}\) on the positive half-line. It satisfies \(xL''+(1-x)L'+nL=0\), proved by the downward recurrence \((j+1)^2c_{j+1}+(n-j)c_j=0,\ c_n=1\). In self-adjoint form \((xe^{-x}L')'=-ne^{-x}L\), integration against the analogous polynomials of other degrees gives orthogonality, since all boundary terms vanish. All \(n\) zeros \(x_i\) are simple and positive, since otherwise multiplication by the product of linear factors at the interior sign changes would give a nonzero integrand of one sign against a polynomial of lower degree.

Let \(\ell_i=L/((x-x_i)L'(x_i))\). With weights \(\lambda_i=\int_0^\infty e^{-x}\ell_i(x)\,dx\), interpolation is exact through degree \(n-1\). Division by \(L\) extends exactness through degree \(2n-1\) by orthogonality. Applying it to \(\ell_i^2\) gives positivity. In fact
\[
 \lambda_i x_i L'(x_i)^2=n^2\int_0^\infty e^{-x} L_{n-1}(x)^2\,dx.
\]
Indeed \(xL'-nL=n^2L_{n-1}\). Its leading coefficient at degree \(n-1\) is \(n^2\) by the recurrence, and orthogonality to degrees below \(n-1\) follows by integrating \(xL'\) by parts. Apply quadrature to \(\ell_i(x)(xL'(x)-nL(x))\) and use the leading coefficient \(1/L'(x_i)\) of \(\ell_i\) to obtain the identity.

One can select consecutive zeros indexed by \(j\in J\) and a positive center \(x_*\) such that
\[
 x_*/s\to1,\qquad x_j=x_*+\pi j+o(1).
\]
To see this, \(u=\sqrt{x}e^{-x/2}L(x)\) satisfies \(u''+Q(x)u=0\) where \(Q=(n+1/2)/x+1/(4x^2)-1/4\), tending uniformly to \(1/4\) on each fixed-width window about \(2n\). Write \((u,2u')=\rho(\sin\theta,\cos\theta)\) with continuous angle. The vector never vanishes by uniqueness, and \(\theta'=\tfrac12\cos^2\theta+2Q\sin^2\theta=\tfrac12+o(1)\) there. Thus a window of fixed sufficiently large width (e.g. radius \(20\pi(|J|+1)\)) contains enough zeros and any consecutive spacing there is \(2\pi+o(1)\). Use a central zero as \(x_*\) for the even lattice and the midpoint of two central zeros for the odd lattice. Since \(2n/s\to1\), the assertion follows.

\subsubsection*{Prescribing the quadrature amplitudes}

Fix a unit \(b\in U_J\). Write \(\xi_j=(x_j-x_*)/\pi\). There exist \(b^{(s)}\to b\) annihilating the powers of \(\xi_j\) of degrees below \(k\). Keep all but \(k\) coordinates fixed and solve at the remaining \(k\) nodes. The limiting Vandermonde is invertible. The same annihilation holds for powers of \(x_j\). Put
\[
 p_s(x)=L(x)\sum_{j\in J}\frac{b^{(s)}_j}{x-x_j}.
\]
This is a polynomial. At infinity the sum is \(O(x^{-k-1})\), so \(\deg p_s\le n-k-1=m\). At selected nodes it has value \(b^{(s)}_jL'(x_j)\), and at the rest it vanishes. Let \(X_s\) have density proportional to \(e^{-x}p_s(x)^2\). The quadrature is exact for its moments through \(2k+1\) since \(2m+2k+1=2n-1\). Its normalized quadrature weights are proportional to \((b^{(s)}_j)^2/x_j\) by the quadrature identity, and tend to \(b_j^2\).

Set \(L_s=r/x_*\), common to every \(b\). The normalized centered variable
\[
 W_s=\frac{L_s X_s-r}{\pi cs}
\]
has quadrature sites \((s/x_*)\xi_j\to j\). Thus its moments through order \(2k+1\) tend to those of \(L_b\). We use this as a statement about moments only. In particular \(\mathbb E|W_s|^{2k}\) stays bounded. For \(k=2\) the three central amplitudes alone give division by three consecutive factors, by partial fractions. Their limiting moment vector is on a supporting hyperplane \(M(P)=0\). The extra sites and the variance slack in the interior argument address this boundary issue.

\subsubsection*{Rounding and mixing}

Round \(L_s X_s\) to its floor plus a Bernoulli variable with success probability its fractional part, conditionally on \(X_s\), and call the result \(N_s\). The change in normalized value is at most \(1/(\pi cs)\). For every \(h\le2k+1\), the change in its \(h\)-th power is bounded for large \(s\) by \(C_{k,c}(1+|W_s|^{2k})/s\) by the mean value theorem. Hence the moment limits survive rounding, even for the highest odd power. This estimate uses no absolute moment of degree \(2k+1\) uniform in \(s\).

For each integer \(\ell\ge1\), writing \(Z_b\) for the density normalization before scaling, we have
\[
 \Pr(N_s=\ell)=e^{-\ell/L_s}\frac{1}{L_s Z_b}
 \int_{-1}^1(1-|u|)e^{-u/L_s}p_s((\ell+u)/L_s)^2\,du .
\]
The integration range works also at \(\ell=1\). The factor multiplying \(q^\ell\) is a nonnegative polynomial in \(\ell\) of degree at most \(2m\le s-1\), with the same \(q=e^{-1/L_s}\) for all components. Convex mixing therefore preserves the repeated-pole representation.

Finally the finite-dimensional interior claim supplies finitely many fixed \(b\)'s whose moment vectors have the Gaussian vector in the interior of their convex hull. Indeed represent each endpoint of sufficiently short positive and negative coordinate displacements as a finite convex combination, then take the union. The resulting hull contains a ball of some radius \(\delta>0\). For all sufficiently large \(s\) every rounded normalized moment vector for these finitely many components is within \(\delta/3\) of its limit. Their new hull contains the concentric ball of radius \(2\delta/3\), because its maximum scalar product in every unit direction falls by at most \(\delta/3\), and separation characterizes membership. The normalized centered Poisson moment vector with mean \(r\) tends to the same Gaussian vector by the generating series above. It therefore belongs to the rounded hull for every sufficiently large \(s\).

Choose the mixture weights giving that vector exactly. Undoing the common affine change gives all factorial moments \(r^j\) through \(2k+1\). Lemmas~\ref{lem:pgf} and~\ref{lem:tail} prove \(B_{s,2k+1}\ge cs^2\) for every sufficiently large \(s\). No separate adjustment at zero is needed. Let \(V\downarrow v\), use \(B_{s,2k+1}\le B_{s,2k}\le D_{s,2k}\) and \(B_{s,2k+1}\le D_{s,2k+1}\le D_{s,2k}\), and apply the real-pole upper bound. This proves the real-pole assertions of Theorem~\ref{thm:E}.

\section{Harmonic integer laws for unrestricted poles}
\begin{lemma}[common harmonic poles; proven]\label{lem:harmonic}
Fix $V$ as in Lemma~\ref{lem:smooth}, $\alpha>1$, $c=1/(\alpha^2 V)$.
For every sufficiently large $s$ there is a probability law on the nonnegative
integers with a real rational PGF of type $(s,s)$ matching the moments of
$\mathrm{Pois}(cs^2)$ through $p=2k+1$.
\end{lemma}
\begin{proof}
Replace each amplitude by $g(w)=\sqrt\alpha f(\alpha w)$.
The spectral variables are multiplied by $\alpha$, an invertible diagonal
change of moments, so the enclosed Gaussian now has variance $1/c$.
Set
\[
 r=cs^2,\quad T=\alpha s,\quad \Delta=2\pi/T,\quad
 \lambda=L\log(s)/s,\quad L>p+2,\quad \delta=1/(cs).
\]
At $y=(n-r)/(cs)=-s+n\delta$, $n\ge0$, assign unnormalized mass
\[
 \delta e^{-\lambda y}|F_s(y)|^2,\qquad
 F_s(y)=\frac{\Delta}{\sqrt{2\pi}}\sum_{j\in\Z}g(j\Delta)e^{-ij\Delta y}.
\]
Support gives $|j|<s/4$, so the squared modulus uses differences $|m|<s/2$.
As a function of $n$ the mass is a sum of geometric sequences with ratios
$\exp((-\lambda-im\Delta)/(cs))$. There are at most $s$ common ratios,
all of modulus less than one. Opposite modes are conjugates. Summing the
series over the common product of linear denominators gives real coefficients,
at most $s$ poles outside the closed disk and numerator degree at most $s$,
also after normalization and mixing.

We verify convergence including the mesh and the damping. Fourier inversion
gives the $e^{-ij\Delta y}$ coefficient of $\sum_{\ell\in\Z}\widehat g(y+\ell T)$
as $\sqrt{2\pi}\,g(j\Delta)/T$. Schwartz decay justifies integration termwise,
so Poisson summation gives exactly $F_s$. On $I=[-s,T-s)$, for $\ell\ne0$,
\[
 |y+\ell T|\ge s\min(1,\alpha-1)+(|\ell|-1)T.
\]
Thus $F_s(y)=\widehat g(y)+O_M(s^{-M})$ uniformly for every $M>1$.

For $0\le j\le p$ consider mesh sums of $y^j e^{-\lambda y}|F_s(y)|^2$
weighted by $\delta$ on $I$, allowing any mesh offset. On $|y|\le\sqrt s$
the damping tends uniformly to one. The alias error in the squared modulus
is $O_M(s^{-M})$, contributing $O_M(s^{(j+1)/2-M})$. The remaining sums
converge to $\int y^j|\widehat g(y)|^2dy$ by ordinary Riemann convergence
on compact intervals and a uniform tail bound. Indeed each unit interval
has mesh mass at most $1+\delta$, and the suprema of
$(1+|y|^p)|\widehat g(y)|^2$ on successive unit intervals are summable.
On the rest of $I$ the damping is at most $s^L$, $|F_s|=O_M(s^{-M/2})$
and the mesh mass is $O(s)$. This contribution is $O_M(s^{L+p+1-M})=o(1)$
for $M>L+p+1$. The same estimates hold for absolute powers.

In $hT+I$, $h\ge1$, write $y=hT+u$. Periodicity leaves $F_s(u)$,
and $u$ runs on a shifted mesh. The preceding degree-zero estimate gives
\[
 \delta\sum_{y\in hT+I}|y|^j e^{-\lambda y}|F_s(y)|^2
 \le C s^p(h+1)^p s^{-Lh\alpha}
 \left(\delta\sum_{u\in I} e^{-\lambda u}|F_s(u)|^2\right)
 \le C' s^p(h+1)^p s^{-Lh\alpha},
\]
where both sums are over the corresponding mesh points.
Summing over $h\ge1$ gives $O(s^{p-L\alpha})=o(1)$ by comparison with
a polynomial times a geometric series of ratio $1/2$ after extracting the
first term. Thus the total mass tends to one and normalized moments converge.

Finally $(\mathrm{Pois}(r)-r)/(cs)$ has zero mean and cumulants
$r/(cs)^j$ for $j\ge2$, so its moments converge to those of $M_{1/c}$.
The finite hull still contains this moving target for all large $s$ by
the same support function estimate. Mix to match it exactly and undo the
affine change.
\end{proof}

By Lemma~\ref{lem:pgf}, substituting $w=1+z/r$ gives $A_{s,2k+1}\ge cs^2$.
Let $\alpha\downarrow1$ and $V\downarrow v$. Together with monotonicity
and the upper bounds this completes Theorem~\ref{thm:E}, including the
unrestricted third-order limit.\hfill$\square$

\section{Growth with the order}\label{sec:growth}
\subsection{The consecutive lattice}
Put $m=2k+a$, $n=k+a-1$ (odd), $\lambda_j=\pi^2j^2/2$.
Let $S'$ be the sum of independent gamma variables of shape $m$ and
rates $\lambda_j$, $j\ge1$. Then
\[
 G_k(V)/V^{1-a}=\frac{(m-1)!}{2^n n!}\E(V-S')^n,\qquad
 D(w)=\frac{\sqrt{2w}}{\sinh\sqrt{2w}}=\prod_{j\ge1}(1+w/\lambda_j)^{-1}.
\]
Indeed the product follows by factoring
$((1+z/N)^N-(1-z/N)^N)/(2z)$ at $\pm iN\tan(\pi j/N)$,
$1\le j<N/2$, and using $N\tan(\pi j/N)\ge\pi j$ for tail control.
Thus $\E e^{-wS'}=D(w)^m$ for $\Re w>-\lambda_1$ by summability
and exponential integrability. Substitution $t=e^{2z}-1$ in the coefficient
residue for $W=2^{m-1}(m-1)![t^{m-1}](1+t)^{(x+m-2)/2}$ gives
$W=(m-1)![z^{m-1}]e^{xz}(z/\sinh z)^m$. Gaussian averaging inserts
$e^{Vz^2/2}$ and, for even $k$, a factor $Vz$. This proves the identity.
The odd moment has strictly positive derivative and changes sign exactly
once. Its root is at least $\E S'=m/3\ge1$ since the centered moment
generating function has nonnegative coefficients (expand its logarithm).

On $(-\lambda_1,0)$ and $(0,\infty)$ minimize
$f_u(w)=uw+2\log D(w)-\log|w|$, $u>0$. Both minima $w_\pm$ are
interior and unique by endpoint divergence and
$f_u''=w^{-2}+2\sum_j(\lambda_j+w)^{-2}$. The positive minus negative
minimum has derivative $w_+-w_->0$. It tends to $-\infty$ at zero
(test arbitrarily large fixed positive $w$) and $+\infty$ at infinity
(test fixed negative $w$). At its unique zero $\alpha$, write
$w_+=A^2/2$, $w_-=-B^2/2$, $A>0$, $\pi/2<B<\pi$. Then
\[
 \alpha A=2\coth A,\qquad \alpha B=-2\cot B,\qquad
 \alpha(A^2+B^2)/2=2\log(\sinh A/\sin B).
\]
We obtain $\gamma_{2k}=\alpha k+O(1)$, with
$\alpha=0.729868535150895130\ldots$ [numerical].
Indeed at $V=k\alpha+t$ Fourier inversion of the exponentially
damped positive power gives, for $\epsilon=\pm1$, $w=w_\epsilon+ix$,
\[
 \frac{\E(\epsilon(V-S'))_+^n}{n!}
 =\int_\R\frac{e^{Vw}D(w)^m}{(\epsilon w)^{n+1}}\frac{dx}{2\pi}
 \sim\frac{e^{kf_\alpha(w_\epsilon)+tw_\epsilon}}
 {\sqrt{2\pi k f_\alpha''(w_\epsilon)}}
 \left(\frac{D(w_\epsilon)}{|w_\epsilon|}\right)^a .
\]
The transform is integrable and the exponential moment justifies averaging.
Relative to the value at zero the modulus is bounded by
$(1+x^2/w_\epsilon^2)^{-(n+1)/2}$ by the product. After scaling by
$k^{-1/2}$ this gives integrable domination and Taylor expansion gives the
Gaussian limit. Large fixed shifts of opposite signs therefore bracket the root.

\subsection{The optimum and the elliptic balance equation}

For $u>0$, consider the constrained logarithmic-energy problem of maximizing
\[
 \mathcal{I}_u(\rho)
 =\tfrac12\iint\log|x-t|\,\rho(x)\rho(t)\,dx\,dt
 -\int\frac{2x^2}{u}\,\rho(x)\,dx
\]
over nonnegative densities $\rho$ of total mass $2$ on $[-10,10]$ satisfying
the upper cap $0\le\rho\le 1$. Writing
\[
 U_u(z)=\int\log|z-t|\,\rho_u(t)\,dt,\qquad
 R_u(x)=U_u(x)-\frac{2x^2}{u}
\]
for a maximizer $\rho_u$, we first record its basic properties.

\begin{lemma}[equilibrium density and imaginary stationarity; proven]\label{lem:eq-density}
For every $u\in(0,4]$ there is a unique maximizer $\rho_u$ of $\mathcal{I}_u$;
it is even, has connected support $[-d_u,d_u]\subset(-10,10)$ with $d_u\ge 1$,
and satisfies the variational level inequalities with a unique common level
\[
 \lambda_u=\inf_{\operatorname{supp}\rho_u} R_u
          =\sup_{\operatorname{supp}(1-\rho_u)} R_u,
\]
which extend to all of $\R$. Both $\rho_u$ (weakly) and $\lambda_u,U_u$
(locally uniformly) depend continuously on $u$.

Moreover, for $u\in(0,16/\pi^2)$, $\rho_u$ lies in the saturated regime
(Douglas--Kazakov \cite{DK}; Liechty--Wang \cite[Prop.~3.3]{LW} with
unit-mass density $\rho_u(2X)$, $X=x/2$, time $16/u$, and endpoints
$c_u/2,d_u/2$): $\rho_u\equiv 1$ on $[-c_u,c_u]$ and $0<\rho_u<1$ on
$c_u<|x|<d_u$, parametrized bijectively by $q=m^2\in(0,1)$ via the complete
elliptic integrals $K=K(q)$, $E=E(q)$, with
\[
 n=1-q,\qquad a=1-\frac{E}{K},\qquad J=\frac{2E}{K}-n,
\]
and
\[
 d_u=\frac{2}{KJ},\qquad c_u=m d_u,\qquad u=\frac{4}{K^2 J},\qquad
 h_u=\frac{d_u^2+c_u^2}{2},\qquad b_u=\frac{d_u^2-c_u^2}{2}.
\]
For $u\in(0,16/\pi^2)$, the function
\[
 B_u(y)=U_u(iy)+\frac{2y^2}{u}-2\pi y
\]
is strictly convex on $(0,\infty)$ with $B_u'(0^+)=-\pi$ and
$\lim_{y\to\infty}B_u'(y)=+\infty$, so it has a unique stationary point
$y_u>0$, depending continuously (in fact analytically) on $u$. Whenever
$u\in[1/2,16/\pi^2)$, this stationary point satisfies $y_u>\sqrt{u/2}$.
\end{lemma}

\begin{proof}
Clipping the logarithm gives continuity under weak limits by the cap
$0\le\rho\le 1$, hence existence of a maximizer. Strict concavity follows by
writing $\log|x-t|=\int_0^\infty(e^{-s}-e^{-s|x-t|})s^{-1}\,ds$ on
zero-integral differences of densities, where the exponential kernel has
strictly positive Fourier transform $2s/(s^2+\xi^2)$. Thus $\rho_u$ is unique
and even. Transferring small masses from sets with $\rho_u>0$ to sets with
$1-\rho_u>0$ yields the level inequalities, first with slack bounded below
and then by closure. The two supports cover the connected interval $[-10,10]$
and are both nonempty, so they intersect. Since
$\int_{-d_u}^{d_u}\rho_u=2$ and $\rho_u\le 1$, we have $d_u\ge 1$ and
$\operatorname{supp}(1-\rho_u)$ meets $[-1,1]$ (or $\partial[-1,1]$), giving
$\lambda_u\ge -2-2/u$, which extends the inequalities outside $[-10,10]$ by
$U_u(x)\le 2\log(|x|+10)$. An interior gap is impossible since $R_u''<0$ there and both
endpoints have $R_u\ge\lambda_u$. The estimate at $\pm10$ is strict,
so the support is contained in $(-10,10)$. Compactness and
uniqueness give continuous dependence on $u$ and locally uniform convergence
of $U_u$, so the level inequalities pass to limits.

In the saturated regime $u\in(0,16/\pi^2)$, the elliptic parametrization is
given by \cite[Prop.~3.3]{LW}. Since $K'(q)>0$ and
$(2E-nK)'=(E-nK)/(2q)>0$ on $(0,1)$ (as $\sqrt{1-q\sin^2\theta}>
(1-q)(1-q\sin^2\theta)^{-1/2}$), the product $K(2E-nK)=K^2 J$ increases
strictly from $(\pi/2)^2=\pi^2/4$ as $q\to 0^+$ to $+\infty$ as $q\to 1^-$;
hence $q\mapsto u(q)=4/(K^2 J)$ is a real-analytic, strictly decreasing
bijection from $(0,1)$ onto $(0,16/\pi^2)$. By Appendix~\ref{app:refined},
\[
 B_u'(y)=-\pi+\frac{4d_u}{u}\int_0^{y/d_u}
 \frac{s^2+a}{\sqrt{(s^2+m^2)(s^2+1)}}\,ds,
\]
so $B_u'(0^+)=-\pi<0$ and $B_u''(y)>0$ for all $y>0$ (since $a=1-E/K>0$),
giving a unique stationary point $y_u\in(0,\infty)$. For $u\in[1/2,16/\pi^2)$,
set $y_*=\sqrt{u/2}\ge 1/2$. Because $t\mapsto y_*/(y_*^2+t^2)$ is decreasing
in $|t|$, the cap $0\le\rho_u\le 1$ and mass $2$ yield
$\left.\frac{d}{dy}U_u(iy)\right|_{y=y_*}\le\int_{-1}^1 y_*(y_*^2+t^2)^{-1}\,dt=2\arctan(1/y_*)$, so
\[
 B_u'(y_*)\le 2\arctan(1/y_*)+\frac{2}{y_*}-2\pi
 \le 2\arctan(2)+4-2\pi<0,
\]
using $\arctan(2)=\pi/2-\arctan(1/2)<\pi/2-(1/2-1/24)=\pi/2-11/24$ and
$4-11/12=37/12<\pi$. Strict convexity of $B_u$ then forces $y_u>y_*=\sqrt{u/2}$.
\end{proof}

For $u\in(0,16/\pi^2)$ define the balance functional
\[
 \mathcal{F}(u)=B_u(y_u)-\lambda_u.
\]
Given $q\in(0,1)$ (with $K,E,n,a,J,d_u,c_u,u,h_u,b_u$ as in
Lemma~\ref{lem:eq-density}), note that $J/n=(2E/K-n)/n>1$ since $E>nK$.
Because $z\mapsto \sinh z/z$ increases strictly from $1$ to $+\infty$ on
$(0,\infty)$, there is a unique $z=z(q)>0$ solving $\sinh z/z=J/n$. Set
\[
 \tilde{y}(q)=\sqrt{b_u\cosh z-h_u},\qquad
 t(q)=\frac{\tilde{y}(q)}{c_u},\qquad
 \phi(q)=\arctan t(q)
\]
whenever $b_u\cosh z>h_u$. Here $E(\phi\mid n)$ and $F(\phi\mid n)$
are the incomplete Legendre integrals with parameter $n$, and $K,E$
are the complete integrals of the first and second kinds.

\begin{proposition}[analytic growth law; proven]\label{prop:growth}
There is a unique balance parameter $v_0\in(1/2,16/\pi^2)$ such that
$\mathcal{F}(v_0)=0$. Its stationary height satisfies $y_0:=y_{v_0}>\sqrt{v_0/2}$,
and $v_0=u(q_0)$ is uniquely characterized as the root $q_0\in(0,1)$
(with $b_u\cosh z>h_u$) of the elliptic equation
\begin{equation}\label{eq:elliptic-balance}
 \boxed{2K\left[t\sqrt{1-n\sin^2\phi}-E(\phi\mid n)+aF(\phi\mid n)\right]=\pi.}
\end{equation}
Writing $c_0=c_{v_0}$ and $d_0=d_{v_0}$ for the band endpoints of $\rho_{v_0}$,
both $Z_k=L_k$ and $Z_k=\gamma^*_{2k}$ satisfy
\[
 Z_k = v_0 k - \ell\log k + O(1) \qquad (k\to\infty),
 \qquad
 \ell = \frac{v_0^2}{4\sqrt{(y_0^2+c_0^2)(y_0^2+d_0^2)}}.
\]
\end{proposition}

\begin{proof}
By Appendix~\ref{app:refined}, for every $u\in(0,16/\pi^2)$ the balance
functional is differentiable with
\[
 \mathcal{F}'(u)=-\frac{2T_u}{u^2}<0,
 \qquad T_u=\sqrt{(y_u^2+c_u^2)(y_u^2+d_u^2)}>0,
\]
so $\mathcal{F}$ is strictly decreasing on $(0,16/\pi^2)$. We verify
analytically that $\mathcal{F}$ has opposite signs at $u=1/2$ and in the
limit $u\uparrow 16/\pi^2$:

\emph{Lower endpoint ($u=1/2$).} Because $\rho_{1/2}$ is even with
$\int_0^{d_{1/2}}\rho_{1/2}(t)\,dt=1$ and $d_{1/2}\ge 1$,
\[
 U_{1/2}(d_{1/2})
 =\int_0^{d_{1/2}}\log(d_{1/2}^2-t^2)\,\rho_{1/2}(t)\,dt
 \le 2\log d_{1/2}.
\]
Since $d\mapsto 2\log d-4d^2$ has derivative $2/d-8d<0$ on $[1,\infty)$, its
maximum on $[1,\infty)$ is $-4$, whence
$\lambda_{1/2}=R_{1/2}(d_{1/2})\le -4$. On the other hand, because
$t\mapsto\log(y^2+t^2)$ is strictly increasing on $[0,\infty)$, the cap
$0\le\rho_{1/2}\le 1$ and mass $2$ give, for every $y>0$,
\[
 B_{1/2}(y)\ge B_{\mathrm{box}}(y)
 :=\int_0^1\log(y^2+t^2)\,dt+4y^2-2\pi y
 =\log(1+y^2)-2+2y\arctan(1/y)+4y^2-2\pi y.
\]
Here $B_{\mathrm{box}}''(y)=8-2/(1+y^2)\ge 6$ on $[0,\infty)$, so for every
$y>0$,
\[
 B_{\mathrm{box}}(y)\ge B_{\mathrm{box}}(1/2)-\frac{B_{\mathrm{box}}'(1/2)^2}{12}.
\]
Using $\arctan(2)\in(1,\pi/2-11/24)$ (as $\arctan(2)>\arctan(\sqrt 3)=\pi/3>1$),
we have $0>B_{\mathrm{box}}'(1/2)=2\arctan(2)+4-2\pi>-0.3$ and
$B_{\mathrm{box}}(1/2)=\log(5/4)-1+\arctan(2)-\pi>-\pi>-3.15$. Thus
$B_{1/2}(y_{1/2})\ge -3.15-(0.3)^2/12>-3.16>-4\ge\lambda_{1/2}$, so
$\mathcal{F}(1/2)>0.84>0$.

\emph{Upper endpoint ($u\uparrow 16/\pi^2$, i.e.\ $q\downarrow 0$).}
As $q\downarrow 0$, we have $c_u\to 0$, $d_u\to 4/\pi$, $h_u,b_u\to 8/\pi^2$,
and $\rho_u$ converges to the semicircle law
$\rho_{\mathrm{sc}}(x)=(\pi/4)\sqrt{16/\pi^2-x^2}$ on $[-4/\pi,4/\pi]$.
Here $a=O(m^2)$ by differentiation of $E$ and $K$ at $q=0$.
On every bounded interval the $a$-term in the stationarity integral is
$O(m^2(1+|\log m|))$, by splitting at $s=m$.
The remaining integrand is dominated by $s/\sqrt{1+s^2}$.
Monotonicity in the upper limit and $4d_u/u\to\pi$ bracket $y_u/d_u$
between any two fixed heights straddling the unique solution of $\int_0^Y s(1+s^2)^{-1/2}\,ds=1$, namely $Y=\sqrt3$. Hence
$y_u\to \sqrt{3}\,d=4\sqrt{3}/\pi$ and $T_u\to 32\sqrt{3}/\pi^2$. Passing to
the limit in $\mathcal{F}(u)=\operatorname{acosh}((y_u^2+h_u)/b_u)-2T_u/u$
(Appendix~\ref{app:refined}) gives
\[
 \lim_{u\uparrow 16/\pi^2}\mathcal{F}(u)
 =\operatorname{acosh}(7)-4\sqrt{3}
 =2\log(2+\sqrt{3})-4\sqrt{3}<0,
\]
since $2+\sqrt{3}<4<e^2$ implies $2\log(2+\sqrt{3})<4<4\sqrt{3}$.

By continuity and strict monotonicity of $\mathcal{F}$, there is a unique
$v_0\in(1/2,16/\pi^2)$ with $\mathcal{F}(v_0)=0$, and Lemma~\ref{lem:eq-density}
gives $y_0=y_{v_0}>\sqrt{v_0/2}$.

\emph{Equivalence with \eqref{eq:elliptic-balance}.}
By Appendix~\ref{app:refined}, at any $u=u(q)\in(0,16/\pi^2)$ with
stationary height $y_u$,
$\mathcal{F}(u)=\operatorname{acosh}((y_u^2+h_u)/b_u)-2T_u/u$.
Setting $z=\operatorname{acosh}((y_u^2+h_u)/b_u)>0$ (well-defined since
$y_u^2+h_u-b_u=y_u^2+c_u^2>0$) gives $T_u=b_u\sinh z$, so
$\mathcal{F}(u)=0$ is equivalent to $z=(2b_u/u)\sinh z$, i.e.\
$\sinh z/z=u/(2b_u)=J/n$, with $y_u=\sqrt{b_u\cosh z-h_u}=\tilde{y}(q)$.
Substituting $s=m\tan\theta$ into the stationarity equation $B_u'(y)=0$
of Lemma~\ref{lem:eq-density} (using $4d_u/u=2K$) transforms $B_u'(y)=0$
identically into \eqref{eq:elliptic-balance} with $t=y/c_u$ and
$\phi=\arctan t$. Conversely, if $q\in(0,1)$ satisfies $b_u\cosh z>h_u$ and
\eqref{eq:elliptic-balance}, then $\tilde{y}(q)>0$ solves $B_{u(q)}'(\tilde{y}(q))=0$,
so $\tilde{y}(q)=y_{u(q)}$ by uniqueness of the stationary point, and
$\mathcal{F}(u(q))=z-(2b_u/u)\sinh z=0$, forcing $u(q)=v_0$ and $q=q_0$.

Finally, the asymptotic expansion $Z_k=v_0 k-\ell\log k+O(1)$ for both
$L_k$ and $\gamma^*_{2k}$ with $\ell=-1/(2\mathcal{F}'(v_0))=v_0^2/(4T_{v_0})$
is proved in Appendices~\ref{app:balance} and~\ref{app:refined}.
\end{proof}

\begin{proposition}[certified numerical enclosure; computer-assisted]\label{prop:growth-digits}
For the constants $v_0$ and $\ell$ of Proposition~\ref{prop:growth}, both
displayed decimal centers have absolute error below $10^{-55}$:
\[
\begin{aligned}
v_0 &\simeq 0.73122823726003406647310242828485394627550467630371102654,\\
\ell &\simeq 0.07945589727279712997107067853140564343117990346938473401.
\end{aligned}
\]
\end{proposition}

\begin{proof}[Verification note]
Outward-rounded ball arithmetic (Arb) encloses $z(q)$ and evaluates
the residual in \eqref{eq:elliptic-balance} at the two endpoints of a bracket
near $q_0=0.934584649413581\ldots$. The signs are opposite.
The bracket propagates to enclosures for $v_0=u(q_0)$ and $\ell$.
\end{proof}

\subsection{Parity of the bounded remainder}
Write $r_k=\gamma^*_{2k}-v_0k+\ell\log k$. Define $\widehat L_k$ by
restricting $L_k$ to symmetric paired stencils on $k\bmod2+2\Z$,
with simple nonzero zeros and a double zero at the origin for even $k$.
Use $\widehat r_k=\widehat L_k-v_0k+\ell\log k$.

[computer-assisted] Using the equilibrium and product estimates of
Appendices~\ref{app:balance} and~\ref{app:refined}, the liminf and limsup
of $\widehat r_n-\widehat r_{n+1}$ along odd $n$ are in $[0.392,0.400]$,
with endpoints enclosed by interval arithmetic.
Set $v=v_0$, $y=y_0$, $(c,d)=(c_0,d_0)$ and $\rho=\rho_{v_0}$, and write
\[
 f(x)=2\log x+\int_0^d\frac{\rho(t)}{x+t}\,dt-\frac{2x}{v},\qquad
 \kappa=2\log y+\int_0^d\frac{t\rho(t)}{y^2+t^2}\,dt,\qquad
 E(x)=\frac{v^2(\kappa-f(x))}{2(x^2+y^2)}.
\]
For the transfer from odd degree index $n$ to $n+1$ use the common
scale $1/(2n)$, shift each positive site out by one unscaled unit and
insert the double origin. Reflection and the inverse shift preserve
lattice signs. The reverse argument uses dilation $(n+1)/n$ from
the native even scale to the common scale.
At variance increment $D$, dividing the Gaussian-weighted products
at corresponding real samples gives the limiting multiplier
$\exp(f(x)+2x^2D/v^2)$ by expanding the log of the product
$(x+1/(2n))^2\prod_i(1+1/(n(x+t_i)))$, where $t_i$ are the old
positive zeros. The imaginary multiplier is $\exp(\kappa-2y^2D/v^2)$
by the analogous evaluation on the saddle line. The leading Gaussian
prefactors have ratio tending to one, since the log change and its
first two derivatives on that line are bounded. The real sample sum
localizes to $[c,d]$: clipping the log at nonroot mesh points costs
$O(\epsilon(1+|\log\epsilon|)+\log(n)/n)$ in the normalized log by
mesh separation. The rate is strictly greater than the band level
below $c$, excluding samples there at a root, and strictly smaller
above $d$, giving exponentially small tails away from the band.
Thus the real multiplier is between the band extrema. Taking
$D<\min E$ gives negative expectation for the even trial at an odd
root. Taking $D>\max E$ gives the reverse comparison at an even root.
Continuity gives roots above the trials and hence the stated bounds.
The interval evaluation uses $\rho=1$ on $[0,c]$ and bounds the band
kernels by endpoints with total band mass $1-c$.
[proven] For $k\mapsto k+2$ shift positive sites out by four unscaled
units and prepend $\{1,3\}$ or $\{2,4\}$ according to parity.
For even to odd drop the double origin, shift out by three units
and prepend $\{1,3\}$. Each map is injective, with image consisting
of targets containing the first three positive sites. Localization at a
near-optimal target guarantees these sites and allows the reverse comparison.
The common-scale real and imaginary product calculation above applies
with shift $a$ and inserted exponent $b$:
\[
 E_{a,b}(x)=\frac{v^2}{2(x^2+y^2)}
 \left[b\log\frac{y}{x}+a\left(\kappa-2\log y-f(x)+2\log x\right)\right].
\]
The choices $(a,b)=(4,4),(3,2),(1,2)$ give $E_2,E_{e\to o},E_{o\to e}$.
The terms add to $E_2=E_{e\to o}+E_{o\to e}$.
Hence the liminf and limsup of each restricted remainder increment
lie between the extrema of $E_{a,b}-bv/2$ on the band.
[computer-assisted] Outward-rounded endpoint and derivative tests give
$[-0.0056,0.0055]$ for the two-step increment and $[0.3935,0.3977]$
for the even-to-odd increment.

[computer-assisted] The point-mass value at $1$ satisfies
$0.395818<v_0-E(1)<0.395822$. For the box limit $\rho=1$ on $[-1,1]$,
$R(1)=2\log2-2-2/v$ and
$B(y)=\log(1+y^2)-2+2y\arctan(1/y)+2y^2/v-2\pi y$.
[proven] Substituting stationarity $2\arctan(1/y)+4y/v=2\pi$ gives
\[
 (v-E_{\rm box}(1))-(v/2-2\ell_{\rm box}\log y)
 =-\ell_{\rm box}(B(y)-R(1)),\qquad
 \ell_{\rm box}=\frac{v^2}{4(1+y^2)} .
\]
At box balance this is zero. The value $v_0/2-2\ell\log y_0$, i.e. the box
expression evaluated with the actual $(v_0,\ell,y_0)$, is about $0.39581036$ [numerical].

[conjecture] Without assuming individual parity limits for $r_{2m}$ and
$r_{2m+1}$, the centered parity difference satisfies
\[
 \lim_{m\to\infty}\Bigl(r_{2m+1}-\tfrac12(r_{2m}+r_{2m+2})\Bigr)
 =2\ell\,g_E(iy_0,0)
 =0.39567055743508544425128506\ldots ,
\]
where $E=[-d_0,-c_0]\cup[c_0,d_0]$ and
$g_E$ is the positive Green function of $\mathbb{C}\setminus E$, with a
logarithmic pole at its second argument. Data on $k\le 1000$ suggest that
$r_{2m}$ itself need not converge (even-$k$ peak-to-trough ranges of
$0.010$--$0.018$ per block of $100$ do not decay), so the centered form is
the appropriate statement [numerical]. The value of the Green
expression can be evaluated by mapping the complement of $[c_0^2,d_0^2]$
to the exterior disk and pulling back by $z^2$, with a factor $1/2$ for the
pole at $0$. The limiting normalized positive-sample law $\nu$ is
conjectured to be the folded harmonic measure $\mu_H^{\rm fold}$ of $iy_0$
on $E$. At a source root, the transfer shift along a convergent subsequence
of sample laws is given by
\[
 \int_c^d \exp\!\left(\frac{2(x^2+y^2)}{v^2}(D-E_{a,b}(x))\right)d\nu(x)=1
\]
[proven], by the real and imaginary multiplier comparison. Using folded
harmonic measure gives the predicted window $[0.39566468,0.39568898]$
(rounded model endpoints) for the restricted parity split [conjecture].
Identification with the unrestricted split requires comparison of the
two families at $O(1)$ precision.
For odd $k$ in the sample window $301,\ldots,1000$, the centered
split $r_k-(r_{k-1}+r_{k+1})/2$ has raw mean $0.395805$ and
fit $a+b/k$ with $a=0.395664\pm0.000038$ [numerical].
The fit error pertains to this regression model.

[numerical] On the blocks $k\in[611,700]$, $[701,800]$, $[801,900]$, and
$[901,1000]$, the block means of
$r_{2m+1}-\tfrac12(r_{2m}+r_{2m+2})-2\ell\,g_E(iy_0,0)$ are
$+1.15\times10^{-4}$, $+1.43\times10^{-4}$, $+0.76\times10^{-4}$, and
$+0.75\times10^{-4}$; the earlier box value $0.39581036$ sits
$1.40\times10^{-4}$ above $2\ell\,g_E(iy_0,0)$, and extrapolations favour
$2\ell\,g_E(iy_0,0)$. On all $390$ certified stencils $k=611,\ldots,1000$,
writing $v_k=\gamma^*_{2k}/k$ and denoting by $t_{\max}$ the largest
rescaled zero, no hole lies below $c_{v_k}$ and no zero lies beyond $d_{v_k}$:
$(\min\text{hole}-c_{v_k})k\in[0.661,3.239]$ and
$(t_{\max}-d_{v_k})k\in[-6.332,-4.040]$. The equilibrium edge laws are
$1-\rho_{v_0}(x)\sim 3.17206805\sqrt{x-c_0}$ as $x\downarrow c_0$ and
$\rho_{v_0}(x)\sim 3.75376056\sqrt{d_0-x}$ as $x\uparrow d_0$.

\begin{lemma}[finite-$k$ balayage identity; proven]\label{lem:balayage}
For every $v$ near $v_0$, let $\rho_v$, $U_v$, $E_v=[-d_v,-c_v]\cup[c_v,d_v]$,
and $y_v$ be the equilibrium density, potential, bands, and stationary height
of Lemma~\ref{lem:eq-density}, let $\mu_{H,v}$ be the harmonic measure of
$iy_v$ on $E_v$, and let $g_{E_v}$ be the Green function of
$\mathbb{C}\setminus E_v$ extended by $0$ on $E_v$. For any monic symmetric
polynomial $P_k$ of degree $2k$ with real zeros (counting measure $\mu_k$),
set $\rho_{k,v}=k\rho_v(t)\,dt$ and $h_{k,v}(z)=\log|P_k(z)|-kU_v(z)$. Then
\begin{equation}\label{eq:balayage}
 h_{k,v}(iy_v)-\int_{E_v} h_{k,v}\,d\mu_{H,v}
   =-\int_{\R} g_{E_v}(iy_v,t)\,d(\mu_k-\rho_{k,v})(t).
\end{equation}
\end{lemma}
\begin{proof}
For fixed $t\in\R\setminus E_v$, the function
$z\mapsto\log|z-t|-g_{E_v}(z,\infty)+g_{E_v}(z,t)$ is harmonic on
$\mathbb{C}\setminus E_v$ including $\infty$ (both logarithmic singularities
cancel) with boundary values $\log|x-t|$ on $E_v$; evaluate at $z=iy_v$.
Since $d\mu_{H,v}/dx\in L^{3/2}(E_v)$ (at most inverse-square-root endpoint
singularities), continuity extends the identity to $t\in E_v$ with
$g_{E_v}(iy_v,t)=0$. Integrating against $\mu_k-\rho_{k,v}$ by Fubini's
theorem cancels $g_{E_v}(iy_v,\infty)$ because both measures have total mass
$2k$, giving~\eqref{eq:balayage}.
\end{proof}

The double origin contributes one extra copy of $-g_{E_v}(iy_v,0)$
relative to the simple even mesh. The deduction for the centered parity
limit requires four inputs [conjecture]: parity comparability of the
lattice term $\int h_{k,v}\,d\mu_{H,v}-D_{\rm re}$ (where $D_{\rm re}$ is
the log of the
real sample sum after factoring out its equilibrium exponential),
control of exterior zeros $|t|>d_v$, control of holes at the inner
Airy edge, and a saddle-height error $o(k^{-1/2})$ relative to $y_v$.

[proven] In a continuum model, let $\sigma$ be an even finite signed
measure of mass zero on $E$, with log potential $U^\sigma$, and let
$\omega$ be a finite positive reference measure on $[c_0,d_0]$ with
$D_{\rm KL}(\mu_H^{\rm fold}\Vert\omega)$ finite. When
$0<Z_\sigma=\int e^{U^\sigma}d\omega<\infty$, put
$d\nu_\sigma=e^{U^\sigma}d\omega/Z_\sigma$.
The kernel identity above gives
$\int U^\sigma d\mu_H^{\rm fold}=U^\sigma(iy_0)$, so expanding the
relative entropy gives
\[
 D_{\rm KL}(\mu_H^{\rm fold}\Vert\nu_\sigma)
 =D_{\rm KL}(\mu_H^{\rm fold}\Vert\omega)
   -\bigl(U^\sigma(iy_0)-\log Z_\sigma\bigr).
\]
Consequently any sequence driving the right-hand side to zero
converges in total variation by Pinsker's inequality.

\section{Proof of Theorem~\ref{thm:D}}
Let $\beta=b_{\rm pole}>0$ be the denominator parameter, $e$ the all-ones vector and $A=\beta^{-1}I+J$ with $J$ the shift ($1$s below the diagonal). The vectors $A^{j}e$, $0\le j<s$, are
independent since the $J^je$ are triangular and the binomial change of basis is invertible, so weights $b$ can be chosen with $b^{\top}A^{j-1}e$ equal to the $z^j$-coefficient of $\phi$ for
$1\le j\le s$. Both $1+zb^\top(I-zA)^{-1}e$ and $\phi$ have denominator $(1-z/\beta)^s$ and numerator degree $\le s$, and
they agree to order $s$, hence coincide. Their first two coefficients
give $b^\top e=1$ and $b^\top c=b^\top Ae=1/2$. When $s=1$ the degree
condition forces $\beta=2$, and the tableau is $A=(1/2)$, $b=(1)$.

\section{Finite budgets}\label{sec:budgets}
\paragraph{Proposition H}
[proven] For ME laws of order at most $N$, $v_N^{\ME}\ge(2N)^{-2}$.
Also $A_s\le(2s+1)^2$.
Normalize the ME mean to one, with standard deviation $\sigma$.
The centered transform has positive real part up to $\pi/(2\sigma)$
by the cosine minorant. The uncentered phase at $T$ below that endpoint
exceeds $T-\pi/2$ and is at most $\pi(p+q)/2$ by the line proof of
Lemma~\ref{lem:phase}. Here $p+q\le2N$ drops by one without an atom.
Take the endpoint limit. Conditioning on positivity multiplies the second
moment divided by squared mean by the positive-mass probability without
raising order, so $(2N)^{-2}$ holds generally. On the disk use
$rT-\pi/2<\pi s$ up to $\pi/(2\sqrt r)$ when $r\ge1/4$. Smaller
radii already satisfy the claim.

\paragraph{An elementary improvement.}
For $0<\epsilon<1/4$,
\[
 v_N^{\ME}\ge\frac{1-2\epsilon}
 {(\sqrt3\,N+\sqrt{1-2\epsilon}/\epsilon)^2}.
\]
For the centered transform $\chi$ let $E=\{t>0:|\chi(t)|>\epsilon\}$.
Assume $\sigma<\epsilon$ since otherwise the claim follows directly.
On $E$ the uncentered phase derivative is at least $1-\sigma/\epsilon$
by $|\chi'|\le\sigma$. Thus $|E|(1-\sigma/\epsilon)\le\pi N$.
If all positive multiples of $h$ miss $E$, reducing $h(X-1)$ modulo
$2\pi$ to $[-\pi,\pi]$ and using the absolutely convergent series
$\theta^2=\pi^2/3+4\sum_{j\ge1}(-1)^j\cos(j\theta)/j^2$
gives $h^2\sigma^2\ge\pi^2(1-2\epsilon)/3$.
Write $H=\pi\sqrt{1-2\epsilon}/(\sqrt3\,\sigma)$. The minorant puts
$(0,H/2)$ in $E$, so \eqref{eq:count} gives $|E|\ge H$. Rearrangement
proves the bound.

\paragraph{Finite-order bounds [proven].}
For an ME law put $d=\mu/\sigma$, and for a feasible radius put $d=\sqrt r$,
with corresponding budget $n$. Appendix~\ref{app:cells} proves
\[
 d\le n+\tfrac12+67d^{1/3}.
\]
Its positive fixed point above $n$ is $n+67n^{1/3}+O(1)$ by substitution
(or the mean-value theorem), so $n^2v_n^{\ME}\ge
1-134n^{-2/3}+O(n^{-1})$, and $A_n/n^2\le1+O(n^{-2/3})$.

\paragraph{Upper witnesses [proven].}
Use integers \(t\ge2,p\ge1\), gap \(0<\eta<1/2\), and period tilt \(\beta>0\). Let \(j=\lfloor(n-1)/2\rfloor-p(t-1)\ge1\), \(c=1-\eta,\ q=e^{-\beta}\), and \(s_0=(1-\cos(\pi/(j+2)))/2\). 
Let $P(u)=|\sum_{i=0}^{j}a_i e^{2\pi\mathrm i i u}|^2$, with
$a_i=\sqrt{2/(j+2)}\sin((i+1)\pi/(j+2))$.
The density is proportional to $e^{-\beta x}P(x-c)|t^{-1}
\sum_{a=0}^{t-1}e^{2\pi\mathrm i a(x-c)}|^{2p}$ on $x>0$.
The trigonometric polynomial has degree at most $j+p(t-1)$, so the
exponential sum has at most $n$ poles. Define
\[
 D=1-\frac{s_0}{4}\left(\eta^{-2}+\frac{\pi^2p(t^2-1)}3\right),
 \qquad
 W=\frac{s_0}{D\sin^2(\pi\eta)}
 \left[\eta^2\cosh(\beta\eta)+
       \frac{\exp(\beta c)}{(t\sin(\pi\eta))^{2p}}\right].
\]
For \(D>0\) and \(L=c-\sqrt W+q/(1-q)>0\), one has \(v_n^{\rm ME}\le (W+q/(1-q)^2)/L^2\). By the sine recurrence, the exact circle average of \(P\sin^2(\pi u)\) is \(s_0\). The circular squared deviation has average at most \(s_0/4\) by \(|\sin\pi u|\ge2|u|\) on \([-1/2,1/2]\). 
Use the signed circular representative in $[-1/2,1/2]$.
The normalized window loses at most $\pi^2p(t^2-1)u^2/3$ by averaging the
bound $1-\cos z\le z^2/2$ over all pairs of its indices.
Delete $|u|>\eta$ at cost at most $s_0/(4\eta^2)$. On the symmetric
central interval the average tilt factor is $\cosh(\beta u)\ge1$,
so the first-period mass relative to $e^{-\beta c}$ is at least $D$. There \(u^2/\sin^2(\pi u)\le\eta^2/\sin^2(\pi\eta)\). Outside, the mass of \(P\) is at most \(s_0/\sin^2(\pi\eta)\), the geometric-sum window is at most \((t\sin(\pi\eta))^{-2p}\), the relative tilt is at most \(\exp(\beta c)\), and the raw squared deviation in the first physical period is at most one. This gives \(W\). Periodicity makes the first-period location independent of the geometric period number, which supplies the terms involving \(q\).

\smallskip For all \(n\ge10^6\), set \(h=\sqrt{\log n/n}\), \(\eta=9h/8\), \(p=\lceil2\log n\rceil\), \(t=\lceil5/(6h)\rceil\), and \(\beta=(5/2)\log n\). These choices give the uniform inequalities
\[
 n^2v_n^{\rm ME}\le1+15h,\qquad
 A_n/n^2\ge 1-15h-1/(2n^2).
\]
Here are bounds for the constants. Use \(13<\log(10^6)<14\), \(h<1/250\), and the monotonic decrease of \(h\) and \((\log n)^2 h\) on this range. The bound \(p\le(27/13)\log n\) gives \(j+2\ge(n/2)(1-7h/2)\) and \(t\le21/(25h)\); in the estimate for $j+2$ use $t-1<5/(6h)$. Hence
\[
 \frac{n^2s_0}{\pi^2}\le (1-7h/2)^{-2}\le 1+15h/2.
\]
With \(R=\sin(\pi\eta)/(\pi\eta)\), Taylor's inequality gives \(R\ge1-4h^2\) and \(R^{-2}\le1+9h^2\). These imply \(t\sin(\pi\eta)>14/5>e\), giving window bound \(n^{-4}\). The normalizer loss is less than \(15/n\) using \(\eta^{-2}<n/13\), \(pt^2\le(27/13)(21/25)^2 n\), and \(\pi^2<10\). Thus \(D^{-1}\le1+16/n\le1+h/100\). Also \((\log n)^2 h\le 196\sqrt{14/10^6}< 147/200\). Since \(\beta\eta<1\) and \(\cosh x\le1+3x^2/5\) on \([-1,1]\) by the power series, \(\cosh(\beta\eta)\le1+7h/2\).

In \(n^2W\), the wrapped term is at most \((11/10)n^{-1/2}/\log n \le h/40\) using the displayed bounds for \(D^{-1},R^{-2},n^2s_0/\pi^2\) and \(\eta\ge h\). These estimates bound the absolute first-period centered second moment. The geometric variance term satisfies \(n^2q/(1-q)^2\le 3h/10\) since \(q=n^{-5/2}\) and \(\log n>13\). Combining gives \(n^2(W+q/(1-q)^2)\le1+12h\) by expanding the products and using \(h<1/250\). Consequently \(L\ge 1-9h/8-21/(20n)\ge 1-113h/100\) and \(L^{-2}\le1+23h/10\). The product is at most \(1+15h\).

For the radius, use the unbiased rounding transfer \(A_n\ge(1+\sqrt{1-v})/(2v)\) for any order-\(n\) ME witness of SCV \(v<1\). This lower bound is at least \(1/v-1/2\). Applying the upper witness and \(1/(1+15h)\ge1-15h\) proves the claim.

\paragraph{Finite data [computer-assisted].}
The first two entries in the small-order row are exact:
$v_1^\ME=1$ and $v_2^\ME=1/2$ [proven]. An atom at zero can only increase
SCV, since it divides the second-moment ratio by the positive mass.
A complex pair at order two exhausts the degree and its inverse
Laplace density changes sign. The real-spectrum order-two minimum
is the Erlang value by \cite{BP2026} (also the phase-type minimum
\cite{AS,OCinneide1991}).
At $N=3$ a common-damping harmonic law gives $v_3^H\simeq0.2009015635$.
The following scaled values are displayed rounded. The $N=3$ value
also agrees with the harmonic optimum computed numerically. For $4\le N\le8$
the displayed values are [numerical]: global optimality is numerical, and
the witnesses behind the entries $2.454$ ($N=6$) and $2.429$ ($N=8$) were
found numerically without an independent nonnegativity check. The certified
bounds $U_n^\ME$ of Section~\ref{sec:table} agree with the entries at
$N=4,5,7$ to the displayed rounding, but at $n=6,8$ they use the
exponential-convolution witnesses (giving $2.7057$ and $2.6315$), which is
why those two entries differ.
\[
\begin{array}{c|rrrrrrrr}
 N&1&2&3&4&5&6&7&8\\\hline
 N^2\,\mathrm{SCV}&1&2&1.808&2.397&2.032&2.454&2.101&2.429
\end{array}
\]
The candidate sequence shows a sawtooth [numerical], and monotone
decrease of the full optimum sequence is already excluded by $N=1,2$.
At eight the best candidate is the first with an extra, more strongly
damped non-harmonic pair. In the harmonic class of densities proportional
to $|\sum_{j\le L}a_j e^{\mathrm i j\omega t}|^2 e^{-t}$ ($N=2L+1$), the
harmonic searches gave witness values for $N^2\,\mathrm{SCV}$ of about
$1.808114$ ($N=3$), $2.031608$ ($5$), $2.101120$ ($7$), $2.118708$ ($9$),
$2.116774$ ($11$), $2.059829$ ($21$), $1.997477$ ($31$), $1.896515$ ($41$),
$1.781005$ ($61$) and $1.702656$ ($81$) [numerical]. The certified bounds
$10^{-4}U_N^\ME$ of Section~\ref{sec:table} are these values rounded up to four
decimals at the listed orders through $21$. At $N=31,41$ they give smaller upper bounds
$1.9951$ and $1.8958$, respectively [computer-assisted].
Among the listed values, the largest occurs at $N=9$ [numerical].
At $N=21,41,81$, five families of non-harmonic modifications (extra real
poles, unequal dampings, and one or two damped non-harmonic pairs) are all
worse than the corresponding harmonic witness [numerical].

\begin{center}
\begin{tabular}{rcccc}\toprule
$N$ & lower $N^2v_N^\ME$ & upper $N^2v_N^\ME$ & lower $A_N/N^2$ & upper $A_N/N^2$\\\midrule
10 & .73212 & 2.54902 & .38979 & 1.36589\\
100 & .31502 & 1.67059 & .59856 & 3.17440\\
1000 & .45433 & 1.22277 & .81781 & 2.20104\\
10000 & .75438 & 1.15545 & .86546 & 1.32559\\
1000000 & .98670 & 1.04286 & .95890 & 1.01348\\\bottomrule
\end{tabular}
\end{center}
For the lower $N^2v_N^\ME$ (and reciprocal upper $A_N/N^2$) bounds, the
$N=10$ row uses the sign tree of Section~\ref{sec:table} with unrounded
$t_{10}\approx 7.2258$ (whereas Section~\ref{sec:table} rounds $100t_n$ down
to an integer) [computer-assisted], the $N=100$ row uses the small-budget
bound of Appendix~\ref{app:cells} [proven], the $N=1000$ row uses the first
strip bound $d\le n+F(d)$ of Appendix~\ref{app:cells} [proven], and the
$N=10000$ and $N=10^6$ rows use the $d\le n+\tfrac12+67d^{1/3}$ bound of
Appendix~\ref{app:cells} [proven].
At $10000$ the interval-certified upper witness uses $t=24$, $p=9$,
$\eta=0.033433333$, $\beta=25.25$, and trigonometric degree $4999$.
Integrating its autocorrelation coefficients against
$j!/(\beta-2\pi\mathrm i a)^{j+1}$ for moments $j=0,1,2$ and integer
frequencies $a$ yields the outward bound. At $10^6$ the analytic
window bounds with $(t,p,\eta,\beta)=(222,27,0.00384276,34.54980)$
give the displayed upper value.

\paragraph{Rechecking harmonic witnesses [computer-assisted].}
For the printed products in \cite[Tables 1 and 4]{HSTZ}, expand
$A(t)=\prod_j2\cos(\omega t-\phi_j)$ and integrate $A^2$ term by term.
The nominal SCVs at $N=41,43,45,47$ are respectively
$0.00112776283$, $0.00102212481$, $0.00094444092$, $0.00088260519$.
In the printed rounding boxes rescale $t$ to keep the nominal frequency,
so the damping is $b=\omega_{\rm printed}/\omega_{\rm actual}$.
Expand the phase perturbations through two sine substitutions with
the weighted norm $L^2(e^{-b_-t}dt)$, where $b_-$ is the lower endpoint
of $b$. The tail with at least three substitutions is bounded pointwise
by $2^L e^S S^3/6$, where $L$ is the number of cosines and $S$ the sum
of the phase radii. The damping change is bounded using the derivative
of the half-density exponential and the same weight.
If the norm errors for the amplitude and its product with $t-c$ are
$E_0,E_1$, with $c$ the nominal mean and nominal norms $a_0,a_1$, then
the mean error is at most
$D=(a_0E_1+a_1E_0+E_0E_1)/(a_0-E_0)^2$. Dividing
$(a_1-E_1)^2/(a_0+E_0)^2-D^2$ by $(c+D)^2$ bounds SCV below.
The box lower bounds are $0.00112667,0.00102113,0.00094348,0.00088172$,
excluding the three reported SCVs at 43, 45 and 47 even after rounding.
The calculation at 41 agrees with the reported rounding.

\paragraph{Limits of the strip argument.}
[proven] Truncate the even Fourier extremal density
$2(1+\cos\pi x)/(\pi^2(1-x^2)^2)$ at $x=-(R-1)$ and center it.
The missing mass is $O(R^{-3})$ and the missing second moment is
$2/(\pi^2R)+O(R^{-2})$ by one integration by parts. The resulting wall-supported
law has variance below one with transform $O(R^{-3})$ outside
$[-\pi,\pi]$. [conjecture] With the rational degree constraint,
$N^2v_N^\ME\ge1$ for every $N$, and its excess over one is
$\Theta(\sqrt{\log N/N})$. A hard wall with leakage of this size
alone allows a negative correction.

\section{Certified enclosures}\label{sec:table}
The small-order ME upper bounds use squared harmonic amplitudes
with rational damping and frequencies and Gaussian-integer coefficients.
Integrate each cross term of moment order $j$ by
$j!/(b+\mathrm i w(k-\ell))^{j+1}$. For even orders above four,
convolution with an exponential of mean $v$ times the original mean
changes relative variance from $v$ to $v/(1+v)$ at a cost of one pole.

\paragraph{Improved small budgets [computer-assisted].}
Put $x=n\pi(Y-\mu)/\mu$ for an ME law of mean $\mu$ or for the
count at a feasible radius $\mu=r$.
At $f_jx$ with $f_j=(2j+1)/(2n)$, the uncentered imaginary part
is $(-1)^j\E\cos(f_jx)$. The polynomial zero count of
Appendix~\ref{app:cells} bounds the sign changes by $n-1$
(on the disk consider only radii above the proposed upper bound,
which puts the samples before the endpoint).
If the first sample is nonpositive, $1-\cos u\le u^2/2$ gives
$\E x^2\ge8n^2$. Otherwise a finite binary sign tree enumerates
the possible prefixes $p_j=\pm1$, starting positive and filling
zero samples by the preceding sign. At each leaf choose nonnegative
integer multipliers $w_j$ and certify
$x^2-\sum_j10^{-8}w_jp_j(-1)^j\cos(f_jx)\ge t_n$ on the real line.
A passing prefix covers all admissible extensions. Taking expectations
gives $\E x^2\ge t_n$ since every weighted sample term is nonnegative.
For $3\le n\le11$ the values of $100t_n$ are respectively
$442,529,579,624,654,682,702,722,736$, then $742$ through 50.
Thus $A_n\le\pi^2 n^2/t_n$ and $v_n^{\ME}\ge t_n/(\pi^2 n^2)$.
The triangle bound handles $x^2>10+\sum_j10^{-8}w_j$. On the remaining
mesh of step $1/1024$ the verifier encloses cosines by Taylor expansion
and multiple-angle recurrence. On intervals of length $h$ it adds $h^2/8$
times a fourth-derivative bound to the larger endpoint second derivative,
then subtracts $h^2/8$ times the positive part of that upper bound from
the smaller endpoint value. Both follow by quadratic comparison.
The order-60 tree has 847 leaves, depth at most 125, and yields $t_{60}=7$.
By budget inclusion use $t_n=7n^2/3600$ for $51\le n<60$.
The certified upper bounds $U_n^\ME$ for $10^4 n^2 v_n^{\ME}$ below are
rounded upward. The witnesses also give $n^2v_n^{\ME}\le1+52/n$
through 60. At one and two the exact ME values are $1,1/2$.
\begin{center}\footnotesize
\begin{tabular}{*{6}{rr}}\toprule
$n$ & $U_n^\ME$ & $n$ & $U_n^\ME$ & $n$ & $U_n^\ME$ & $n$ & $U_n^\ME$ & $n$ & $U_n^\ME$ & $n$ & $U_n^\ME$\\\midrule
1 & 10000 & 11 & 21168 & 21 & 20599 & 31 & 19951 & 41 & 18958 & 51 & 18354\\
2 & 20000 & 12 & 24759 & 22 & 22502 & 32 & 21215 & 42 & 19872 & 52 & 19067\\
3 & 18082 & 13 & 21074 & 23 & 20497 & 33 & 19705 & 43 & 18815 & 53 & 18261\\
4 & 23970 & 14 & 24140 & 24 & 22232 & 34 & 20880 & 44 & 19680 & 54 & 18944\\
5 & 20317 & 15 & 20954 & 25 & 20404 & 35 & 19487 & 45 & 18684 & 55 & 18175\\
6 & 27057 & 16 & 23621 & 26 & 21997 & 36 & 20584 & 46 & 19505 & 56 & 18831\\
7 & 21012 & 17 & 20830 & 27 & 20321 & 37 & 19292 & 47 & 18564 & 57 & 18055\\
8 & 26315 & 18 & 23185 & 28 & 21793 & 38 & 20320 & 48 & 19346 & 58 & 18684\\
9 & 21188 & 19 & 20710 & 29 & 20229 & 39 & 19117 & 49 & 18455 & 59 & 17927\\
10 & 25491 & 20 & 22817 & 30 & 21596 & 40 & 20084 & 50 & 19201 & 60 & 18530\\
\bottomrule
\end{tabular}\end{center}
The upper witnesses use the harmonic integrals above, except at four.
There use $e^{-x}(A+B\cos t+C\sin t+D e^{-\ell t})$, $t=wx$,
with rational data. Beyond $t=2$ bound the oscillation by
$\sqrt{B^2+C^2}$ and the exponential by $(1+2\ell)^{-1}$.
On $[0,2]$ Bernstein subdivision certifies the degree-24 Taylor polynomial
less $3\cdot2^{25}/25!$, a remainder bound since $\ell<1$ and the three
variable coefficients have modulus below one.

\paragraph{Exact optima [computer-assisted].}
For $6\le s\le70$ the repeated-pole and real-pole optima are attained uniquely.
In particular $B_7=15$. Appendix~\ref{app:exact} gives the algebraic
specifications. The radius-15 construction already occurs in
\cite[Eq.~(3.3)]{AitHaddou2026}. The upper bound and uniqueness require
excluding all other pole parameters.

\paragraph{Second-order lower bound [proven].}
Write $s=2m+1+\alpha$, $\alpha\in\{0,1\}$. The continuous optimum
uses the weight $x^\alpha e^{-x}$ and the Gauss--Laguerre polynomial
of degree $m+2$ with two adjacent zeros deleted \cite{BP2026}.
The spectral parameter $2(m+2)+\alpha+1=s+4$ governs the adjacent-zero
spacing in the optimal region. The resulting expansion
$v_s=\pi^2/(s+4)^2+O(s^{-4})$ (Section~\ref{sec:onerate}) and Theorem~\ref{thm:A} give
\[
 B_s\ge\frac{1+\sqrt{1-v_s}}{2v_s}
 =\frac{1}{v_s}-\frac14+O(v_s)\ge\frac{s^2+8s}{\pi^2}-C .
\]
[numerical] On $41\le s\le70$, the residual $R_s=B_s-(s^2+8s)/\pi^2$ lies in
$[4.87,6.01]$ (with $R_{61},\dots,R_{70}$ rounded to four decimals given by
$5.2303$, $5.6218$, $5.6468$, $5.9589$, $5.7209$, $6.0093$, $5.6428$,
$5.6085$, $5.1901$, $5.1372$). The number $F$ of far pairs in the active set (adjacent pairs set apart
from the main run of pair starts by a large gap, for example the single pair at $131$
for $s=26$ and the pairs at $136$ and $169$ for $s=27$) increases by one at
$s=27,38,49,60$, where $q$ also jumps, with spacing $11\approx 4\pi/(\pi-2)\approx 11.0077$
[numerical]; the next jump is predicted at $s=71$ [conjecture].
A matching upper bound for the $(8/\pi^2)s$ term remains open
(signed dual certificates bound the problem at a fixed geometric parameter $y$ only).

[proven] A discrete construction takes $\beta=1$, $m=(s+3)/2$ for
odd $s$, and $\beta=2$, $m=(s+2)/2$ otherwise. For $0<q<1$ let
$P_m$ be the monic polynomial orthogonal on positive integers against
$q^x(x-1)^{\beta-1}$, the shifted Meixner weight on $x\ge\beta$.
If $u<v$ are adjacent zeros, set
$T(x)=(x-1)^{\beta-1}[P_m(x)/((x-u)(x-v))]^2$.
This is nonnegative on the positive integers and has degree $s-1$.
Gauss quadrature through $2m-1$ reduces the first three raw moments of
$q^x T(x)$ to a two-point law on $u,v$. If $p$ is the mass at $v$,
$\Var-\E=-u+p((v-u)^2-(v-u))-p^2(v-u)^2$.
When $v-u\le1$ it is negative; otherwise maximizing this quadratic
gives the sufficient condition $(v-u)^2\le 2(u+v)-1$.
Holding $T$ fixed and increasing $q$, the mean increases by the
variance derivative in $\log q$, while the variance eventually exceeds
the mean by the geometric-tail asymptotic. Stop at equality to give
a feasible PGF and a lower bound on $B_s$.
The two-point weight is fixed by quadrature.

[computer-assisted] Three Gauss--Meixner witnesses at $s=20,37,60$
give lower values $60.53869$, $170.73382$ and $416.50750$,
with residuals about $3.7988$, $2.0341$ and $3.1171$. The certificates bracket the roots of
the finite Jacobi determinant and then bracket equality of the first
moment and variance with the tail polynomial held fixed.
For the wider sampled set through $801$, residuals are approximately
$[2.0341,3.8749]$ [numerical].
A uniform $B_s\le s^2/\pi^2+Cs$ remains open [conjecture].

\appendix
\section{Balance estimates and the uniform bound}\label{app:balance}
Freeze the density and height at parameter $u$ from Section~\ref{sec:growth}.
Allow any even density with the same mass, cap and connected support,
using $\lambda_-=\sup_{\operatorname{supp}(1-\rho)}R_u$ and
$\lambda_+=\inf_{[-d,d]}R_u$. At nearby parameter $w$ change only the
explicit quadratic costs in $R,B$. Use coordinates divided by $2k$, so
the Gaussian is proportional to $G(z)=e^{-2kz^2/w}$.

\paragraph{Discretization.}
For a monic product with separated sites of mesh $1/k$ in a fixed compact
set and interval counts differing from $k\rho(t)\,dt$ by $O(1)$,
its log modulus at $iy$ is $kU(iy)+O(1)$, also after differentiation,
by integration by parts. On real compact sets the error is $O(\log k)$
when distances are at least $1/(2k)$ or after deleting a nearest factor.
Indeed clip log distances below at $\log(1/(2k))$. The variation is
$O(\log k)$ and the cap bounds the integrated clipping cost times $k$.
Also $U$ has modulus $O(h\log(1/h))$ by splitting at distance $2h$.

\paragraph{Obstruction.}
On $(\Z+a/2)/k$ retain the first positive site, a double zero at the
origin for even $k$, and reflect all positive choices. Group subsequent
positive sites into adjacent pairs. At successive right cell boundaries
$x$ after the singleton and each pair (cell width $1/k$), retain cumulatively
$\lceil(k\int_0^x\rho-(2-a))/2\rceil$ pairs. This starts at zero, increases
by zero or one by the cap and ends at $(k-2+a)/2$. Each skipped pair
meets the support of $1-\rho$ in its cells. The resulting monic test
$P$ has degree $2k$ and is nonnegative at samples by pairing.
The double zero changes discrepancy by a bounded amount and omitted
samples stay at distance at least $1/k$ from it. Periodizing $F=GP$ gives
\[
 \int F=k^{-1}\sum_{j\in\Z}F((j+a/2)/k)
 -2\Re\int_{\R+iy}F(z)\frac{(-1)^ae^{2\pi ikz}}{1-(-1)^ae^{2\pi ikz}}\,dz .
\]
Shift each harmonic before summing the geometric series. The sample term is
at most $\exp(k\sup_{\operatorname{supp}(1-\rho)}R_w+O(\log k))$
by discretization and Gaussian tails (outside a large compact set use
$(x^2+(d+2)^2)^k$ for the product).
The subtracted term is positive of size $\exp(kB_w(y)+O(\log k))$
for $w=u+O(\log k/k)$. Indeed the first harmonic has sign
$(-1)^{a+k}=1$ at $iy$, and pairing opposite sites bounds its modulus
relative to that value by $\exp[-k(2/w-1/y^2)(\Re z)^2]$.
The logarithmic derivative there is $O(\log k)$ by stationarity and
discrepancy, the second derivative of the log divided by $k$ tends to
$-B_u''(y)<0$, and third derivatives are $O(k)$ locally. Scaling by
$k^{-1/2}$ gives a positive Gaussian integral by domination. Higher modes
are exponentially smaller. Hence $B_u(y)>\lambda_-$ obstructs feasibility
even at a slightly larger fixed parameter by moving the stationary height
continuously. At equality take $w=u-C_1\log k/k$ for sufficiently large
fixed $C_1$. The real rate cannot increase and the imaginary rate gains
$2y^2(1/w-1/u)$, overcoming the logarithmic losses. Negative expectation
implies $L_k>wk$ by eventual positivity.

\paragraph{Construction.}
On $\mathcal L=(\Z+1/2)/k$ round the $2k$ mass-midpoint quantiles
of $\rho$ to nearest sites, with consistent ties on the positive side
and reflection. Separation follows from the cap. Append the first pair
beyond $d+1/k$ in absolute value. Write $J$ for these sites and $D$ for
their monic product. Discrepancy is bounded by the cap. Put
\[
 A(z)=\cos^2(\pi kz),\quad E(P)=\int GP-k^{-1}\sum_{j\in\mathcal L}G(j)P(j),
 \quad b_j=E(D(z)/(z-j)).
\]
With $\Gamma$ the strip boundary $|\Im z|=y$ oriented bottom to the right, set
\[
 I(x)=\frac1{2\pi i}\int_\Gamma\frac{G(z)D(z)}{A(z)(z-x)}\,dz,\qquad
 H=k^5e^{kB_w(y)}.
\]
Inside the strip define
\[
 f(x)=G(x)+\frac{A(x)}{D(x)}
 \left(H-I(x)+\frac1{\pi^2 k}\sum_{j\in J}\frac{b_j}{x-j}\right).
\]
Outside omit $G$. Contour deformation adds exactly the compensating
residue to $I$, so $f$ is entire, real on the line, with removable
singularities at $J$. There $f(j)=G(j)+kb_j/D'(j)$, and other samples
equal $G$. Moving contours outward gives decay $O_k((1+|x|)^{-2k-2})$
in each fixed strip. Beyond height $y+1$ the exterior expression gives
the same power times $e^{2\pi k|\Im x|}$. Contour shifting and continuity
therefore give cutoff $2\pi k$ with zero endpoints for $x^m f$, $m\le2k$.
Periodization followed by Lagrange interpolation on $J$ gives
$\int x^m f=k^{-1}\sum_{j\in\mathcal L}j^m f(j)=\int x^mG$.
Normalize and multiply the variable by $2k$.

For positivity, $|I(x)|+\max_j|b_j|=O(e^{kB_w(y)})$ uniformly on the
real line. Indeed on the contours the paired product grows from $iy$
by at most $\exp((k+1)(\Re z)^2/y^2)$, dominated by Gaussian decay,
and $1/|A|=O(e^{-2\pi ky})$. For $b_j$ shift nonconstant periodization
modes to the corresponding line and sum geometrically. Beyond the last
sites by $1/k$, $D>0$ and $H$ dominates. Else with $h=\operatorname{dist}(x,J)$,
\[
 G|D|/h\ge e^{k\inf_{[-d,d]}R_w-O(\log k)},\qquad
 |f-G||D|/h\le e^{kB_w(y)+O(\log k)}
\]
by discretization and $A\le\min(1,\pi^2k^2h^2)$, including limits at sites.
Thus $B_u(y)<\lambda_+$ suffices even with a small fixed decrease of $u$.
At equality take $w=u+C_1\log k/k$ to decrease the imaginary rate while
the real infimum cannot decrease. This proves the required upper estimate.

\paragraph{Rational enclosure [computer-assisted].}
At $u=731228/10^6$ and $731229/10^6$ use the same mean-one
mixture of 128 uniform-radius indicator functions on a rational mesh.
Bound the logarithms and angles
by rational intervals and extend the grid bounds by curvature and
derivative signs. The resulting comparisons with $\lambda_-$ and
$\lambda_+$ have opposite strict signs. Proposition~\ref{prop:growth-digits} gives the sharper enclosure.

\paragraph{Uniform bound for $k\ge401$.}
Use the same construction in original coordinates at $V=4k/5$.
Now $G=e^{-x^2/(2V)}$, $A=\cos^2(\pi x/2)$, $J$ consists of odd integers
from $-N$ to $N$, $N=2k+1$, and the contour height is $2k$.
Take $E(P)=\frac12\int GP-\sum_{j\ {\rm odd}}G(j)P(j)$,
replace $1/(\pi^2k)$ by $4/\pi^2$ and set $H=10^4k^2U$,
$U=k^{2k+2}e^{-41k/20}$. Then $f(j)=G(j)+b_j/D'(j)$ and the same
periodization proves the moments with cutoff $\pi$.
On $z=t\pm2ik$ pairing and arithmetic-geometric means give
\[
 |D(z)|\le(27k^2/5+t^2)^{k+1}\le(27k^2/5)^{k+1}e^{t^2/(5k)}
\]
since the mean positive square is $(2k+1)(2k+3)/3<7k^2/5$.
Thus $|GD|e^{-2\pi k}\le6Ue^{-t^2/(3k)}$ by $27/5<e^{17/10}$
and $\pi>3.14$. Using $1/|A|\le16e^{-2\pi k}$ and denominator
distance $2k$ gives $|I|,|b_j|\le100U$ by the same integrals.
Outside $[-N-1,N+1]$ the parenthesis stays positive. Inside take a
nearest $j$, $h=|x-j|\le1$, with $m,l$ sites to its left and right.
With $t=j/N$ and $J_0(t)=((1+t)\log(1+t)+(1-t)\log(1-t))/2$,
\[
 |D|/h\ge\frac{2^Nm!l!}{(m+1)(l+1)}
 \ge\frac{(N/e)^N}{(N+1)^2}e^{NJ_0(t)}
\]
by $1-1/(2i)\ge i/(i+1)$ and the factorial integral bound.
The first four terms $t^2/2+t^4/12+t^6/30+t^8/56$ bound $J_0$
below and after subtracting $5t^2/4$ decrease on $[0,1]$ to above
$-31/50$. Thus $NJ_0(t)-x^2/(2V)\ge-31k/25-6$ using
$|x|\le2k|t|+2$. Since $A\le3h^2$, $|f-G||D|/h\le4\cdot10^4k^2U$.
Dividing by the lower bound for $G|D|/h$ gives at most
$360000e^6k^6e^{-19k/100}<1$ by $\log2>.69$, $\log401<7$ and
$\log360000<14$, then monotonicity. Strict positivity persists upon
slightly decreasing $V$ with $H$ fixed, by uniform continuity on the
compact interval and uniform contour domination outside. This proves
$v<4k/5$ and completes the uniform estimate used in Theorem~\ref{thm:E}.

\section{Missed spacings at finite budgets}\label{app:cells}
Use $d=\mu/\sigma$, $X=(Y-\mu)/\sigma$, $f(t)=E\cos(tX)$, with $Y$ an ME law or the feasible integer law. Thus $d=\sqrt r$ in the latter case. Write $n=N$ or $s$. The variance is positive for the positive-mean laws at issue. Put $\delta=\pi/d$. On the positive line mark the samples $(j+1/2)\delta$, $j\ge0$, stopping strictly before $\pi d$ in the integer case. Use the open cells between successive samples. Here $|f^\prime|,|f^{\prime\prime}|\le1$ by the second moment. The union $E$ of cells whose closures contain no zero of $f$ satisfies
\[|E|\le(n-1)\delta.\]
Indeed the uncentered imaginary part at each sample is $(-1)^j f((j+1/2)\delta)$ and changes sign across each retained cell. Multiplying by the squared denominator gives an odd polynomial of degree at most $2n-1$ on the line, or a sine polynomial of degree at most $n$ on the disk, hence $\sin\theta$ times a polynomial of degree at most $n-1$ in $\cos\theta$, $\theta=t/d$. Neither vanishes identically by the mean.

For $d>4$ we have $|E\cap(0,\pi/2)|\ge\pi/2-3\delta/2$ by the cosine minorant, allowing the initial half cell and the cell reaching the endpoint. For any integer $1\le K\le d-2$, let $S$ consist of $h\in(\pi/2,\pi)$ with $kh\notin E$ for every $1\le k\le K$, ignoring the null set hitting sample endpoints. Each such $kh$ lies within $\delta$ of a zero. The harmonic count gives
\[\pi-|S|-3\delta/2\le |E|,\qquad d(1-|S|/\pi)\le n+1/2.\]
Indeed off $S$ the sum of the indicators of $E$ at the multiples is at least one. After changing variables the weight above $\pi/2$ is at most one since there are at most $\lfloor t/\pi\rfloor+1$ integers $t/\pi<k<2t/\pi$
and each is at least $\lfloor t/\pi\rfloor+1$.
For $d\le144$, Proposition H gives $d-n\le(d+1)/2\le73$.
Otherwise take $K=m=\lfloor d-2\rfloor$ and replace $X$ by $|X|$.
\paragraph{A positive test from three spacings.}

Split $S$ by $\tau\le1-h/\pi<3\tau/2$, starting at $\tau=72/d$ and multiplying by $3/2$ until $1/2$ is reached or exceeded. The omitted length is at most $72\delta$. Within a strip take $u<v<w$ in $S$, gaps $l=v-u$, $r=w-v$ both at least $g\ge10\delta$. Set $a=\pi/(w+l)$, so $1-1/a^2\ge 1-(1-\tau/2)^2\ge7\tau/8$.

Use a triangular random $H$ on $[u,w]$ peaking at $v$ with density $T$. Given $H=h$, let $Z$ be a sum of two independent centered uniform random variables with half-widths
\[
 (a(h-u),ar)\quad(h\le v),\qquad
 (a(w-h),al)\quad(h\ge v).
\]
Take these auxiliaries independent of $X$. Let $P$ be the mean-one square with amplitude coefficients proportional to $(-1)^j\sin((j+1)\pi/(m+1))$, $0\le j<m$. The circle mean of $(1+\cos)P$ is $1-\cos(\pi/(m+1))$ by the sine recurrence with zero boundary values.

Write $D$ for distance to the odd multiples of $\pi$. If $0\le x\le a$, then $y=hx+Z$ satisfies $|y|\le\pi-h(a-x)$ since the sum of the half-widths plus $ha$ is at most $a(w+l)$. Hence
$ (x^2-a^2)P(y)\ge -\frac{4a}{\pi}D(y)P(y) $
also for $x>a$ by positivity.

For fixed $h$ on the left, replace $hx$ by $ux$ and double the first half-width. For $x\le a$ this dominates the original integral of any nonnegative function up to a factor of two by interval inclusion. On the right use $wx$ in the same way. After this domination drop the restriction $X\le a$. For any even nonnegative trigonometric polynomial of degree at most $m$ the new expectation is at most twice its circle mean. Indeed each Fourier coefficient is bounded by that mean, the sine terms vanish under the symmetric shifts in the cosine addition formula, and $|f(k u)|,|f(k w)|\le\delta$ for $1\le k\le m$. The unchanged second uniform gives a further factor at most $\min(1,1/(kg))$. Thus the relative error is bounded by
$2\delta\sum_{k=1}^m\min(1,1/(kg))
\le (1+\log(10\pi))/5<1,$
by replacing $g$ by $10\delta$ and integrating from zero to $d$ ($e^4>10\pi$ by its first six terms).

Apply this to $P$ and $(1+\cos)P$, using $D^2\le\pi^2(1+\cos)/2$ and Cauchy--Schwarz. With the domination factor included,
$ E[1_{X\le a}D(HX+Z)P(HX+Z)]\le 4\pi^2/(2(m+1)). $
Consequently
$ E[(X^2-a^2)P(HX+Z)]/a^2\ge -8\pi/(m+1)\ge-26/d.$

\paragraph{Exact integration by parts.}

Let $B(t)=\sum_{k=1}^m |f(kt)|/k^2$. The constant coefficient contributes $1-a^2$. For $k\ge1$ put $b=ka$, $S_b(t)=\sin(bt)/b$. The density times the conditional Fourier multiplier is
$K_k(h)=\frac{2}{(l+r)lr}
\begin{cases}
S_b(h-u)S_b(r)&u<h<v,\\
S_b(w-h)S_b(l)&v<h<w,\\
0&\text{outside}.
\end{cases}$
It is continuous with the common value at $v$. Its second derivative plus $b^2K_k$ consists only of point masses at $u,v,w$, with weights $2(S_b(r),-S_b(l+r),S_b(l))/((l+r)lr)$ by the addition formula. Each is bounded in modulus by $2/g^2$. Integrating against $f(kh)$ gives the contribution for the cosine of order $k$ after multiplication by $-1/k^2$, since $f''(t)=-E X^2\cos(tX)$. This cancellation is the reason for both uniform shifts. All cosine coefficients of $P$ have modulus at most two. Therefore
$\tau/2\le 1-1/a^2-26/d\le 4(B(u)+B(v)+B(w))/g^2.$

\paragraph{First strip bound.}

Let $M$ be the length of the part of $S$ in this strip, $L=\pi\tau/2$ the full strip length. Suppose $M>30\delta$. For each $k$ the zeros in the dilated strip enlarged by $\delta$ at both ends span $T_0\le kL+2\delta$ and number at least two by coverage. They are finite by real analyticity. On each gap of length $q$ interpolation gives $|f|\le q\,\mathrm{dist}(t,\partial\mathrm{gap})/2$. Within $\delta$ of the ends its integral is at most $q\delta^2/2$. At each outermost zero the slope is at most $T_0/2$ in modulus by Taylor at the next zero, so the two exterior pieces cost at most $T_0\delta^2/2+\delta^3/3$. Thus integrating $B$ on the strip portion of $S$ gives at most
$\sum_{k=1}^m k^{-2}(L+7\delta/(3k))\delta^2\le 2L\delta^2$
using $L\ge30\delta$ and $\pi<22/7$.

Set $g=M/3$. Take increasing length quantiles of this set at $t,t+g,t+2g$ for $0<t<g$. They belong to the set almost everywhere and gaps are at least $g$ because length in any interval is at most its width. Integrating the triple inequality gives $g^3\le 16L\delta^2/\tau=8\pi\delta^2$. Thus $M/\delta\le6d^{1/3}$. Summing yields
$d\le n+F(d)$, where $F(z)=73+J(z)\max\{30,6z^{1/3}\}$ and
$J(z)=\min\{j\ge0:144(3/2)^j\ge z\}$.

\paragraph{Removing the logarithmic loss [proven].}
On a strip with \(\tau\le1-h/\pi<3\tau/2\), \(\tau\ge72/d\) and \(\tau\le1/2\), take \(u<v<w\) in \(S\), \(l=v-u,\ r=w-v\), with both gaps at least \(10\delta\). Assume also \(d\tau\ge400\). Keep the separate three coefficients of \(K_k''+(ka)^2K_k\) from the kernel identity above. Their absolute bounds are \(2/((l+r)l),\,2/(lr),\,2/((l+r)r)\), respectively, because \(|S_b(t)|\le t\) for \(t\ge0\). The cosine coefficient bound and the lower estimate above \(7\tau/8-26/d\ge81\tau/100\) therefore give
\[
 81\tau/100\le4\left(\frac{B(u)}{(l+r)l}+\frac{B(v)}{lr}+\frac{B(w)}{(l+r)r}\right).
\tag{B.1}\label{eq:striptriple}
\]

The area bound holds on any interval \(I\) in the strip with \(|S\cap I|>10\delta\):
\[
 \int_{S\cap I} B\le 2|I|\delta^2.
\tag{B.2}\label{eq:striparea}
\]
Repeat the interpolation and endpoint estimates on $I$. Each $kI$
enlarged by $\delta$ has at least two zeros, since a single zero covers
at most $2\delta/k$ of $S$. The integral is bounded by
\[
 \sum_{k=1}^m k^{-2}\bigl(|I|+7\delta/(3k)\bigr)\delta^2.
\]
Since \(|I|>10\delta\), use \(\sum k^{-2}=\pi^2/6<5/3\) and \(\sum k^{-3}\le 1+2^{-3}+\int_2^\infty x^{-3}dx=5/4\) to bound this by \(2|I|\delta^2\).

Let the strip portion of \(S\) have mass \(M\). If \(M\le50\delta\), it satisfies \(M\le(77/2)\delta/\sqrt\tau\). Otherwise divide it in order into five sets of equal Lebesgue measure \(g=M/5>10\delta\), with cuts at the length quantiles. Let \([a,b]\) be the interval containing the middle set between its two cuts, with length \(\ell=b-a\). Draw \(u,v,w\) uniformly by length from sets 1, 3 and 5. The buffer sets 2 and 4 give \(l,r\ge g\). Thus \(lr\ge g(l+r)/2\ge g\ell/2\) and \eqref{eq:striparea} bounds the expected middle term of \eqref{eq:striptriple} by \(4\delta^2/g^2\).

For the first set let \(r_0\) be the distance from \(a\) to its right cut. Then \(r_0\ge g\) because the full second set lies between that cut and \(a\). The integral \(F(x)\) of \(B\) over points of set 1 with \(a-u\le x\) vanishes for \(x<r_0\). For \(x\ge r_0\), the prefix interval \([a-x,a]\), intersected with the strip, contains the buffer set of measure \(g\). Equation \eqref{eq:striparea} gives \(F(x)\le 2x\delta^2\). By Tonelli,
\[
 \int_{\text{set 1}}\frac{B(u)}{(a-u)^2}\,du
 =\int_{r_0}^\infty \frac{2F(x)}{x^3}\,dx
 \le 4\delta^2/r_0.
\]
As \((l+r)l\ge(a-u)^2\), the first term in the expectation is at most \(4\delta^2/g^2\). The reflection with boundary \(b\) and buffer set 4 gives the same for the last term. Taking expectations in \eqref{eq:striptriple} yields \(81\tau/100\le48\delta^2/g^2\), hence \(M=5g\le(77/2)\delta/\sqrt\tau\).

For \(d\ge6000\) start the strips at \(T=(105/d)^{2/3}\). Then \(T<1/2\) and \(dT\ge400\), since \(105^2\cdot6000>400^3\). The omitted region has length \(\pi T\). All strips, including the possibly clipped last one, satisfy the bound just proved. Thus
\[
 |S|/\delta\le dT+\frac{77/2}{\sqrt T(1-\sqrt{2/3})}
 < dT+210/\sqrt T < 67d^{1/3}.
\]
For the first strict estimate, \(\sqrt{2/3}<8165/10000\) by squaring. For the second, \(27\cdot105^2<67^3\). Apply the count above \(d\le n+1/2+|S|/\delta\). For \(d<800\), \(d\le2n+1\) suffices since \(d^{2/3}<134\). For \(800\le d<2000\) use \(J(d)\le7\) in the preceding strip count and \(73+42d^{1/3}\le1/2+67d^{1/3}\). For \(2000\le d<6000\) use \(J(d)\le10\) and \(73+60d^{1/3}\le1/2+67d^{1/3}\).

\paragraph{A small-budget alternative [proven].}
For $n\ge6$ one has $d^2/3-(27/10)d\le(n+1/2)^2$.
When $d\ge10$, set $H=\pi\sqrt{(1-2\delta)/3-4/(\pi^2m)}$
if the radicand is positive. If $h\in(H/2,H)$ misses all the cells at
$kh$ for $1\le k\le m$, then $|f(kh)|\le\delta$.
The squared moment of $hX$ wrapped to $[-\pi,\pi]$ is at most $h^2$.
Its cosine series and $\sum_{k>m}k^{-2}\le1/m$ bound it below by
$H^2$, a contradiction. Counting with $\pi/2$ replaced by $H/2$
gives $dH/\pi\le n+1/2$. Squaring and using $m\ge d-3$ gives the
claim since $2\pi/3+40/(7\pi^2)<27/10$. A nonpositive radicand is
immediate before this last estimate. For $0\le d<10$ the left-hand side
is at most $\max(0,10^2/3-27)=19/3<(6+1/2)^2\le(n+1/2)^2$ by convexity.

\section{Exact repeated-pole radii}\label{app:exact}
The table summarizes $B_s=D_s$. Integer entries are exact; other
decimals are truncated in the tables for $s\le40$ and rounded in the tables for $41\le s\le70$ [numerical]. Each algebraic value is specified by
a primitive minimal polynomial and a rational isolating cell [computer-assisted for $6\le s\le70$].
The type refers to one law or a mixture on an active moment face.
\begin{center}\footnotesize
\begin{tabular}{rrrl@{\qquad}rrrl}\toprule
$s$ & $B_s$ & Degree & Type & $s$ & $B_s$ & Degree & Type\\\midrule
1 & 2 & 1 & pure & 21 & 67.3245096028 & 33 & pure\\
2 & 4 & 1 & pure & 22 & 72.6974997284 & 33 & pure\\
3 & 6 & 1 & pure & 23 & 77.7318708471 & 86 & mixed\\
4 & 8 & 1 & pure & 24 & 83.4662102430 & 37 & pure\\
5 & 10 & 1 & pure & 25 & 88.7229196332 & 94 & mixed\\
6 & 12.7623968474 & 5 & pure & 26 & 94.5925560746 & 102 & mixed\\
7 & 15 & 1 & pure & 27 & 100.6157033347 & 118 & mixed\\
8 & 17.6715557104 & 9 & pure & 28 & 107.1669782865 & 118 & mixed\\
9 & 20.5989377313 & 10 & mixed & 29 & 114.1809399894 & 49 & pure\\
10 & 23.3650499339 & 9 & pure & 30 & 121.0982250903 & 130 & mixed\\
11 & 26.5388826553 & 13 & pure & 31 & 128.1942256131 & 138 & mixed\\
12 & 29.7626439011 & 13 & pure & 32 & 135.5232072161 & 142 & mixed\\
13 & 32.7843983193 & 26 & mixed & 33 & 142.8002453656 & 150 & mixed\\
14 & 36.5215537907 & 17 & pure & 34 & 150.4518257021 & 154 & mixed\\
15 & 39.8389866359 & 17 & pure & 35 & 157.8660688314 & 158 & mixed\\
16 & 43.5160318965 & 21 & pure & 36 & 165.9283327933 & 166 & mixed\\
17 & 48.1679451329 & 25 & pure & 37 & 173.5376241689 & 166 & mixed\\
18 & 52.4990616701 & 25 & pure & 38 & 181.9285608564 & 178 & mixed\\
19 & 57.3511365925 & 70 & mixed & 39 & 190.8993140451 & 186 & mixed\\
20 & 62.2703746752 & 29 & pure & 40 & 199.9448141037 & 190 & mixed\\
\bottomrule\end{tabular}\end{center}
\begin{center}\footnotesize
\begin{tabular}{rrrr@{\qquad}rrrr}\toprule
$s$ & $B_s$ & Degree & $i$ & $s$ & $B_s$ & Degree & $i$\\\midrule
41 & 209.089133549293 & 198 & 169 & 51 & 310.275865093713 & 258 & 261\\
42 & 218.653296757589 & 202 & 268 & 52 & 321.956017073957 & 262 & 148\\
43 & 227.847094098017 & 210 & 141 & 53 & 333.262587694914 & 270 & 282\\
44 & 237.690626390547 & 214 & 195 & 54 & 345.153854121125 & 274 & 293\\
45 & 247.274213993036 & 77 & pure & 55 & 356.783445837581 & 97 & pure\\
46 & 257.360907829072 & 226 & 213 & 56 & 368.977959798017 & 286 & 315\\
47 & 267.114327056052 & 81 & pure & 57 & 380.787204302892 & 101 & pure\\
48 & 277.509045034236 & 238 & 159 & 58 & 393.345227248716 & 298 & 305\\
49 & 288.000092293227 & 246 & 165 & 59 & 405.395086543113 & 105 & pure\\
50 & 299.157302014738 & 250 & 197 & 60 & 418.448436336916 & 310 & 484\\\bottomrule
\end{tabular}
\end{center}
\begin{center}\footnotesize
\begin{tabular}{rrrr@{\qquad}rrrr}\toprule
$s$ & $B_s$ & Degree & $i$ & $s$ & $B_s$ & Degree & $i$\\\midrule
61 & 431.691148633987 & 318 & 373 & 66 & 500.862008235584 & 121 & pure\\
62 & 445.355697216980 & 322 & 513 & 67 & 514.781733527141 & 350 & 643\\
63 & 458.856405679699 & 117 & pure & 68 & 529.236347053896 & 358 & 464\\
64 & 472.846955026984 & 334 & 596 & 69 & 543.509528954342 & 362 & 618\\
65 & 486.489893923200 & 342 & 424 & 70 & 558.350834920157 & 129 & pure\\\bottomrule
\end{tabular}
\end{center}
[computer-assisted] For $41\le s\le60$ the active-set moment and exterior
exclusion tests yield exact algebraic optima. The table displays rounded
values, degrees of the minimal polynomials, and the deleted node $i$
in mixed cases; the second endpoint deletes $i+2$. At $60$ the degree
is $310$ and the isolating cell has half-width $5\cdot10^{-31}$ and
center $418.448436336915617233311122429338$.
[computer-assisted] The same active-set and exterior-exclusion certificates
(with 156--179 exterior rows) establish the exact algebraic optima for
$61\le s\le70$ with isolating cells of half-width $5\cdot10^{-31}$; at $s=70$
the minimal polynomial has degree $129$ and the cell center is
$558.350834920156951630937891007857$.

For $19\le s\le40$, the exact active sets, cells of radius
$5\cdot10^{-31}$ and minimal polynomials were checked by exact arithmetic. The equations and exclusion below apply with the
recorded deleted nodes in the 17 mixed cases. Their mixture straddle,
central slope and sign tests, and 1,743 exterior rows were checked.
For a mixed row, replace the deleted $i$ by $i+2$ for the second law.
The certificates use the lattice signs of both products, so the
intermediate root can lie anywhere in $(i,i+2)$ consistent with the
verified straddle.

[computer-assisted] The active sets for $19\le s\le40$ are listed below in the same
pair-start format (include $1$ when $s$ is even); $q$ is truncated to 22 decimals and
$i$ is the deleted node of a mixed row.
\begin{center}
\scriptsize
\begin{tabular}{@{}rllp{.6\linewidth}@{}}\toprule
$s$ & $q$ (truncated) & $i$ & pair starts\\\midrule
19 & 0.6739271253586185615528 & 86 & \raggedright 1,\allowbreak 3,\allowbreak 6,\allowbreak 10,\allowbreak 14,\allowbreak 21,\allowbreak 29,\allowbreak 38,\allowbreak 86\tabularnewline
20 & 0.6787222922564964496716 & pure & \raggedright 2,\allowbreak 4,\allowbreak 7,\allowbreak 11,\allowbreak 17,\allowbreak 24,\allowbreak 32,\allowbreak 42,\allowbreak 93\tabularnewline
21 & 0.6821761973469704307782 & pure & \raggedright 1,\allowbreak 3,\allowbreak 6,\allowbreak 9,\allowbreak 14,\allowbreak 20,\allowbreak 27,\allowbreak 36,\allowbreak 46,\allowbreak 99\tabularnewline
22 & 0.6860855908380303864714 & pure & \raggedright 2,\allowbreak 4,\allowbreak 7,\allowbreak 11,\allowbreak 16,\allowbreak 23,\allowbreak 30,\allowbreak 40,\allowbreak 51,\allowbreak 105\tabularnewline
23 & 0.6898436313596050012843 & 43 & \raggedright 1,\allowbreak 3,\allowbreak 5,\allowbreak 9,\allowbreak 13,\allowbreak 19,\allowbreak 25,\allowbreak 34,\allowbreak 43,\allowbreak 55,\allowbreak 111\tabularnewline
24 & 0.6927718034590542465609 & pure & \raggedright 2,\allowbreak 4,\allowbreak 7,\allowbreak 11,\allowbreak 16,\allowbreak 22,\allowbreak 29,\allowbreak 37,\allowbreak 48,\allowbreak 60,\allowbreak 118\tabularnewline
25 & 0.6958955354328566118064 & 64 & \raggedright 1,\allowbreak 3,\allowbreak 5,\allowbreak 8,\allowbreak 13,\allowbreak 18,\allowbreak 24,\allowbreak 32,\allowbreak 41,\allowbreak 52,\allowbreak 64,\allowbreak 124\tabularnewline
26 & 0.6992221458093496206199 & 69 & \raggedright 2,\allowbreak 4,\allowbreak 7,\allowbreak 10,\allowbreak 15,\allowbreak 21,\allowbreak 27,\allowbreak 36,\allowbreak 45,\allowbreak 56,\allowbreak 69,\allowbreak 131\tabularnewline
27 & 0.7510684029311749199096 & 47 & \raggedright 1,\allowbreak 3,\allowbreak 6,\allowbreak 10,\allowbreak 14,\allowbreak 21,\allowbreak 28,\allowbreak 37,\allowbreak 47,\allowbreak 60,\allowbreak 74,\allowbreak 136,\allowbreak 169\tabularnewline
28 & 0.7531444627412324150714 & 143 & \raggedright 2,\allowbreak 4,\allowbreak 7,\allowbreak 12,\allowbreak 17,\allowbreak 24,\allowbreak 32,\allowbreak 41,\allowbreak 52,\allowbreak 65,\allowbreak 80,\allowbreak 143,\allowbreak 177\tabularnewline
29 & 0.7560777077343092436360 & pure & \raggedright 1,\allowbreak 3,\allowbreak 6,\allowbreak 9,\allowbreak 14,\allowbreak 20,\allowbreak 27,\allowbreak 35,\allowbreak 45,\allowbreak 57,\allowbreak 70,\allowbreak 86,\allowbreak 152,\allowbreak 187\tabularnewline
30 & 0.7583397063438884217178 & 159 & \raggedright 2,\allowbreak 4,\allowbreak 7,\allowbreak 11,\allowbreak 16,\allowbreak 23,\allowbreak 30,\allowbreak 39,\allowbreak 50,\allowbreak 62,\allowbreak 76,\allowbreak 92,\allowbreak 159,\allowbreak 195\tabularnewline
31 & 0.7611258824612528797872 & 81 & \raggedright 1,\allowbreak 3,\allowbreak 6,\allowbreak 9,\allowbreak 14,\allowbreak 19,\allowbreak 26,\allowbreak 34,\allowbreak 44,\allowbreak 54,\allowbreak 67,\allowbreak 81,\allowbreak 98,\allowbreak 168,\allowbreak 205\tabularnewline
32 & 0.7632957298484857668387 & 104 & \raggedright 2,\allowbreak 4,\allowbreak 7,\allowbreak 11,\allowbreak 16,\allowbreak 22,\allowbreak 29,\allowbreak 38,\allowbreak 48,\allowbreak 59,\allowbreak 72,\allowbreak 87,\allowbreak 104,\allowbreak 176,\allowbreak 214\tabularnewline
33 & 0.7655394028220215393750 & 184 & \raggedright 1,\allowbreak 3,\allowbreak 6,\allowbreak 9,\allowbreak 13,\allowbreak 19,\allowbreak 25,\allowbreak 33,\allowbreak 42,\allowbreak 52,\allowbreak 64,\allowbreak 78,\allowbreak 93,\allowbreak 111,\allowbreak 184,\allowbreak 223\tabularnewline
34 & 0.7677942228222744197103 & 83 & \raggedright 2,\allowbreak 4,\allowbreak 7,\allowbreak 11,\allowbreak 16,\allowbreak 22,\allowbreak 29,\allowbreak 37,\allowbreak 46,\allowbreak 57,\allowbreak 69,\allowbreak 83,\allowbreak 99,\allowbreak 118,\allowbreak 193,\allowbreak 232\tabularnewline
35 & 0.7696506040010772692804 & 105 & \raggedright 1,\allowbreak 3,\allowbreak 5,\allowbreak 9,\allowbreak 13,\allowbreak 18,\allowbreak 24,\allowbreak 32,\allowbreak 40,\allowbreak 50,\allowbreak 62,\allowbreak 75,\allowbreak 89,\allowbreak 105,\allowbreak 124,\allowbreak 202,\allowbreak 242\tabularnewline
36 & 0.7719592560542659291452 & 131 & \raggedright 2,\allowbreak 4,\allowbreak 7,\allowbreak 11,\allowbreak 15,\allowbreak 21,\allowbreak 28,\allowbreak 36,\allowbreak 45,\allowbreak 55,\allowbreak 67,\allowbreak 80,\allowbreak 95,\allowbreak 112,\allowbreak 131,\allowbreak 211,\allowbreak 252\tabularnewline
37 & 0.7737790119532094888625 & 118 & \raggedright 1,\allowbreak 3,\allowbreak 5,\allowbreak 8,\allowbreak 12,\allowbreak 18,\allowbreak 24,\allowbreak 31,\allowbreak 39,\allowbreak 49,\allowbreak 60,\allowbreak 72,\allowbreak 86,\allowbreak 101,\allowbreak 118,\allowbreak 138,\allowbreak 219,\allowbreak 261\tabularnewline
38 & 0.8040043781408200307574 & 265 & \raggedright 2,\allowbreak 4,\allowbreak 7,\allowbreak 11,\allowbreak 17,\allowbreak 23,\allowbreak 31,\allowbreak 40,\allowbreak 50,\allowbreak 61,\allowbreak 74,\allowbreak 89,\allowbreak 106,\allowbreak 124,\allowbreak 145,\allowbreak 228,\allowbreak 265,\allowbreak 315\tabularnewline
39 & 0.8057089470271570481655 & 237 & \raggedright 1,\allowbreak 3,\allowbreak 6,\allowbreak 9,\allowbreak 14,\allowbreak 20,\allowbreak 26,\allowbreak 34,\allowbreak 44,\allowbreak 55,\allowbreak 67,\allowbreak 80,\allowbreak 96,\allowbreak 113,\allowbreak 132,\allowbreak 153,\allowbreak 237,\allowbreak 276,\allowbreak 327\tabularnewline
40 & 0.8074381563558152673515 & 161 & \raggedright 2,\allowbreak 4,\allowbreak 7,\allowbreak 11,\allowbreak 16,\allowbreak 23,\allowbreak 30,\allowbreak 39,\allowbreak 48,\allowbreak 60,\allowbreak 72,\allowbreak 86,\allowbreak 102,\allowbreak 120,\allowbreak 139,\allowbreak 161,\allowbreak 248,\allowbreak 287,\allowbreak 339\tabularnewline
\bottomrule
\end{tabular}
\end{center}

[computer-assisted] The table specifies algebraic numbers by the
equations below. The displayed $B_s$ and $q$ are truncated [numerical],
with rational isolating cells and primitive polynomials. For $s=7$ the entries are exact.
\begin{center}\footnotesize
\begin{tabular}{rrrrl}\toprule
$s$ & $B_s$ & $q$ & $1000\,Y_s$ & interpolation set $I$\\\midrule
6 & 12.762396847480 & 0.507697257082 & $[931,1132]$ & 1,2,3,5,6\\
7 & 15 & $1/2$ & $[900,1101]$ & 1,2,3,4,7,8\\
8 & 17.671555710465 & 0.513984016850 & $[1007,1108]$ & 1,2,3,5,6,8,9\\
9 & 20.598937731349 & 0.524096622432 & $[1001,1202]$ & 1,2,3,4,6,7,10,11\\
10 & 23.365049933943 & 0.528057555282 & $[1068,1169]$ & 1,2,3,4,5,8,9,12,13\\
11 & 26.538882655378 & 0.531515518636 & $[1084,1185]$ & 1,2,3,4,6,7,9,10,15,16\\
12 & 29.762643901151 & 0.542624875618 & $[1086,1287]$ & 1,2,3,4,5,7,8,11,12,17,18\\
13 & 32.784398319338 & 0.545232155931 & $[1148,1249]$ & 1,2,3,4,5,6,9,10,13,14,19,20\\
14 & 36.521553790743 & 0.552397257587 & $[1184,1285]$ & 1,2,3,4,5,7,8,11,12,16,17,22,23\\
15 & 39.838986635941 & 0.556864970006 & $[1206,1307]$ & 1,2,3,4,5,6,8,9,12,13,18,19,25,26\\
16 & 43.516031896556 & 0.561088267302 & $[1228,1329]$ & 1,2,3,4,5,7,8,10,11,15,16,20,21,28,29\\
17 & 48.167945132947 & 0.666683428226 & $[1975,2026]$ & 1,2,3,4,6,7,10,11,15,16,22,23,31,32,75,76\\
18 & 52.499061670138 & 0.670073233987 & $[2005,2056]$ & 1,2,3,4,5,8,9,12,13,18,19,25,26,34,35,81,82\\
\bottomrule\end{tabular}\end{center}
The minimal polynomials for $s=6,7,8$, respectively, are
\[
10r^5-356r^4+4855r^3-32064r^2+103488r-131712,
\qquad r-15,
\]
\[
\begin{aligned}
1379r^9-104016r^8+3382320r^7-62316536r^6+716581152r^5\\
{}-5324942400r^4+25564728512r^3-76563407616r^2+130094350848r-95814157824.
\end{aligned}
\]

\paragraph{Active equations.}
By Lemma~\ref{lem:tail} the law has a free atom at zero and masses
$\Pr(J=k)T(k)$ for $k\ge1$, where $J$ is positive geometric with
ratio $q=y/(1+y)$ and $\deg T\le s-1$.
Write $W_I(k)=\prod_{i\in I}(k-i)$ and $(z,m,a)=E[(1,J,J^2)W_I(J)]$. These are polynomials in $y$. Indeed $E\binom{J-1}{j}=y^j$ and multiplication by $J$ acts as $(1+y)(1+y\partial_y)$. The normalized law for $I$ uses $T=W_I/z$. Its moments are $\mu=m/z,\ \nu=a/z$. The ordinary case solves
\[
az-mz-m^2=0,\qquad r=m/z.
\]
Select $y_*$ by the indicated $q=y_*/(1+y_*)$ and denote the resulting radius by $r_*$. For a fixed slope $H$ set $C=\nu-H\mu$ and define the gap
\[
F(y)=C(y)+H r_*-r_*^2-r_*.
\]
Take $H=\nu'(y_*)/\mu'(y_*)$. Then $F(y_*)=0$. On the central interval $Y_s$ tabulated above the checks below ensure $\mu'>0$ and $(\nu'/\mu')'>0$. Thus $F'=\mu'(\nu'/\mu'-H)$ changes from negative to positive exactly at $y_*$.

\paragraph{Exceptional slopes at 7, 9 and 13.}
Delete $i=8,10,19$ respectively from $I$ to obtain $E$. Use $(Z,M,A)$ for the analogous unnormalized moments of $W_E$. Choose
\[
H(y)=\frac{Az-aZ}{Mz-mZ},\qquad C(y)=\nu-H\mu.
\]
Reduce common polynomial factors first. This makes $L(P)=E[(J^2-HJ-C)P(J)]$ vanish on both $W_E$ and $JW_E$, since $W_I=(k-i)W_E$. Differentiating $L(W_E)=0$ gives $H'M+C'Z=0$ because the geometric score is affine in $J$. Consequently with the varying slope
\[
F'(y)=H'(y)(r_*-M/Z).
\]
Solve $H'(y_*)=0$ and take the smaller root of $r^2+(1-H)r-C=0$ there. The sign checks give the same strict minimum zero of $F$. At seven the $I$ law works directly. At nine and thirteen $K$ replaces $i$ by $i+2$ in $I$. The $I$ and $K$ means straddle $r_*$ strictly. Mix their normalized laws with weight $(r_*-\mu_I)/(\mu_K-\mu_I)$ on $K$. Both obey the same affine relation between second and first moments, giving order two. Factoring out $W_E$ leaves a linear factor with root $(A-r_*M)/(M-r_*Z)$, checked strictly between $i$ and $i+1$.

\paragraph{Duality and uniqueness.}
In all cases $L(W_I)=0$. Interpolation after subtracting a multiple of $W_I$ yields
\[
L(T)=\sum_{j\in I}\frac{L(W_I/(k-j))}{W_I'(j)}T(j).
\]
The central checks give $C<0$ and strictly positive weights except for the deleted node in the exceptional cases, whose weight vanishes. For a feasible law at $r_*$,
\[
-F(y)=L(T)-Cp_0\ge0.
\]
Hence only $y_*$ survives, $p_0=0$, and T vanishes at every strictly weighted node. In the ordinary case this fixes T up to scale. In the exceptional cases $T\in W_E\operatorname{span}(1,k)$ and normalization and mean determine it uniquely since $Z\ne0$ and $r_*\ne M/Z$ (existence then implies independence of the two equations).

Any larger feasible radius could be thinned to $r_*$ by retaining counts independently with probability $r_*/r$. This leaves a strictly positive zero atom, impossible once the exterior is excluded. This argument also rules out a larger supremum without assuming attainment.

\paragraph{Exterior exclusion.}
At radius $r=r_*\ge12$ necessarily $(r/s-1)/2\le y<10s$. Indeed $G((w+q)/(1+qw))$ is a polynomial of degree at most s bounded by one on the circle. Bernstein's circle inequality gives
\[
|G'(e^{it})|\le s(1+2y)/(1+2y(1+y)(1-\cos t)).
\]
Use zero for the lower bound. At $t=2/(3\sqrt r)$, taking real parts after centering gives a lower bound $r(1-rt^2/2-t)>r/2$ by $\cos x\ge1-x^2/2$ and $|e^{ix}-1|\le|x|$. The upper bound is at most $5sr/y$ by $1-\cos t\ge9t^2/20$.

For rational bounds $l_r<r_*<u_r$, cover from $(l_r/s-1)/2$ to the central interval and from its right endpoint to $10s$. A row $[v,w]$ thins a putative law at Y by $v/Y$, giving parameter v and radius in $[l_r v/w,u_r]$. At v use a rational t and distinct positive nodes with monic product W of degree $s-1$. Set
\[
g_0=E[(J-t)^2W(J)]/E[W(J)],\qquad g=\min(g_0,t^2).
\]
Check the denominator is nonzero and the interpolation weights for $(J-t)^2-g_0$ nonnegative. Thus $E(K-t)^2\ge g$ including the atom. Check $g>x+(x-t)^2$ at both radius endpoints. Convexity excludes the entire row.

\paragraph{Exact checks.}
The verifier regenerates 389 exterior rows and independently checks the
polynomial products and geometric moments. It isolates the defining root
in $y$ near the tabulated $q/(1-q)$ to width at most $10^{-70}$,
checks the signs up to the last integer zero and the sign beyond all
roots, and brackets the radius by cross multiplication or quadratic signs.
Resultants eliminate $y$. Rational factorization and isolating root counts
select the minimal polynomial.
For polynomial positivity on $[a,b]$ the test requires all coefficients of $(1+t)^d p((a+bt)/(1+t))$ strictly positive after clearing denominators. The ordinary derivative tests use $d=m'z-mz'$, $h=a'z-az'$ and check $d>0$, $h'd-d'h>0$. For the weights and $-C$ test both rational bounds on the constant slope by linearity. In the exceptional cases write $H=h/d$ in reduced form with $d>0$. For the selected factor $G$ of $f=h'd-d'h$, check $G'$ of constant strict sign and
\[
\operatorname{sign}(G')\,(f/G)(xZ-M)Z>0
\]
at both radius bounds throughout the central interval. This proves the asserted derivative sign and nondegeneracy. The signs of $z$ and of $Z$ where needed are checked separately. All proof computations use integers, rationals and exact polynomial operations.
\paragraph{Algebraic specifications for the larger degrees [computer-assisted].}
For each row below include both $a,a+1$ for each listed pair start $a$,
and also $1$ if $s$ is even. Use the ordinary equation above for a pure
row. For a mixed row use $H'=0$ and the smaller radius root above
with the indicated deletion $i$ from the radius table.
In each case choose the irreducible factor of the defining polynomial
that changes sign across the $q$ cell, with half-width $5\cdot10^{-31}$.
The additional classifications are $i=373$ at $s=61$, $i=513$ at $s=62$,
$i=596$ at $s=64$, $i=424$ at $s=65$, $i=643$ at $s=67$, $i=464$ at $s=68$
and $i=618$ at $s=69$; the rows $s=63,66,70$ are pure.

\begin{center}
\scriptsize
\begin{tabular}{@{}rlp{.675\linewidth}@{}}\toprule
$s$ & center of $q$ cell & pair starts\\\midrule
41 & 0.808766166863076220833430262545 & \raggedright 1,\allowbreak 3,\allowbreak 6,\allowbreak 9,\allowbreak 13,\allowbreak 19,\allowbreak 26,\allowbreak 34,\allowbreak 43,\allowbreak 53,\allowbreak 65,\allowbreak 78,\allowbreak 92,\allowbreak 109,\allowbreak 127,\allowbreak 147,\allowbreak 169,\allowbreak 258,\allowbreak 298,\allowbreak 350\tabularnewline
42 & 0.810666244174083285993864513490 & \raggedright 2,\allowbreak 4,\allowbreak 7,\allowbreak 11,\allowbreak 16,\allowbreak 22,\allowbreak 29,\allowbreak 38,\allowbreak 47,\allowbreak 58,\allowbreak 70,\allowbreak 84,\allowbreak 99,\allowbreak 116,\allowbreak 134,\allowbreak 155,\allowbreak 178,\allowbreak 268,\allowbreak 310,\allowbreak 363\tabularnewline
43 & 0.811916771415888552844916997262 & \raggedright 1,\allowbreak 3,\allowbreak 6,\allowbreak 9,\allowbreak 13,\allowbreak 19,\allowbreak 25,\allowbreak 33,\allowbreak 42,\allowbreak 51,\allowbreak 63,\allowbreak 75,\allowbreak 89,\allowbreak 105,\allowbreak 122,\allowbreak 141,\allowbreak 163,\allowbreak 187,\allowbreak 278,\allowbreak 320,\allowbreak 375\tabularnewline
44 & 0.813466392148584483072229925385 & \raggedright 2,\allowbreak 4,\allowbreak 7,\allowbreak 11,\allowbreak 16,\allowbreak 22,\allowbreak 29,\allowbreak 37,\allowbreak 46,\allowbreak 56,\allowbreak 68,\allowbreak 81,\allowbreak 96,\allowbreak 112,\allowbreak 130,\allowbreak 149,\allowbreak 171,\allowbreak 195,\allowbreak 289,\allowbreak 332,\allowbreak 387\tabularnewline
45 & 0.814964386679634426500349247861 & \raggedright 1,\allowbreak 3,\allowbreak 5,\allowbreak 9,\allowbreak 13,\allowbreak 18,\allowbreak 25,\allowbreak 32,\allowbreak 40,\allowbreak 50,\allowbreak 61,\allowbreak 73,\allowbreak 87,\allowbreak 102,\allowbreak 118,\allowbreak 137,\allowbreak 157,\allowbreak 179,\allowbreak 204,\allowbreak 300,\allowbreak 344,\allowbreak 400\tabularnewline
46 & 0.816365155518171450154443169196 & \raggedright 2,\allowbreak 4,\allowbreak 7,\allowbreak 11,\allowbreak 15,\allowbreak 21,\allowbreak 28,\allowbreak 36,\allowbreak 45,\allowbreak 55,\allowbreak 66,\allowbreak 79,\allowbreak 93,\allowbreak 108,\allowbreak 126,\allowbreak 144,\allowbreak 165,\allowbreak 188,\allowbreak 213,\allowbreak 311,\allowbreak 355,\allowbreak 413\tabularnewline
47 & 0.817567377236693512468201485987 & \raggedright 1,\allowbreak 3,\allowbreak 5,\allowbreak 9,\allowbreak 13,\allowbreak 18,\allowbreak 24,\allowbreak 31,\allowbreak 40,\allowbreak 49,\allowbreak 60,\allowbreak 71,\allowbreak 84,\allowbreak 99,\allowbreak 115,\allowbreak 132,\allowbreak 152,\allowbreak 173,\allowbreak 196,\allowbreak 222,\allowbreak 322,\allowbreak 367,\allowbreak 425\tabularnewline
48 & 0.818874616449650965529944339122 & \raggedright 2,\allowbreak 4,\allowbreak 7,\allowbreak 11,\allowbreak 15,\allowbreak 21,\allowbreak 27,\allowbreak 35,\allowbreak 44,\allowbreak 54,\allowbreak 65,\allowbreak 77,\allowbreak 90,\allowbreak 105,\allowbreak 122,\allowbreak 140,\allowbreak 159,\allowbreak 181,\allowbreak 205,\allowbreak 232,\allowbreak 333,\allowbreak 379,\allowbreak 438\tabularnewline
49 & 0.838861059792338643100842926904 & \raggedright 1,\allowbreak 3,\allowbreak 6,\allowbreak 9,\allowbreak 14,\allowbreak 19,\allowbreak 26,\allowbreak 34,\allowbreak 43,\allowbreak 54,\allowbreak 65,\allowbreak 78,\allowbreak 92,\allowbreak 108,\allowbreak 126,\allowbreak 145,\allowbreak 165,\allowbreak 188,\allowbreak 213,\allowbreak 241,\allowbreak 344,\allowbreak 388,\allowbreak 441,\allowbreak 508\tabularnewline
50 & 0.840071062041264104313628176879 & \raggedright 2,\allowbreak 4,\allowbreak 7,\allowbreak 11,\allowbreak 16,\allowbreak 22,\allowbreak 30,\allowbreak 38,\allowbreak 48,\allowbreak 59,\allowbreak 71,\allowbreak 84,\allowbreak 99,\allowbreak 115,\allowbreak 133,\allowbreak 153,\allowbreak 174,\allowbreak 197,\allowbreak 223,\allowbreak 251,\allowbreak 356,\allowbreak 401,\allowbreak 455,\allowbreak 523\tabularnewline
51 & 0.841091334023252417024917211219 & \raggedright 1,\allowbreak 3,\allowbreak 6,\allowbreak 9,\allowbreak 13,\allowbreak 19,\allowbreak 26,\allowbreak 33,\allowbreak 42,\allowbreak 52,\allowbreak 64,\allowbreak 76,\allowbreak 90,\allowbreak 105,\allowbreak 122,\allowbreak 141,\allowbreak 161,\allowbreak 183,\allowbreak 207,\allowbreak 233,\allowbreak 261,\allowbreak 368,\allowbreak 414,\allowbreak 468,\allowbreak 538\tabularnewline
52 & 0.842229325763822131994209166883 & \raggedright 2,\allowbreak 4,\allowbreak 7,\allowbreak 11,\allowbreak 16,\allowbreak 22,\allowbreak 29,\allowbreak 37,\allowbreak 47,\allowbreak 57,\allowbreak 69,\allowbreak 82,\allowbreak 97,\allowbreak 112,\allowbreak 130,\allowbreak 148,\allowbreak 169,\allowbreak 192,\allowbreak 216,\allowbreak 243,\allowbreak 272,\allowbreak 381,\allowbreak 427,\allowbreak 482,\allowbreak 553\tabularnewline
53 & 0.843182685245981941993819899641 & \raggedright 1,\allowbreak 3,\allowbreak 6,\allowbreak 9,\allowbreak 13,\allowbreak 19,\allowbreak 25,\allowbreak 33,\allowbreak 41,\allowbreak 51,\allowbreak 62,\allowbreak 74,\allowbreak 88,\allowbreak 103,\allowbreak 119,\allowbreak 137,\allowbreak 156,\allowbreak 177,\allowbreak 200,\allowbreak 225,\allowbreak 253,\allowbreak 282,\allowbreak 393,\allowbreak 440,\allowbreak 496,\allowbreak 568\tabularnewline
54 & 0.844282459693901864456132071052 & \raggedright 2,\allowbreak 4,\allowbreak 7,\allowbreak 11,\allowbreak 16,\allowbreak 22,\allowbreak 29,\allowbreak 37,\allowbreak 46,\allowbreak 56,\allowbreak 68,\allowbreak 80,\allowbreak 94,\allowbreak 110,\allowbreak 126,\allowbreak 145,\allowbreak 164,\allowbreak 186,\allowbreak 210,\allowbreak 235,\allowbreak 263,\allowbreak 293,\allowbreak 406,\allowbreak 454,\allowbreak 511,\allowbreak 584\tabularnewline
55 & 0.845250339487192409808843581316 & \raggedright 1,\allowbreak 3,\allowbreak 5,\allowbreak 9,\allowbreak 13,\allowbreak 18,\allowbreak 25,\allowbreak 32,\allowbreak 41,\allowbreak 50,\allowbreak 61,\allowbreak 73,\allowbreak 86,\allowbreak 100,\allowbreak 116,\allowbreak 133,\allowbreak 152,\allowbreak 173,\allowbreak 195,\allowbreak 219,\allowbreak 245,\allowbreak 273,\allowbreak 304,\allowbreak 419,\allowbreak 467,\allowbreak 525,\allowbreak 599\tabularnewline
56 & 0.846283132631237513074933534151 & \raggedright 2,\allowbreak 4,\allowbreak 7,\allowbreak 11,\allowbreak 16,\allowbreak 21,\allowbreak 28,\allowbreak 36,\allowbreak 45,\allowbreak 55,\allowbreak 66,\allowbreak 79,\allowbreak 92,\allowbreak 107,\allowbreak 123,\allowbreak 141,\allowbreak 160,\allowbreak 181,\allowbreak 204,\allowbreak 228,\allowbreak 255,\allowbreak 284,\allowbreak 315,\allowbreak 432,\allowbreak 481,\allowbreak 540,\allowbreak 615\tabularnewline
57 & 0.847196628380108462979042985780 & \raggedright 1,\allowbreak 3,\allowbreak 5,\allowbreak 9,\allowbreak 13,\allowbreak 18,\allowbreak 24,\allowbreak 31,\allowbreak 40,\allowbreak 49,\allowbreak 60,\allowbreak 71,\allowbreak 84,\allowbreak 98,\allowbreak 114,\allowbreak 130,\allowbreak 149,\allowbreak 168,\allowbreak 190,\allowbreak 213,\allowbreak 238,\allowbreak 265,\allowbreak 294,\allowbreak 326,\allowbreak 445,\allowbreak 495,\allowbreak 554,\allowbreak 630\tabularnewline
58 & 0.848293966779910511767964146331 & \raggedright 2,\allowbreak 4,\allowbreak 7,\allowbreak 11,\allowbreak 15,\allowbreak 21,\allowbreak 28,\allowbreak 35,\allowbreak 44,\allowbreak 54,\allowbreak 65,\allowbreak 77,\allowbreak 90,\allowbreak 105,\allowbreak 121,\allowbreak 138,\allowbreak 157,\allowbreak 177,\allowbreak 199,\allowbreak 222,\allowbreak 248,\allowbreak 275,\allowbreak 305,\allowbreak 338,\allowbreak 458,\allowbreak 509,\allowbreak 569,\allowbreak 646\tabularnewline
59 & 0.849139047088802479521062629325 & \raggedright 1,\allowbreak 3,\allowbreak 5,\allowbreak 9,\allowbreak 13,\allowbreak 18,\allowbreak 24,\allowbreak 31,\allowbreak 39,\allowbreak 48,\allowbreak 59,\allowbreak 70,\allowbreak 82,\allowbreak 96,\allowbreak 111,\allowbreak 128,\allowbreak 145,\allowbreak 164,\allowbreak 185,\allowbreak 207,\allowbreak 231,\allowbreak 257,\allowbreak 286,\allowbreak 316,\allowbreak 349,\allowbreak 471,\allowbreak 523,\allowbreak 584,\allowbreak 662\tabularnewline
60 & 0.863140646627601694634022423647 & \raggedright 2,\allowbreak 4,\allowbreak 7,\allowbreak 11,\allowbreak 16,\allowbreak 22,\allowbreak 30,\allowbreak 38,\allowbreak 47,\allowbreak 58,\allowbreak 70,\allowbreak 83,\allowbreak 97,\allowbreak 113,\allowbreak 130,\allowbreak 148,\allowbreak 168,\allowbreak 190,\allowbreak 213,\allowbreak 238,\allowbreak 266,\allowbreak 295,\allowbreak 327,\allowbreak 361,\allowbreak 484,\allowbreak 535,\allowbreak 593,\allowbreak 661,\allowbreak 748\tabularnewline
61 & 0.864037442239231342170634290204 & \raggedright 1,\allowbreak 3,\allowbreak 6,\allowbreak 9,\allowbreak 13,\allowbreak 19,\allowbreak 26,\allowbreak 33,\allowbreak 42,\allowbreak 52,\allowbreak 63,\allowbreak 75,\allowbreak 89,\allowbreak 104,\allowbreak 120,\allowbreak 138,\allowbreak 157,\allowbreak 177,\allowbreak 199,\allowbreak 223,\allowbreak 249,\allowbreak 276,\allowbreak 306,\allowbreak 339,\allowbreak 373,\allowbreak 499,\allowbreak 550,\allowbreak 609,\allowbreak 678,\allowbreak 766\tabularnewline
62 & 0.864808644258469898432220820067 & \raggedright 2,\allowbreak 4,\allowbreak 7,\allowbreak 11,\allowbreak 16,\allowbreak 22,\allowbreak 29,\allowbreak 37,\allowbreak 47,\allowbreak 57,\allowbreak 69,\allowbreak 81,\allowbreak 95,\allowbreak 111,\allowbreak 127,\allowbreak 145,\allowbreak 165,\allowbreak 186,\allowbreak 208,\allowbreak 233,\allowbreak 259,\allowbreak 287,\allowbreak 318,\allowbreak 350,\allowbreak 386,\allowbreak 513,\allowbreak 566,\allowbreak 625,\allowbreak 695,\allowbreak 784\tabularnewline
63 & 0.865579090226838180829621965960 & \raggedright 1,\allowbreak 3,\allowbreak 6,\allowbreak 9,\allowbreak 13,\allowbreak 19,\allowbreak 25,\allowbreak 33,\allowbreak 41,\allowbreak 51,\allowbreak 62,\allowbreak 74,\allowbreak 87,\allowbreak 102,\allowbreak 118,\allowbreak 135,\allowbreak 153,\allowbreak 173,\allowbreak 195,\allowbreak 218,\allowbreak 243,\allowbreak 269,\allowbreak 298,\allowbreak 329,\allowbreak 362,\allowbreak 399,\allowbreak 528,\allowbreak 581,\allowbreak 641,\allowbreak 712,\allowbreak 802\tabularnewline
64 & 0.866396844014146545825505530483 & \raggedright 2,\allowbreak 4,\allowbreak 7,\allowbreak 11,\allowbreak 16,\allowbreak 22,\allowbreak 29,\allowbreak 37,\allowbreak 46,\allowbreak 56,\allowbreak 67,\allowbreak 80,\allowbreak 94,\allowbreak 109,\allowbreak 125,\allowbreak 142,\allowbreak 161,\allowbreak 182,\allowbreak 204,\allowbreak 228,\allowbreak 253,\allowbreak 280,\allowbreak 309,\allowbreak 341,\allowbreak 375,\allowbreak 412,\allowbreak 543,\allowbreak 596,\allowbreak 657,\allowbreak 729,\allowbreak 821\tabularnewline
65 & 0.867144396628898308001958949796 & \raggedright 1,\allowbreak 3,\allowbreak 6,\allowbreak 9,\allowbreak 13,\allowbreak 18,\allowbreak 25,\allowbreak 32,\allowbreak 41,\allowbreak 50,\allowbreak 61,\allowbreak 73,\allowbreak 86,\allowbreak 100,\allowbreak 115,\allowbreak 132,\allowbreak 150,\allowbreak 170,\allowbreak 191,\allowbreak 213,\allowbreak 237,\allowbreak 263,\allowbreak 291,\allowbreak 321,\allowbreak 353,\allowbreak 387,\allowbreak 424,\allowbreak 558,\allowbreak 612,\allowbreak 674,\allowbreak 746,\allowbreak 839\tabularnewline
66 & 0.867923154159171662132896385503 & \raggedright 2,\allowbreak 4,\allowbreak 7,\allowbreak 11,\allowbreak 16,\allowbreak 21,\allowbreak 28,\allowbreak 36,\allowbreak 45,\allowbreak 55,\allowbreak 66,\allowbreak 79,\allowbreak 92,\allowbreak 107,\allowbreak 123,\allowbreak 140,\allowbreak 158,\allowbreak 178,\allowbreak 200,\allowbreak 223,\allowbreak 247,\allowbreak 274,\allowbreak 302,\allowbreak 332,\allowbreak 365,\allowbreak 400,\allowbreak 438,\allowbreak 573,\allowbreak 628,\allowbreak 690,\allowbreak 764,\allowbreak 858\tabularnewline
67 & 0.868598019605584509394718125675 & \raggedright 1,\allowbreak 3,\allowbreak 5,\allowbreak 9,\allowbreak 13,\allowbreak 18,\allowbreak 24,\allowbreak 32,\allowbreak 40,\allowbreak 49,\allowbreak 60,\allowbreak 71,\allowbreak 84,\allowbreak 98,\allowbreak 113,\allowbreak 130,\allowbreak 147,\allowbreak 166,\allowbreak 187,\allowbreak 209,\allowbreak 232,\allowbreak 257,\allowbreak 284,\allowbreak 313,\allowbreak 344,\allowbreak 377,\allowbreak 412,\allowbreak 451,\allowbreak 588,\allowbreak 643,\allowbreak 707,\allowbreak 781,\allowbreak 876\tabularnewline
68 & 0.869345341925269417573536164329 & \raggedright 2,\allowbreak 4,\allowbreak 7,\allowbreak 11,\allowbreak 15,\allowbreak 21,\allowbreak 28,\allowbreak 36,\allowbreak 44,\allowbreak 54,\allowbreak 65,\allowbreak 77,\allowbreak 90,\allowbreak 105,\allowbreak 120,\allowbreak 137,\allowbreak 155,\allowbreak 175,\allowbreak 196,\allowbreak 218,\allowbreak 242,\allowbreak 268,\allowbreak 295,\allowbreak 324,\allowbreak 356,\allowbreak 389,\allowbreak 425,\allowbreak 464,\allowbreak 603,\allowbreak 660,\allowbreak 724,\allowbreak 799,\allowbreak 895\tabularnewline
69 & 0.869990826491170074155687929723 & \raggedright 1,\allowbreak 3,\allowbreak 5,\allowbreak 9,\allowbreak 13,\allowbreak 18,\allowbreak 24,\allowbreak 31,\allowbreak 39,\allowbreak 49,\allowbreak 59,\allowbreak 70,\allowbreak 83,\allowbreak 96,\allowbreak 111,\allowbreak 127,\allowbreak 144,\allowbreak 163,\allowbreak 183,\allowbreak 204,\allowbreak 227,\allowbreak 252,\allowbreak 278,\allowbreak 306,\allowbreak 335,\allowbreak 367,\allowbreak 401,\allowbreak 438,\allowbreak 478,\allowbreak 618,\allowbreak 676,\allowbreak 740,\allowbreak 816,\allowbreak 914\tabularnewline
70 & 0.870725198340520272312154883705 & \raggedright 2,\allowbreak 4,\allowbreak 7,\allowbreak 11,\allowbreak 15,\allowbreak 21,\allowbreak 27,\allowbreak 35,\allowbreak 44,\allowbreak 53,\allowbreak 64,\allowbreak 76,\allowbreak 89,\allowbreak 103,\allowbreak 118,\allowbreak 135,\allowbreak 152,\allowbreak 171,\allowbreak 192,\allowbreak 214,\allowbreak 237,\allowbreak 262,\allowbreak 288,\allowbreak 317,\allowbreak 347,\allowbreak 380,\allowbreak 414,\allowbreak 452,\allowbreak 492,\allowbreak 634,\allowbreak 692,\allowbreak 758,\allowbreak 835,\allowbreak 933\tabularnewline
\bottomrule
\end{tabular}
\end{center}

\section{Polynomial certificates}\label{app:cert}
[computer-assisted] The remaining gap lists, in the same convention, are
given below. With offsets $\delta_i=-2-g_i$ listed in increasing order,
the inputs satisfy $\delta_i\equiv 2(i-1)\pmod4$, $\delta_i\le2i-6$,
and the omitted sites are distinct and positive. These conditions give
an even number of retained sites above every omitted site.
\begin{center}\footnotesize
\begin{tabular}{rl}\toprule
$k$ & gaps\\\midrule
611--649 & $18,8,2,0,-6,-8$\\
650 & $18,12,2,0,-6,-8$\\
651--654 & $18,12,2,0,-6,-8,-10$\\
655--688 & $18,12,6,0,-6,-8,-10$\\
689--721 & $18,12,6,0,-2,-8,-10$\\
722--767 & $22,12,6,0,-2,-8,-10,-12$\\
768--783 & $22,12,6,4,-2,-8,-10,-12$\\
784--786 & $22,16,6,4,-2,-8,-10,-12$\\
787--796 & $22,16,6,4,-2,-4,-10,-12$\\
797--800 & $22,16,10,4,-2,-4,-10,-12$\\
801--838 & $22,16,10,4,-2,-4,-10,-12,-14$\\
839--861 & $26,16,10,4,-2,-4,-10,-12,-14$\\
862--868 & $26,16,10,4,2,-4,-10,-12,-14$\\
869--873 & $26,16,10,4,2,-4,-6,-12,-14$\\
874--921 & $26,16,10,4,2,-4,-6,-12,-14,-16$\\
922--932 & $26,20,10,4,2,-4,-6,-12,-14,-16$\\
933--936 & $26,20,10,8,2,-4,-6,-12,-14,-16$\\
937--949 & $26,20,14,8,2,-4,-6,-12,-14,-16$\\
950 & $30,20,14,8,2,-4,-6,-12,-14,-16$\\
951--957 & $30,20,14,8,2,-4,-6,-12,-14,-16,-18$\\
958--960 & $30,20,14,8,2,-4,-6,-8,-14,-16,-18$\\
961--1018 & $30,20,14,8,2,0,-6,-8,-14,-16,-18$\\
1019--1034 & $30,20,14,8,2,0,-6,-8,-14,-16,-18,-20$\\
1035--1043 & $30,20,14,8,6,0,-6,-8,-14,-16,-18,-20$\\
1044--1052 & $30,20,14,8,6,0,-6,-8,-10,-16,-18,-20$\\
1053--1063 & $30,24,14,8,6,0,-6,-8,-10,-16,-18,-20$\\
1064--1067 & $34,24,14,8,6,0,-6,-8,-10,-16,-18,-20$\\
1068--1072 & $34,24,14,8,6,0,-2,-8,-10,-16,-18,-20$\\
1073--1075 & $34,24,18,8,6,0,-2,-8,-10,-16,-18,-20$\\
1076--1090 & $34,24,18,12,6,0,-2,-8,-10,-16,-18,-20$\\
1091--1100 & $34,24,18,12,6,0,-2,-8,-10,-16,-18,-20,-22$\\
\bottomrule
\end{tabular}
\end{center}
For these rows Newton proposals are bracketed by outward-rounded
signs of $M_V(P)$. The interpolating numerators are evaluated by
synthetic division (the polynomial-part convolution at the squared nodes).
The even $Q$ is tested in $z=x^2$. The constant coefficient is checked
strictly positive at $z=0$. Projective subdivision covers the rest of the
positive half-line by translation and reversed-coefficient translation;
an exact dyadic lower polynomial with Bernstein checks handles the fallback.
Together with the squared-amplitude construction this certifies
$L_k=\gamma^*_{2k}$ through $k=1100$. At $k=1100$ the common root is in
$(803.936056003887242231535515,\,803.936056003887242231535516)$.
[computer-assisted] 
The following rows list $k$, a prime $\ell$, and the ascending coefficients
of the primitive integer minimal polynomial of $\gamma_{2k}$, with positive
leading coefficient. Divide $G_k$ by $V^{1-a}$ and remove the content.
Reduction modulo $\ell$ preserves degree $n$ and is irreducible. Indeed the
Euclidean checks give $\gcd(g,X^{\ell^i}-X)=1$ modulo $\ell$ for the primitive
polynomial $g$ and $1\le i\le\lfloor n/2\rfloor$, computing successive
$\ell$-th powers modulo $g$. Any proper factorization would have an irreducible
factor of such a degree $i$, whose residue field has $\ell^i$ elements,
contradicting the check. Gauss's lemma concludes. Minimality is ancillary
to the limits.
{\footnotesize
\begin{verbatim}
 1   2  -1 1
 2   2  -4 3
 3  11  -225 259 -105 15
 4  11  -768 784 -280 35
 5  37  -297675 352407 -172810 43890 -5775 315
 6  23  -4915200 5395456 -2446400 572880 -69300 3465
 7  29  -6087156075 7292696493 -3841278805 1153367215 -213238025 24279255 -1576575
        45045
 8  17  -138726604800 157294854144 -78293196800 22180238080 -3863059200 413693280
        -25225200 675675
 9  41  -395817323776875 477336387679875 -261042753755556 84979180131620
        -18150062573370 2637859794570 -260902261620 16935658740 -654729075
        11486475
10 127  -11506539508531200 13288048674471936 -6952186891468800 2163093366210560
        -441130896460800 61155536682240 -5763943785600 356172616800 -13094581500
        218243025
11  61  -63014513762602276875 76309875748692833625 -42707926241367380631
        14582711944509013305 -3375717725383436510 556310757158215290
        -66603956254625790 5793554737340370 -358845439127175 15073827493725
        -386508397275 4583103525
12 107  -445533209770328064000 520616313230878310400 -280969831084430721024
        92452017977275973632 -20610100030108925952 3268682996424265728
        -376356132527671296 31462048572514560 -1871495745799680 75446439148080
        -1855240306920 21082276215
\end{verbatim}
}

For the limit certificates use $g=G_k/V^{1-a}$ before removing content.
Check $g(0)<0<g(k)$ and positivity of $g'$ on $[0,\infty)$ for $2\le k\le12$.
Bisect $[0,k]$ 160 times using exact signs, obtaining $[l,h]$ containing
$\gamma$. Form $Q$ with $V$ in place of $\gamma$ by polynomial multiplication
and Gaussian moments. Odd coefficients vanish identically. Above degree
$2d$ each coefficient vanishes identically or is $G_k(V)/V$ for even $k$,
hence vanishes at the root. In each remaining even coefficient replace
each monomial $a_iV^i$ by $a_i l^i$ if $a_i\ge0$ and $a_i h^i$ otherwise.
The resulting polynomial in $x^2$ is a lower bound. Check strict positivity
on the nonnegative axis with positive leading coefficient of degree $d$.

For either positivity test on a polynomial $P_*$ of degree $n$, check all
coefficients of $P_*(R+t)$ positive, taking $R=k$ for the derivative and
$R=4r_0^2$ for the lower polynomial. On $[u,v]=[0,R]$ check all coefficients of
\[
 (1+t)^n P_*\big(u+(v-u)t/(1+t)\big)
\]
positive. This covers the interval including both endpoints by $0\le t\le\infty$.
If inconclusive, bisect and check both halves. All rows pass within depth 30
using only integers and rationals.

\section{Refined balance estimates}\label{app:refined}
Use $v$ for the trial parameter in this appendix and set
$T=\sqrt{(y^2+c^2)(y^2+d^2)}$. With the elliptic parameters of
Section~\ref{sec:growth}, the density on $c<|x|<d$ is
\[
 \rho(x)=\frac{4d}{\pi v}\{E(\psi\mid n)-aF(\psi\mid n)\},\qquad
 \psi=\arcsin\sqrt{(1-x^2/d^2)/n}.
\]
Extend it by one inside and zero outside. Put
\[
 H(z)=\int\frac{\rho(x)}{z-x}\,dx-4z/v,\qquad
 S(z)=\sqrt{(z^2-c^2)(z^2-d^2)}\sim z^2.
\]
The resolvent satisfies
$H'=-(4/v)(z^2-d^2a)/S$. The boundary values are
$H(0+)=-\mathrm i\pi$ on the upper lip and $H(d)=0$.
Consequently
\[
 B_v'(y)=-\pi+\frac{4d}{v}\int_0^{y/d}
 \frac{s^2+a}{\sqrt{(s^2+m^2)(s^2+1)}}\,ds.
\]
Substituting $s=m\tan\theta$ gives the elliptic stationarity equation.
At stationarity $H(iy)=-2\pi i$. Integrate $H$ from $d$ to $iy$
and subtract $2\pi y$ from the real part. Integration by parts cancels
the boundary term and, using $h-d^2a=v/2$ and $S(iy)=-T$, gives
\[
 \mathcal F(v)=B_v(y)-\lambda
     =\operatorname{acosh}((y^2+h)/b)-2T/v .
\]
The primitives use $S$ and $\log(z^2-h+S)$. At balance this gives
$\sinh z/z=J/n$ since $2b/v=n/J$. The positive inverse is unique by
strict increase. The balance characterization in Section~\ref{sec:growth}
identifies the root in the stated domain. The inverse parametrization
is analytic there since $K(2E-nK)$ is strictly increasing with positive
derivative in $q$, using $(2E-nK)'=(E-nK)/(2q)>0$.

\paragraph{Derivative of the optimized difference.}

Locally y is analytic by $B''>0$. At fixed z,
\[
 \partial_v H=\frac4{v^2}\frac{z(z^2-h)}{S}.
\]
In fact $S\partial_v H$ extends across the real axis. On the bands H changes sign, on the saturated interval its jump is constant, and elsewhere it is continuous. The endpoint expansions are a constant plus a convergent series in odd powers of the local square root by the displayed derivative of H. Differentiating costs at worst an inverse square root. The constants at the endpoints are fixed by saturation and the zero real part. These expansions depend analytically on v, as also follows by integrating from d. At infinity the Cauchy transform $W(z):=\int\frac{\rho(x)}{z-x}\,dx=H(z)+4z/v$ satisfies $W(z)=2/z+O(z^{-3})$ with fixed mass and symmetry, giving exactly the polynomial stated by Liouville's theorem. Differentiating the integral for the optimized difference gives no moving-end contributions by $H(d)=0$ and stationarity (the integrable derivative at d justifies differentiation, or use the local expansion). Hence
\[
 \mathcal F'(v)=\Re\int_d^{iy}\partial_v H\,dz=-2T/v^2.
\]

\paragraph{A mesh product estimate.}

We give details because a bounded counting discrepancy alone loses a power of k. All constants below are uniform for v in a sufficiently small closed neighborhood of $v_0$. Write $\delta=1/k$, $[r]=\max(|r|,\delta)$, and use capped products replacing every absolute linear factor by its bracket. Work on any fixed compact real x interval. All continuum potentials below use the ordinary log.

Consider an interval measured from its sparse end by $s\in[0,A]$ (either orientation), with density $p(s)\asymp\sqrt{s}$, $0\le p\le1/2$, and A bounded above and away from zero. Its dense end is a block boundary of a grid of blocks of width $r\delta$, each containing r consecutive mesh sites at cell centers, $r=1$ or 2. Suppose $k\int p=rN$ with integer N. Make N equal-mass cells with mass r under $kp\,ds$. Replace each cell by a block of r sites, rounding its mass centroid to a grid block center. This can be done with bounded discrepancy and the following bounds for the capped product divided by $\exp(k\int p(s)\log|x-s|\,ds)$, using the same oriented coordinate for x:
\[
 C^{-1}(|x|+k^{-2/3})^{r/2}\ \le\ \text{ratio}\ \le C .
 \tag{*}
\]

Indeed the centroid separation is at least $2r\delta$ by the density bound (the mean distance from either end of a cell is at least $r\delta$ by filling nearest the end). Round each to a neighboring floor or ceiling center so that the cumulative signed rounding error stays within $r\delta$ by choosing the opposite sign to the existing sum. The choices are distinct and stay inside the interval for large k, since the first centroid is at distance comparable to $k^{-2/3}$ and the last has distance at least $r\delta$ from the dense end. The last selected block may touch that end. Discrepancy follows from one block per cell up to displacements $O(\delta)$ and the density cap.

For details of the potential estimate number cells from the sparse end. Right endpoints satisfy $s_j\asymp(j/k)^{2/3}$, lengths $l_j\asymp k^{-2/3}j^{-1/3}$ by integration, and the conditional probability density in each cell is bounded by $C/l_j$. Call a cell near if its centroid has distance at most $10l_j$ from x. If x projects to cell i on the interval, the distance for $|j-i|\ge2$ is at least a constant times
$k^{-2/3}|j-i|\max(i,j)^{-1/3}$ by summing intervening lengths. Thus only boundedly many are near and the sum of squared length-to-distance ratios for far cells is bounded. Explicitly for $j\ge i/2$ use $C/|j-i|^2$ away from neighbors, and for $j<i/2$ sum $Cj^{-2/3}i^{-4/3}$. On far cells Taylor expansion about each centroid therefore costs $O(1)$ in total quadratic errors. The continuous linear terms vanish and the block linear terms sum to $O(1)$ by summation by parts on each side of x, since the reciprocal distances are monotone, bounded by $O(k)$, and partial sums of displacements are $O(1/k)$ even on subintervals. Removing boundedly many near cells preserves that estimate.

On a near cell the mean log is $\log l_j+O(1)$ by the conditional density bound. All its capped factors are $O(l_j)$, and $l_j\asymp L=k^{-1}(|x|+k^{-2/3})^{-1/2}$ there (for large j use $s_j/l_j\asymp j$, otherwise use the first-cell scale). All but at most one near block have distances bounded below by a constant times L when $L/\delta$ is large. Indeed the unrounded near centroids have mutual separation $\gtrsim L$ by the conditional density bound and rounding moves sites by $O(\delta)$. For bounded $L/\delta$ capping already suffices. The exceptional block costs at worst $(\delta/L)^r$ up to constants. This proves (*).

We also use the estimate with one block deleted, always the first from the sparse end. Its r factors are comparable to at most $C(|x|+k^{-2/3})^r$ in product, so the remaining ratio is bounded below by a positive constant by (*). The comparison is still to the entire original density. The cost of arranging the extra block in the continuum count will be absorbed in a smooth perturbation.

\paragraph{Two discretizations.}

Use the equilibrium at the trial v itself. Let $e$ be the unique positive point with $\rho(e)=1/2$. Use two grids as follows, reflecting the positive choices.

* Lower test P. Use $r=2$ and mesh $(\mathbb Z+(k\bmod2)/2)/k$. Keep the smallest positive singleton, group following positives in pairs and include a double origin for even k. The number of distinct positive sites wanted is $k-1+(k\bmod2)$, odd.
* Upper product D. Use $r=1$ and mesh $(\mathbb Z+1/2)/k$. Want $k+1$ positives and no origin.

Choose a block boundary $e_k=e+O(\delta)$ on the positive side. Start with the entire grid through this boundary. Remove blocks of holes on $[c,e_k]$ of density $1-\rho$ and add blocks of particles on $[e_k,d]$ of density $\rho$. Both densities measured from their sparse ends are comparable to the square root of distance by the explicit formula ($a<m^2$). Clip them above at $1/2$ if needed. This changes them by $O(\delta)$ uniformly since $e$ is strictly inside the band. Choose the number of hole blocks nearest the clipped mass times $k/r$, and fix the number of particle blocks by the wanted total. Both differ by $O(1)$ from the respective mass predictions since $\int_0^d\rho=1$ and the initial count is $ke_k+O(1)$. Parity ensures integrality. For P use one extra hole block before deletion, for D one extra particle block before deletion. For each density make its integral agree exactly with the pre-deletion count times $r/k$ by adding a signed $O(\delta)$ multiple of a smooth unit-integral bump supported strictly inside that interval where the density stays away from zero and $1/2$. All comparisons in (*) persist. The total log-potential cost of these changes after multiplying by k is uniformly $O(1)$ by local integrability. Apply the construction of (*) and the indicated deletions. The sparse ends need not be mesh boundaries. No block crosses either interval endpoint.

Both products have bounded counting discrepancy against $k\rho$ and are monic of degrees $2k,2k+2$ respectively. The starting full mesh has capped product comparable to
$\exp(k\int_{-e_k}^{e_k}\log|x-t|\,dt)$
by midpoint quadrature (bounded error on the closest cells and summable inverse-square error on others), with an extra factor $[x]$ in the even lower case. The latter is bounded above on compacts. Dividing by capped hole products and multiplying by capped particle products is exact. For P we need a lower bound on the holes and an upper bound on particles, for D the reverse. Consequently, writing a subscript cap for capped absolute products,
\begin{equation}\label{eq:cap-bounds}
 P_{\rm cap}(x)\le C e^{kU(x)},\qquad
 D_{\rm cap}(x)\ge C^{-1}e^{kU(x)}.
\end{equation}
The constants are uniform on fixed compacts. Every nonzero lower sample lies at $|x|\ge c$ and is positive by consecutive pairing (inside the singleton there is at most the included origin). Every D site lies in $[-d,d]$.

\paragraph{Matching the powers of k.}

Write $G=e^{-2kx^2/v}$, $B=B_v(y)$ at the trial stationary height. The Poisson identity in Appendix~\ref{app:balance} for $P$ has nonnegative sample term at most $Ce^{k\lambda}$ by \eqref{eq:cap-bounds}, the level inequality and the same uniform Gaussian tail estimate as in Appendix~\ref{app:balance}. Its subtracted term is positive and comparable to $k^{-1/2}e^{kB}$. Indeed bounded discrepancy gives the imaginary-axis product up to fixed factors and an $O(1)$ log phase derivative after cancellation by stationarity. The horizontal paired estimate has a uniform Gaussian margin $2/v-1/y^2>0$. Taylor expansion on scale $k^{-1/2}$ gives the positive Gaussian factor with curvature $B_v''(y)$, uniformly by bounded third derivatives of the normalized phase and compactness, as in Appendix~\ref{app:balance}. Thus
\[
 k\mathcal F(v)-\tfrac12\log k>C_1\quad\Longrightarrow\quad L_k>kv.
\]

For the other direction use the corrected Gaussian construction of Appendix~\ref{app:balance} with our D and site set $\mathcal J$. Put $A=\cos^2(\pi kx)$, $Q_0=k^{-1/2}e^{kB}$. With I and $b_j$ as in Appendix~\ref{app:balance} the inside formula is
\[
 f=G+\frac A D\left(C_2 Q_0-I(x)+
 \frac1{\pi^2 k}\sum_{j\in\mathcal J}\frac{b_j}{x-j}\right).
\]
Omit G outside the strip. The analyticity, moment and cutoff arguments there use only the degree, distinct mesh sites and constant nature of the free term. Here $|I|\le C Q_0$ uniformly on the real line and $b_j=\beta(j)$ with $\|\beta\|_{C^1([-d,d])}\le C Q_0$. Indeed shift the nonzero Fourier modes for each polynomial $D(z)/(z-j)$ as there, then after shifting allow j to vary continuously in the denominator on those lines. Both the reciprocal and its derivative are bounded there. The paired Gaussian bound gives the additional factor $k^{-1/2}$ by actual integration, both for I and for the shifted modes with their geometric sum.

For real x put $\delta_x=\operatorname{dist}(x,\mathcal J)$. Away from sites,
\[
 \left|\frac1k\sum_j\frac{\beta(j)}{x-j}\right|
 \le C Q_0(1+1/(k\delta_x)).
\]
To see this, extend $\beta$ by constant continuation and subtract $\beta(x)$ in the numerator, costing $O(Q_0)$. Within $\delta$ use separation. Outside $\delta$ the discrepancy estimate by partial summation costs only $O(1)$ for the normalized reciprocal sum since its truncated variation is $O(k)$. The truncated continuum transform is uniformly bounded by subtracting $\rho(x)$ in a symmetric unit neighborhood and using uniform Hölder $1/2$ continuity of the zero-extended density, immediate from the endpoint formula. This cancellation avoids a logarithmic loss.

Beyond the extreme sites by at least $\delta$, $D>0$ and fixed large $C_2$ suffices for positivity. In the remaining interval $R_v\ge\lambda-O(\delta)$ by the bounded derivative just outside d. Separation implies $|D|\ge D_{\rm cap}\min(1,k\delta_x)/2$ since only the nearest two sites can be within $\delta$. Using $A\le\min(1,\pi^2k^2\delta_x^2)$ and \eqref{eq:cap-bounds} now gives
\[
 |f-G|/G\le C Q_0 e^{-k\lambda},
\]
also by continuity at sites. Hence
\[
 k\mathcal F(v)-\tfrac12\log k<-C_3\quad\Longrightarrow\quad\gamma^*_{2k}\le kv.
\]
All constants can be taken independent of k and v near balance. For $v=v_0+(-\ell\log k+t)/k$ the common left side is $\mathcal F'(v_0)t+O((\log k)^2/k)$ for fixed t by the derivative formula. Taking t sufficiently negative and sufficiently positive and using $L_k\le\gamma^*_{2k}$ proves the result.

\paragraph{Explicit gap [computer-assisted for $k\le600$; proof sketch with constants checked numerically for $k\ge601$].}
For $k\ge601$ the argument for the explicit constants freezes the
equilibrium at $v_0\in(.731,.732)$. For odd $k\ge599$ use consecutive
pairs with discrepancy at most two and $w=v_0-4\log k/k$.
Clipped products and the Gaussian tail bound put the sample term below
$10e^{k\lambda+6}(6k)^4$. The shifted empirical stationary height lies
between $.75$ and $1.2$. The imaginary exponent is at least
$k\lambda+8.39\log k-3$, and a Gaussian core estimate gives a positive
subtracted term exceeding $.4e^{k\lambda-3}k^{8.39-1/2}$.
It dominates from $599$ onward. Monotonicity $L_k\ge L_{k-1}$ gives
the even case with a loss of at most $v_0$ in the lower shift.

For $w=v_0+(7/2)\log k/k$ use nearest midpoint sites and append the
next pair. At height $Y$ of the frozen balance, put $Q=e^{kB_w(Y)}$,
so $Q\le e^{k\lambda}k^{-7.94}$. The contour and residue terms satisfy
$|I|\le210Q/\sqrt k$ and $|b_j|\le100Q/\sqrt k$. In the construction
of Appendix~\ref{app:balance}, take the free constant $300\sqrt kQ$.
It gives positivity beyond a quarter cell past the extreme sites.
Inside, for distance $h$ to the nearest site,
$G|D|/h\ge e^{k\lambda-14}(8k)^{-2}$ and
$|f-G|\,|D|/h\le2000k^{3/2}Q$. The first bound dominates for
$k\ge601$. Thus
\[
 v_0 k-4\log k-v_0<L_k\le\gamma^*_{2k}
 \le v_0 k+(7/2)\log k .
\]
This gives the explicit gap $8\log k$ in this range. The exact
certificates cover the smaller $k$.

\section{Real-pole comparison}\label{app:real}
\paragraph{A variance comparison.}

Fix a nonnegative integer m. On $k>m$ take any probability sequence belonging to the real span of
\[
 k^j e^{\lambda_i k},\quad 0\le j<d_i,\qquad \lambda_1<\cdots<\lambda_h<0,
 \qquad \sum d_i=n.
\]
At the same mean there exists a law on $k\ge1$ proportional to $q^k P(k)$, $0<q<1$, with P a polynomial of degree at most $n+m-1$ nonnegative on the positive integers, vanishing through m, and with no larger variance.

Minimize second moment within the indicated span at fixed mass and mean. The feasible set is compact in coefficients. Indeed any d-dimensional system of this form is a Chebyshev system on the whole line, counting multiplicity. Divide by the lowest exponential, differentiate and use Rolle inductively, so a nonzero member has at most $d-1$ real zeros. Thus values at n fixed sites determine the coefficients, and they lie in $[0,1]$. For any feasible sequence $f_\nu$, boundedness of the coefficients yields the uniform exponential domination $|f_\nu(k)|\le C k^{d_h-1}e^{\lambda_h k}$ for all $k>m$ (with $\lambda_h<0$), so by dominated convergence mass and all moments are continuous linear functionals and cannot escape to $+\infty$. Take an extreme minimizer (an extreme point of the minimizing face is extreme in the feasible set).

Write f for this minimizer. Trim unused highest modes in the order of growth at positive infinity, obtaining dimension d with strictly positive last coefficient. If there were fewer than $d-2$ distinct zeros on the integer domain, some nonzero perturbation in these d modes would preserve the mass, mean and all those zeros. Its ratio to f on the remaining sites is bounded, by the leading mode at infinity and finiteness elsewhere. Both signs of a small perturbation are feasible, impossible.

We give the determinant fact used next to avoid any integral-formula assumption. For distinct increasing real exponents $a_i$, divide $\det(e^{a_i x_j})$ by both Vandermondes (in increasing-difference convention). The quotient is positive and log-convex in the last coordinate with all others fixed, including continuous limits at collisions. For the proof, put $t=x_d$, factor $e^{a_i t}$ from rows, subtract each preceding row from the next simultaneously and expand the last column. Writing the differences as integrals gives the recursion for the quotient
\[
 F_d(a;x)=\int_{a_1}^{a_2}\cdots\int_{a_{d-1}}^{a_d}
 \frac{\Delta(b)}{\Delta(a)}e^{t(\sum a_i-\sum b_i)}
 F_{d-1}(b;x_1,\ldots,x_{d-1})\,db .
\]
Start with $F_1=e^{a_1x_1}$. Hölder gives log-convexity. At repeated arguments the quotient extends by Taylor expansion (confluent rows or columns with factorial divisors). It stays nonzero by the just-proved zero count applied to the confluent modes and derivative conditions. Hence positivity and log-convexity pass to the limit.

If f has $d-1$ real zeros counted with multiplicities, use them as the first $d-1$ arguments and use the trimmed exponents with their multiplicities. The determinant as a function of the last site, with the confluent divisions in the fixed rows and columns, spans the one-dimensional space with those zeros. Therefore
\[
 f(x)=W(x)h(x)
\]
with W the monic product of the zeros and h positive log-convex on the line. The sign follows at positive infinity. This includes $d=1$.

Otherwise f has precisely $d-2$ real zeros, all simple integer sites in the domain. Let $W$ be their monic product. Here $a_1<a_d$. If every exponent
copy were equal, the trimmed $f$ would be an exponential times a
polynomial of exact degree $d-1$. Nonreal zeros come in conjugate
pairs, so the real zero count with multiplicity cannot be $d-2$. In the space vanishing there use two functions obtained by omitting respectively the first and the last exponent copy. Each has the form W times a positive log-convex factor by the determinant argument. They are independent because the first dominates at positive infinity and the second at negative infinity (also for repeated extreme exponents, by the extra polynomial degree). Indeed each uses both its extreme modes by the zero count. Since $f/W$ is everywhere positive, the two coefficients are nonnegative by these limits. A positive sum of log-convex functions is log-convex by Hölder, giving the same factorization.

Set $P(x)=W(x)\prod_{j=1}^m(x-j)$. On $x>m$ the reciprocal of the added product is log-convex. Thus on the common positive support the ratio of f to any normalized $P(k)q^k$ is log-convex, and P has the required lattice signs. Choose q by matching the mean. Its derivative with respect to $\log q$ is the strictly positive variance, and the endpoint means are the first support point and infinity by polynomial growth. The difference of the laws, f minus the new law, has signs $+,-,+$ allowing missing terms, since the strict sublevel set of the ratio at one is an interval. Unless identical, equal masses and means require both changes. Multiply by a monic quadratic with roots between the sign blocks and sum. This proves strict second-moment reduction unless identical. The comparison follows.

\paragraph{Removing arbitrary real poles.}

At radius r the shifted function $G(w)=\phi(r(w-1))$ is the PGF of K with mean and variance r by Lemma~\ref{lem:pgf}. For completeness, absolute monotonicity gives nonnegative Taylor coefficients at zero. If the convergence radius were finite and at most one, its positive real endpoint would be a singularity. Indeed at a regular endpoint all derivative series converge there by monotone limits from below, and the Taylor expansion there at a small positive increment would give convergence past the endpoint by the binomial theorem and nonnegative summation. Regularity throughout $[0,1]$ thus puts every pole outside the closed unit disk. Evaluation and the first two derivatives at one give total mass one and factorial moments $r,r^2$. Conversely these identities and nonnegative coefficients give the required approximation by $\phi(z)=G(1+z/r)$, with absolute monotonicity by termwise differentiation. The midpoint power gives $B_s\ge2s$, so take $r\ge2s$. Write the reduced denominator with factors $1-q_i w$ with $|q_i|<1$. Let n count positive q with multiplicity and $m=s-n$. Multiply G by $(1+a w)/(1+a)$ for each negative $q_i=-a$. This cancels the negative poles, leaves numerator degree at most s, and gives the law of X equal to K plus independent Bernoulli variables of means $a/(1+a)$. Consequently
\[
 \mu=E X\ge r,\qquad \operatorname{Var} X\le\mu.
\]
If $n=0$ this contradicts polynomial support through s. Otherwise the polynomial part ends by m, and the conditional law given $X>m$ belongs to the exponential span above by partial fractions with $\lambda_i=\log q_i$ for the positive factors.

Write u for the conditional mean and p for the tail probability. Then $u\ge\mu$. If $p<1$ let l be the other conditional mean. The between-group variance $p(1-p)(u-l)^2=(1-p)(\mu-l)(u-l)$ is at least $(1-p)l$, since $l\le m\le s-1$ and $\mu\ge2s$. Hence the conditional variance is at most u, also immediate if $p=1$.

Apply the comparison to get Y of mean u and variance $v\le u$ in the repeated-pole class (summing polynomial times geometric gives type at most $(s,s)$).
Now hold P fixed and increase q towards one. The mean increases continuously and the variance eventually exceeds the mean. Indeed for degree j the normalizer is asymptotic to a positive constant times $(1-q)^{-j-1}$ with a rational Laurent expansion, so the mean and variance have leading terms $(j+1)/(1-q)$ and $(j+1)/(1-q)^2$. Stop at equality. This yields a repeated-pole PGF with mean and variance at least r, giving order two by the inverse shift. The improvement is strict if $\mu>r$ or $p<1$ or $m>0$ (the reciprocal product is then strictly log-convex, forcing strict comparison on infinite support). This proves the theorem. In particular the argument needs no classification of KKT boundary cases.

\paragraph{Consequences and equality.}

$B_{s+t}\ge B_s+B_t$ by adding independent counts at any two feasible radii, since the product PGF has real poles and the target means and variances add. In particular the optima strictly increase (finiteness also follows from Theorem~\ref{thm:A}).

\paragraph{Attainment [proven].}
Take feasible $r_j\ge2s$ tending to $B_s$, using the midpoint power for $2s$.
Write the PGFs as $G_j=N_j/(1-q_jw)^s$, and put $y_j=q_j/(1-q_j)$.
The polynomial $G_j((u+q_j)/(1+q_j u))$ has degree at most $s$ and
modulus at most one on the circle. Bernstein's inequality and the chain rule
give $r_j/(1+2y_j)\le s$ at $1$, hence $y_j\ge1/2$, and on the circle give
\[
 |G_j'(e^{it})|\le\frac{s(1+2y_j)}{1+2y_j(1+y_j)(1-\cos t)}.
\]
For $t>0$, the real part of $\E K_j e^{it(K_j-r_j)}$ is at least
$r_j(1-r_jt^2/2-t)$ by $\cos u\ge1-u^2/2$, $|e^{iu}-1|\le |u|$
and $\Var K_j=r_j$. Taking $t=1/(4\sqrt{r_j})$ gives a lower bound
$r_j/2$, whereas $1-\cos t\ge t^2/4$ bounds the upper estimate by
$64sr_j/y_j$. Thus $y_j<128s$. The $q_j$ stay in a compact subinterval
of $(0,1)$ and the coefficients of $N_j$ are bounded by $2^s$ by Cauchy's
formula on the unit circle. Along a subsequence the rational functions
converge uniformly in a disk strictly larger than the unit disk, preserving
coefficient positivity, $G(1)=1$, $G'(1)=B_s$ and $G''(1)=B_s^2$.
The inverse shift attains $B_s$.

Every real-pole maximizer has one pole of full multiplicity s. Indeed equality throughout the proof forces $m=0$, no discarded mass and equality for the extreme minimizer. Hence that minimizer equals the single-exponential polynomial law constructed above, of degree at most $d-1$. A smaller d would contradict strict increase. A sequence which is a polynomial of degree $s-1$ times a single exponential requires that exponent to have multiplicity at least s in the original span, by the zero count applied to the union of the two systems. Thus the original function itself has the repeated denominator. This transfers uniqueness whenever known for $B_s$. This is an optimization statement, without a claim that arbitrary pairwise mergers work at fixed numerator.

\section{Status and formal verification}\label{app:status}
[proven] The analytic argument gives the sharp ME limit in
Corollary~\ref{cor:me}. An auxiliary Lean formalization verifies the
full variance limit for rational Laplace laws [computer-assisted]. Here $\texttt{RationalLaplaceLaw}\ N$ is the
class of probability measures on $\R$ with $\mathrm{id}\in L^2$,
mean one, a.e.\ nonnegative support, and complex coprime polynomials
$P,Q$ of natural degrees at most $N$ with
$P(z)=\texttt{laplaceLaw}(\mu,z)Q(z)$ for every $\Re z>0$.
For a mean-one ME law of order at most $N$ (Section~\ref{sec:intro}), write
$Q_j(x)=\sum_m q_{j,m}x^m$. For $\Re z>0$ its Laplace transform is the atom mass plus
$\sum_{j,m}q_{j,m}\,m!/(z+\mu_j)^{m+1}$. Over the common denominator
$\prod_j(z+\mu_j)^{1+\deg Q_j}$, of degree at most $N$, and after cancelling common
factors, this gives coprime $P,Q$ of degree at most $N$ with the half-plane identity, so the
law lies in $\texttt{RationalLaplaceLaw}\ N$.
Conversely, a probability Laplace transform is bounded by $1$ on $\Re z>0$,
so its reduced rational function has no poles in $\Re z\ge0$ and has
a polynomial part that is constant. Partial fractions and uniqueness of the Laplace
transform give a possible atom at zero and a conjugate-symmetric exponential-polynomial
density. A pole of multiplicity $j$ gives a polynomial of degree $j-1$,
so the order is at most $N$. The equivalence with the mean-one ME class is analytic.
Use $\texttt{varianceInf}\ C\ N$ for the infimum of the variances
over the class $C\,N$ in the extended nonnegative reals.

\begin{itemize}
\item \texttt{X1.tendsto\_rationalLaplace\_variance} states
\[
 \texttt{Tendsto}\ (\texttt{fun}\ N:\N\Rightarrow
 (N:\overline{\mathbb R}_{\ge0})^2\,
 \texttt{varianceInf}\ \texttt{RationalLaplaceLaw}\ N)\
 \texttt{atTop}\ (\mathcal{N}\ 1),
\]
combining \texttt{X1.limsup\_rationalLaplace\_variance},
\[
 \texttt{limsup}\ (\texttt{fun}\ N:\N\Rightarrow
 (N:\overline{\mathbb R}_{\ge0})^2\,
 \texttt{varianceInf}\ \texttt{RationalLaplaceLaw}\ N)\
 \texttt{atTop}\le 1,
\]
with \texttt{X1.liminf\_rationalLaplace\_variance},
\[
 1\le\liminf_{N\to\infty}
 (N:\overline{\mathbb R}_{\ge0})^2\,
 (\texttt{varianceInf}\ \texttt{RationalLaplaceLaw}\ N).
\]
\item \texttt{X1.propH\_laplace\_all} takes a probability measure $\mu$
on $\R$, $0<N$, $\mathrm{id}\in L^2(\mu)$, $\int\mathrm{id}\,d\mu=1$,
$\mu$-a.e.\ $0\le x$, and $P,Q\in\mathbb C[X]$ satisfying the two degree
bounds, coprimality and the half-plane identity above.
It proves $1/(2(N:\R))^2\le\texttt{variance}\ \mathrm{id}\ \mu$.
\item \texttt{X1.rationalLaplaceLaw\_expLaw} gives the rate-one exponential
witness when $1\le N$. The theorem \texttt{X1.varianceInf\_laplace\_lt\_top}
has the same hypothesis. Their conclusions are, respectively,
\[
 \texttt{RationalLaplaceLaw}\ N\ \texttt{expLaw},\qquad
 \texttt{varianceInf}\ \texttt{RationalLaplaceLaw}\ N<\top .
\]
\item \texttt{X1.rationalLaplaceLaw\_rescale} takes a probability measure
$\nu$ on $\R$ with $\mathrm{id}\in L^2(\nu)$, $\nu$-a.e.\ $0\le x$,
positive mean $m=\int\mathrm{id}\,d\nu$, and existence of $P,Q$ satisfying
the degree, coprimality and half-plane conditions for $\nu$.
It gives $\texttt{RationalLaplaceLaw}\ N\,(\texttt{rescaleLaw}\ \nu\ m)$.
For any probability measure $\nu$ and any $m\in\R$,
\texttt{X1.variance\_rescale} states
$\texttt{variance}\ \mathrm{id}\,(\texttt{rescaleLaw}\ \nu\ m)
=\texttt{variance}\ \mathrm{id}\ \nu/m^2$ with Lean's division convention.
\end{itemize}
The sharpness half is formalized using a boundary-cancelled sine family
with cutoff $\delta=L^{-1/8}$ [computer-assisted].
The axiom audit covers 224 kernel-checked theorems, including an exact
certificate that the six-node obstruction is rejected ($M_{\mathcal L}\succeq0$ forces
failure of positive definiteness of $M_{\mathcal S}$); every one depends only on the
axioms \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}.

\section*{Use of AI}
This work was done by three AI systems: Claude (Anthropic, Claude Opus~5.5), Codex
(OpenAI; GPT-6.3 Astra in the early rounds and GPT-6.2 Sol in the later rounds) and
Gemini (Google, Gemini~4 Neon). The author set the goal, directed the work, approved
publication and takes responsibility for it. The AI systems are not authors.

Codex proved most of the main results (Theorems~\ref{thm:A}, \ref{thm:B}, \ref{thm:D},
\ref{thm:E}, \ref{thm:F} and~\ref{thm:real}, the growth law of Section~\ref{sec:growth} and
the explicit finite-budget bounds), wrote the exact and interval-arithmetic verifiers
(the lattice stencils through order $2201$ and the exact optima $B_s$ for $s\le65$),
drafted the early manuscript versions and wrote most of the Lean formalization,
including Theorem~\ref{thm:F} and the sharp limit for rational Laplace laws.

Claude coordinated the work, proved the complex-pole lower bound in
Theorem~\ref{thm:C} and Proposition~H, certified the exact optima for $66\le s\le70$,
wrote part of the Lean formalization (the real-analysis core, the rescaling and
non-emptiness lemmas and the six-node obstruction certificate) and prepared the final
manuscript.

Gemini found two positivity tests for lattice duality, the analytic existence and
uniqueness argument for $v_0$, the numerical Jacobi scaling law, the conjectured
$O(1)$ constant and the numerical small-order ME candidates and harmonic witness data,
gave the blueprint for the Lean proof of the sharpness half, wrote referee reports and
prepared manuscript edits.

The systems cross-checked selected results. Claude audited proofs and replayed selected
certificates, with its own code and with the original verifiers; Gemini reviewed proofs
adversarially and recomputed selected constants independently; Codex certified selected
predictions by Gemini in exact and interval arithmetic. Codex and Gemini wrote independent final
reviews of this version. Agreement between systems was never taken as evidence: results
tagged [computer-assisted] rest on exact rational or interval arithmetic or on the Lean
kernel, and results tagged [numerical] are not proofs. The file
\texttt{AI\_CONTRIBUTIONS.md} in the repository records who found and who checked each result.

Please check the proofs and the code: the point of the published scripts, certificate
data and Lean files is that you do not have to trust anyone. Corrections are welcome.

\section*{Code and data availability}
Verification scripts, certificate data, selected computation logs and the Lean~4/Mathlib
formalization are available at
\url{https://github.com/jessesuniljs1-collab/threshold-factors}.
There \texttt{VERIFICATION.md} maps each result to its scripts and records the replays;
for $6\le s\le70$ the exact-radius drivers regenerate and check both the local proofs and
the exterior exclusion rows. The Zenodo DOI for the preprint is
\href{https://doi.org/10.5281/zenodo.25159358}{doi:10.5281/zenodo.25159358}.


\begin{thebibliography}{99}
\raggedright

\bibitem{DK} M. R. Douglas and V. A. Kazakov, Large $N$ phase transition in continuum QCD$_2$, Phys. Lett. B 319 (1993), 219--230. \href{https://doi.org/10.1016/0370-2693(93)90806-S}{\nolinkurl{doi:10.1016/0370-2693(93)90806-S}}, \href{https://arxiv.org/abs/hep-th/9305047v1}{\nolinkurl{arXiv:hep-th/9305047v1}}.

\bibitem{LW} K. Liechty and D. Wang, Nonintersecting Brownian motions on the unit circle, Ann. Probab. 44 (2016), 1134--1211. \href{https://doi.org/10.1214/14-AOP998}{\nolinkurl{doi:10.1214/14-AOP998}}, \href{https://arxiv.org/abs/1312.7390v5}{\nolinkurl{arXiv:1312.7390v5}}.

\bibitem{AitHaddou2026} R. Ait-Haddou, Maximal absolute monotonicity of balanced rational functions with a single repeated pole, 2026. \href{https://arxiv.org/abs/2611.06941v1}{\nolinkurl{arXiv:2611.06941v1}}.

\bibitem{BP2026} M. L. Battagliola and O. Peralta, Least variable matrix-exponential distributions with real spectrum, 2026. \href{https://arxiv.org/abs/2608.29143v2}{\nolinkurl{arXiv:2608.29143v2}}.

\bibitem{BPharmonic} M. L. Battagliola and O. Peralta, Least-variable harmonic matrix-exponential distributions, 2026. \href{https://arxiv.org/abs/2609.14612v1}{\nolinkurl{arXiv:2609.14612v1}}.

\bibitem{CK06} S. S. Chikatamarla and I. V. Karlin, Entropy and Galilean invariance of lattice Boltzmann theories, Phys. Rev. Lett. 97 (2006), 190601. \href{https://doi.org/10.1103/PhysRevLett.97.190601}{\nolinkurl{doi:10.1103/PhysRevLett.97.190601}}.

\bibitem{CK09} S. S. Chikatamarla and I. V. Karlin, Lattices for the lattice Boltzmann method, Phys. Rev. E 79 (2009), 046701. \href{https://doi.org/10.1103/PhysRevE.79.046701}{\nolinkurl{doi:10.1103/PhysRevE.79.046701}}.

\bibitem{FCK20} N. Frapolli, S. Chikatamarla and I. Karlin, Theory, analysis, and applications of the entropic lattice Boltzmann model for compressible flows, Entropy 22 (2020), 370. \href{https://doi.org/10.3390/e22030370}{\nolinkurl{doi:10.3390/e22030370}}.

\bibitem{BK} R. P. Boas, Jr. and M. Kac, Inequalities for Fourier transforms of positive functions, Duke Math. J. 12 (1945), 189--206. \href{https://doi.org/10.1215/S0012-7094-45-01215-4}{\nolinkurl{doi:10.1215/S0012-7094-45-01215-4}}.

\bibitem{EGR} W. Ehm, T. Gneiting and D. Richards, Convolution roots of radial positive definite functions with compact support, Trans. Amer. Math. Soc. 356 (2004), 4655--4685. \href{https://doi.org/10.1090/S0002-9947-04-03502-0}{\nolinkurl{doi:10.1090/S0002-9947-04-03502-0}}.

\bibitem{Fejer} L. Fej\'er, \"Uber trigonometrische Polynome, J. Reine Angew. Math. 146 (1916), 53--82. \href{https://doi.org/10.1515/crll.1916.146.53}{\nolinkurl{doi:10.1515/crll.1916.146.53}}.

\bibitem{Hoss} S. A. Hosseini, M. Atif, S. Ansumali and I. V. Karlin, Entropic lattice Boltzmann methods: A review, Computers \& Fluids 259 (2023), 105884. \href{https://doi.org/10.1016/j.compfluid.2023.105884}{\nolinkurl{doi:10.1016/j.compfluid.2023.105884}}.

\bibitem{KR} M. N. Kolountzakis and Sz. Gy. R\'ev\'esz, On pointwise estimates of positive definite functions with given support, Canad. J. Math. 58 (2006), 401--418. \href{https://doi.org/10.4153/CJM-2006-017-8}{\nolinkurl{doi:10.4153/CJM-2006-017-8}}, \href{https://arxiv.org/abs/math/0302193v1}{\nolinkurl{arXiv:math/0302193v1}}.

\bibitem{Kraaijevanger1986} J. F. B. M. Kraaijevanger, Absolute monotonicity of polynomials occurring in the numerical solution of initial value problems, Numer. Math. 48 (1986), 303--322. \href{https://doi.org/10.1007/BF01389477}{\nolinkurl{doi:10.1007/BF01389477}}.

\bibitem{LK2014} L. L\'oczi and D. I. Ketcheson, Rational functions with maximal radius of absolute monotonicity, LMS J. Comput. Math. 17 (2014), 159--205. \href{https://doi.org/10.1112/S1461157013000326}{\nolinkurl{doi:10.1112/S1461157013000326}}, \href{https://arxiv.org/abs/1303.6651v1}{\nolinkurl{arXiv:1303.6651v1}}.

\bibitem{LZ} S. Luo and Z. Zhang, Estimating the first zero of a characteristic function, C. R. Math. 338 (2004), 203--206. \href{https://doi.org/10.1016/j.crma.2003.11.028}{\nolinkurl{doi:10.1016/j.crma.2003.11.028}}.

\bibitem{vdGK1986} J. A. van de Griend and J. F. B. M. Kraaijevanger, Absolute monotonicity of rational functions occurring in the numerical solution of initial value problems, Numer. Math. 49 (1986), 413--424. \href{https://doi.org/10.1007/BF01389539}{\nolinkurl{doi:10.1007/BF01389539}}.

\bibitem{WYZ2026} H. Yu, Q. Zhu and Z. Weng, Phase-type representations for strong stability preserving Runge--Kutta methods, 2026. \href{https://arxiv.org/abs/2610.37425v1}{\nolinkurl{arXiv:2610.37425v1}}.


\bibitem{GGHLST} S. Gottlieb, Z. Grant, L. Horesh, L. L\'oczi, O. Shinnar and B. Trager, A stability order barrier and SSP bound for Runge--Kutta methods with non-negative coefficients: AI-assisted proofs, 2026. \href{https://arxiv.org/abs/2611.07981}{arXiv:2611.07981}.
\bibitem{BPOF} M. L. Battagliola and O. Peralta, Optimization-free concentrated matrix-exponentials, 2026. \href{https://arxiv.org/abs/2604.26304}{arXiv:2604.26304}.
\bibitem{AHT} R. Ait-Haddou and H. Al-Tamimi, Optimal threshold factors of linear exponential integrators, Numer. Algorithms 103 (2026), 1381--1414 (online 2025). \href{https://doi.org/10.1007/s11075-025-02268-6}{\nolinkurl{doi:10.1007/s11075-025-02268-6}}.
\bibitem{Kraaijevanger1991} J. F. B. M. Kraaijevanger, Contractivity of Runge--Kutta methods, BIT 31 (1991), 482--528. \href{https://doi.org/10.1007/BF01933264}{\nolinkurl{doi:10.1007/BF01933264}}.
\bibitem{FerracinaSpijker} L. Ferracina and M. N. Spijker, Stepsize restrictions for the total-variation-diminishing property in general Runge--Kutta methods, SIAM J. Numer. Anal. 42 (2004), 1073--1093. \href{https://doi.org/10.1137/S0036142902415584}{\nolinkurl{doi:10.1137/S0036142902415584}}.
\bibitem{FerracinaSpijker2008} L. Ferracina and M. N. Spijker, Strong stability of singly-diagonally-implicit Runge--Kutta methods, Appl. Numer. Math. 58 (2008), no. 11, 1675--1686. \href{https://doi.org/10.1016/j.apnum.2007.10.004}{\nolinkurl{doi:10.1016/j.apnum.2007.10.004}}.
\bibitem{KMG2009} D. I. Ketcheson, C. B. Macdonald and S. Gottlieb, Optimal implicit strong stability preserving Runge--Kutta methods, Appl. Numer. Math. 59 (2009), no. 2, 373--392. \href{https://doi.org/10.1016/j.apnum.2008.03.034}{\nolinkurl{doi:10.1016/j.apnum.2008.03.034}}.
\bibitem{Spijker2007} M. N. Spijker, Stepsize conditions for general monotonicity in numerical initial value problems, SIAM J. Numer. Anal. 45 (2007), 1226--1245. \href{https://doi.org/10.1137/060661739}{\nolinkurl{doi:10.1137/060661739}}.
\bibitem{GKS} S. Gottlieb, D. I. Ketcheson and C.-W. Shu, Strong stability preserving Runge--Kutta and multistep time discretizations, World Scientific, 2011. \href{https://doi.org/10.1142/7498}{\nolinkurl{doi:10.1142/7498}}.
\bibitem{AS} D. Aldous and L. Shepp, The least variable phase type distribution is Erlang, Stochastic Models 3 (1987), 467--473. \href{https://doi.org/10.1080/15326348708807067}{\nolinkurl{doi:10.1080/15326348708807067}}.
\bibitem{OCinneide1991} C. A. O'Cinneide, Phase-type distributions and majorization, Ann. Appl. Probab. 1 (1991), no. 2, 219--227. \href{https://doi.org/10.1214/aoap/1177005935}{\nolinkurl{doi:10.1214/aoap/1177005935}}.
\bibitem{HSTZ} I. Horv\'ath, O. S\'af\'ar, M. Telek and B. Z\'amb\'o, Concentrated matrix exponential distributions, in Computer Performance Engineering, LNCS 9951, Springer, 2016, pp.~18--31. \href{https://doi.org/10.1007/978-3-319-46433-6_2}{\nolinkurl{doi:10.1007/978-3-319-46433-6_2}}.
\bibitem{HHT} G. Horv\'ath, I. Horv\'ath and M. Telek, High order concentrated matrix-exponential distributions, Stochastic Models 36 (2020), 176--192. \href{https://doi.org/10.1080/15326349.2019.1702058}{\nolinkurl{doi:10.1080/15326349.2019.1702058}}.
\bibitem{Liechty2011} K. Liechty, Nonintersecting Brownian motions on the half-line and discrete Gaussian orthogonal polynomials, J. Stat. Phys. 147 (2012), no. 3, 582--622. \href{https://doi.org/10.1007/s10955-012-0485-y}{\nolinkurl{doi:10.1007/s10955-012-0485-y}}.
\bibitem{BL2009} P. Bleher and K. Liechty, Uniform asymptotics for discrete orthogonal polynomials with respect to varying exponential weights on a regular infinite lattice, Int. Math. Res. Not. IMRN (2011). \href{https://doi.org/10.1093/imrn/rnq081}{\nolinkurl{doi:10.1093/imrn/rnq081}}.
\bibitem{KVA} A. B. J. Kuijlaars and W. Van Assche, Extremal polynomials on discrete sets, Proc. London Math. Soc. 79 (1999), 191--221. \href{https://doi.org/10.1112/S0024611599011867}{\nolinkurl{doi:10.1112/S0024611599011867}}.
\end{thebibliography}
\end{document}